\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,xcolor}
\definecolor{ink}{HTML}{185664}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\newtheorem*{maintheorem}{Main theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{theorem}[lemma]{Theorem}
\newtheorem{corollary}[lemma]{Corollary}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\ce}[1]{\lceil #1\rceil}

\newtheorem{proposition}[lemma]{Proposition}
\begin{document}
\begin{center}
{\Large\bfseries\color{ink} Every sufficiently large tree is graceful\par}
\medskip
Akram Younso\\
{\small Project director and contact person\\
\href{mailto:AkramYounso@protonmail.com}{AkramYounso@protonmail.com}\\[4pt]
Preprint, revision 1.5 $\cdot$ 13 December 2026}
\end{center}
\begin{abstract}
We prove that every sufficiently large tree is graceful.
We use a single completion by bare paths. When skeleton degree
concentrates, contacts at low labels provide the longest differences.
Otherwise we place small three-arm trees with different depth scales
along their arms. The resulting surplus pays for the endpoints of
separate paths. Our rounding lemma controls
polynomially many objectives even when the maximum pair weight
vanishes arbitrarily slowly. Poisson sampling controls both sides of each target. At the join between the exterior tree and the inner paths, one
exceptional attachment restores the unique missing length. The proof
includes the positive leaf density and bounded skeleton cases. It gives no effective cutoff and leaves the possible
finite exceptions open.
\end{abstract}
\noindent\hyperref[contents]{Contents and guide to the proof}\hfill p.~\pageref{contents}

\section{The reduction}
A graceful labeling of an $n$-vertex tree is a bijection onto
$\{0,\ldots,n-1\}$ with edge lengths $1,\ldots,n-1$.
\begin{maintheorem}
There is an integer $n_0$ such that every tree on $n\ge n_0$ vertices
has a graceful labeling.
\end{maintheorem}

\paragraph{Strategy.}\label{terms-structure}
Suppress vertices of degree two, recording each resulting edge's path length. This gives the \emph{skeleton}. For growing skeletons of diverging mean length we also use a \emph{quotient}, contracting subpaths called \emph{packets} (including singletons). Consecutive ordinary packets form groups of fixed total order but variable subdivision. Cut inside a chain and temporarily replace the connected \emph{starting tree} on one side by an alternating path on the outer ranks. The cut edge from its \emph{tip} to a singleton is the exceptional attachment of Lemma~\ref{join}.
\paragraph{How to read the proof.}
Proposition~\ref{cases} separates four possible sequences of failures. The first two need no quotient. For the other two, Appendix B builds the start and Lemma~\ref{groups} divides the rest into groups. We need enough long differences without exhausting labels near the ends. In case 3, variable slopes on three arms save more than $7\cdot10^{-6}$ of the corresponding label supply before perturbation (A.2, local Section 3). In case 4 many edges touch a few sites, so a single fixed low label supplies many long differences (A.1). Appendix C balances these laws and counts the connections between groups.

Lemma~\ref{joint} chooses placements meeting all the counts simultaneously. It uses G only after the dependent choices have been fixed. Appendix D provides the local reservations and completes seven-edge paths for the surviving endpoint pairs. Appendix E then corrects group orders without changing attachment vertices. Lemma~\ref{join} replaces the temporary exterior path. The endpoint construction in B.3 and the reserve graph in D.3 are independent inputs to the other cases.
\paragraph{Prior work and the exactness problem.}
Rosa's conjecture \cite{rosa} requires all $n-1$ differences at every order. Letzter, Pokrovskiy and Williams \cite{lpw} obtain at least $(1-\varepsilon)n$ distinct differences for every sufficiently large tree, for each fixed $\varepsilon>0$. Their rainbow embedding argument uses extra labels to fit matchings together. Even a single repeated difference on the original interval prevents gracefulness. Taking $\varepsilon=1/n$ in a fixed-$\varepsilon$ theorem would require control of its threshold as $\varepsilon$ varies.

Dumas \cite{dumas} obtains every difference with any prescribed vertex at zero outside an exponentially small proportion of unrooted tree shapes. Such an exceptional proportion could still contain a sequence of growing orders. We allow the vertex at zero to vary and seek to exclude every such sequence.

\paragraph{What changes in the completion.}
We adapt the fractional matching, rounding and reserve of switches in \cite[Section 7]{dumas}, including the robust matching idea of \cite{mont}. Dumas completes two-edge pendant paths with one attachment fixed. Here an internal path must join two already placed vertices. The pairing may depend on the sampled pools. Appendix D.3 makes the estimates uniform over these pairings and accounts for the parity of the endpoint sums. Lemma~\ref{joint} handles injections of the marks before rounding. The packet transfers then recover each prescribed chain length. These are the additional tasks in passing from the partial placement to the original tree.

\paragraph{The four cases.}
Suppress vertices
of degree two to form a skeleton with $m$ edges of mean replacement
length $A=(n-1)/m$. Write $d_v$ for the skeleton degrees.
The following reduction separates the four cases.

\begin{proposition}\label{cases}
Suppose that the following four classes admit no sequence of failures
with $n\to\infty$.
\begin{enumerate}
\item The skeleton size stays bounded.
\item The leaf count is at least $\eta n$ for some fixed $\eta>0$.
\item Both $m,A\to\infty$, and
$\lim_{B\to\infty}\limsup m^{-1}\sum_{d_v>B}d_v=0$.
\item Both $m,A\to\infty$, and some $o(m)$ vertices have total degree
$\Omega(m)$, with uniformly integrable degrees on the complement
in the sense of item 3.
\end{enumerate}
Then every sufficiently large tree is graceful.
\end{proposition}
\begin{proof}
Take failures with $n_j\to\infty$, passing to subsequences freely. Unless case 1 or 2 occurs, $m_j\to\infty$ and the leaf count $f_j=o(n_j)$. Since $2m_j\ge f_j+3(m_j+1-f_j)$, also $m_j=o(n_j)$ and $A_j\to\infty$.

Diagonalize the decreasing tails $t_j(B)=m_j^{-1}\sum_{d_v>B}d_v\in[0,2]$ on integer $B$, obtaining limits $t(B)\downarrow\tau$. Choose $B_j\to\infty$ slowly enough that $|t_j(B_j)-t(B_j)|\le 1/B_j$ (increase to $b$ only when this holds forever at $b$). If $\tau=0$ take $X_j=\varnothing$ in case 3. Otherwise $X_j=\{d_v>B_j\}$ has size at most $2m_j/B_j$ and incidence mass $(\tau+o(1))m_j$. In either case the tail outside $X_j$, in original degrees, tends at each fixed $B$ to $t(B)-\tau$. Thus any $o(m_j)$ vertices there carry $o(m_j)$ incidences, by bounding their degrees up to $B$ first and then letting $B$ grow.
\end{proof}

\paragraph{Why the first two cases end here.}
In case 1 fix one skeleton by subselection. Normalize chain lengths by the total edge count $N$ and take limits. The positive-limit chains have bounded length ratios, and only $s=o(N)$ edges remain elsewhere. Appendix~\ref{fixedcase} starts them short on a graceful tree of order $O(s+1)$, then allocates long paths by rounding \emph{prefix} targets. In units of two edges, each prefix error is at most $w_0+O(s+1)$ with $w_0=\Theta(N)$. Six reserved transfers across its boundary can correct $6\lfloor w_0/3\rfloor$ units. Each transfer changes just that prefix total. Exact prefixes give the target lengths by subtraction.

In case 2 write $N=n-1$. Appendix I rules out linearly many distinct leaf parents using G for rounding and H for exact leaf completion. Appendices J--N then rule out a linear maximum degree by packing pairs of leaves and filling unused ranks at zero. Appendix O rules out a linear mass of leaves on sites with at most $n^{1-\kappa}$ leaves each, for every fixed $0<\kappa<1$. Diagonalizing, $n^{o(1)}$ sites carry all but $o(n)$ leaves. Thus the largest pile has size $a=N^{1-o(1)}$ even after deleting any bounded number of sites, since each deleted pile is $o(N)$. Appendix P pays the core corrections across many sites and leaves a packing surplus at least $a-N^{o(1)}$ against a cost $N^{o(1)}$. This is where positive leaf density gives the final contradiction in Theorem~\ref{density}.

\paragraph{Order of limits.}
In the remaining cases retain $X_j$ on further subsequences. For each sufficiently large fixed $L$ after start selection, $H_j/m_j\to L$, so exceptional incidence mass divided by $H_j$ tends to $\tau/L$. Fix completion and cell tolerances as in Appendix~\ref{app:general-asymptotic}, local Section 3, with Appendix~\ref{app:fork} in case 3, before invoking Lemma~\ref{joint}. All eventual estimates then hold on a common tail. 
\paragraph{Effectivity.}
The argument rules out an unbounded sequence of failures but gives no order at which a finite search could stop. The degree cutoff depends on when the tails stabilize along a selected subsequence. Even after choosing the cells, rounding needs a sufficiently small maximum pair load, for which the argument supplies convergence without a uniform rate. An effective version along this route would need finite estimates linking these choices to the input order. We do not infer that such estimates are impossible. A cutoff would reduce the remaining conjecture to a finite test, without guaranteeing that the test is practical.

\section{The scale and the starting tree}\label{app:cut-tip-splice}
Pass to a subsequence and fix a large constant $L$. Take $W\sim A/(2L)$
a multiple of eight, imposing the additional fixed factorial divisibility
of Appendix~\ref{app:unrestricted-quotient-start} when needed. Put $D=2W+1$.
Choose $Q$ nearest to $n/D$ with the parity of $n$ and write
$n=DQ+2E$. Then $|E|\le W$. The signed remainder $E$ is distinct from
the inner adjustment $e$. The latter also enters the tip residue because it enlarges the inner order by $2e$.
\begin{center}\small
\begin{tabular}{ll}
Symbol in Sections 2--5 & Meaning\\\hline
$n,Q,N,H$ & actual order, quotient order, exterior ranks per side, inner ranks\\
$D=2W+1,\ R=W/2$ & expansion factor and port offset\\
$E,e,b$ & signed remainder, inner adjustment, common shift\\
$h=M-d,\ z_v$ & length deficit ($M=H-1$), depth in an exterior band\\
$\mathcal N,\ x=e(h)$ & matching scale, fraction of levels with $h<T_i$
\end{tabular}
\end{center}
Appendices use local notation. In particular $N$ in F and P counts edges.

\paragraph{Coordinates and terminology.}\label{terms-grid}
A \emph{port} is the endpoint label used by a link between packets.
Its coordinate is the signed offset from the assigned middle label
(Appendix~\ref{app:automatic-midpoint-ports}, local Section 2).
In the inner quotient interval write $M=H-1$ and list ranks in
\emph{folded order} $0,M,1,M-1,\ldots$, stopping before repetition.
The \emph{flanks} of a position are its immediate neighbors in this
list, not necessarily its tree neighbors. A \emph{spike} here is a
designated link from the exterior path to a fixed inner singleton
supplying one of the longest remaining quotient lengths. Its inner
endpoint is also called the spike. The length \emph{deficit}
of a quotient difference $d$ is $h=M-d$, so the cut spike has
$h=-1$. The band depth $z$ below instead measures a vertex's
distance from the inner end of its own exterior band.

The starting construction uses an actual connected tree of order
$2(ND+E-e)$ at the two ends of the label interval, where $N$ is bounded,
$18\le e\equiv2\bmod4$ and $e$ is bounded. Its replacement in the
quotient is an alternating path on the outer $2N$ ranks.
The inner interval has $H=Q-2N\sim Lm$ ranks and expands to $HD+2e$
vertices. If the starting tree uses $\ell$ low positions, all its external
contacts have labels
\[
Dg+\ell-ND+e+W/2+b
\]
for the appropriate outer ranks $g$ and one common shift $b$,
(write this affine function as $P(g)$), except at the unique cut tip, where we change the prescription
as follows. This exception is needed even when $b=0$.

\begin{center}\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{c|c|c|c}
 & Low exterior & Interior & High exterior\\\hline
Quotient ranks & $0,\ldots,N-1$ & $N,\ldots,N+H-1$ & $N+H,\ldots,Q-1$\\
Actual labels & $0,\ldots,\ell-1$ & $\ell,\ldots,\ell+S-1$ & $\ell+S,\ldots,n-1$\\\hline
Low tip & $N-1-j$ & $\longrightarrow N+H-1-j$ & \\
High tip & & $N+j\longleftarrow$ & $N+H+j$
\end{tabular}
\par\smallskip
$S=HD+2e$. The arrows show the two alternatives for the cut edge
in quotient ranks. In either row its length changes from $H$ to $S$.
\end{center}

\begin{lemma}[Joining the two spectra]\label{join}
The cut tip can supply the quotient length $H$ with actual length
$HD+2e$. All other links off the exterior path have length $D$
times their quotient length.
\end{lemma}
\begin{proof}
Put $S=HD+2e$. The two outer bands are separated by the $S$ inner
labels. Their folded edge sums run from zero to $n-S-2$, hence their
lengths run from $S+1$ to $n-1$. For clarity, the folded inventory of
Appendix~\ref{app:automatic-midpoint-ports}, local Section 3, is
as follows. Fold the inner interval from its two outer ends.
The folded sum $s$ adds the two distances to the respective outer ends.
A cross edge of folded sum $s$ has length $S-1-s$. Depth zero
takes sums $0$ through $D+2e-2$. Each depth $i=1,\ldots,H-1$
takes the interval
\[
 [iD+2e,\ iD+2e+D-2],
\]
where the central path realizes its corresponding lengths directly.
The path constructions in that appendix realize these inventories.
The last interval ends at $S-2$ and the skipped sums are exactly
$iD+2e-1$ for $1\le i<H$. Their lengths are $(H-i)D$. In particular $HD$ is already used.
The extreme quotient path accounts for lengths $H+1$ through $Q-1$.
Thus precisely its first remaining length $H$ needs a correction.

Write $R=W/2$, and write $z$ for the deficit from the inner end
of an exterior band. At the tip only prescribe
\[
  z\equiv -1+e-R-b \quad\text{on the low side},\qquad
  z\equiv R+b+e \quad\text{on the high side}\pmod D .
\]
This adds $2e$ to the ordinary band-depth residue on either side.
For a low tip put $z=(j+1)D-1+e-R-b$ and use quotient rank
$N-1-j$. For a high tip put $z=jD+R+b+e$ and use rank $Q-N+j$.
The tip label is respectively $\ell-1-z$ or $\ell+S+z$, where
$\ell$ is the low band size. It differs from the ordinary contact
formula by $-2e$ or $+2e$, respectively. Place the next actual
vertex, a singleton, at inner rank $H-1-j$ or $j$, respectively,
before translating by $N$. Count this singleton before grouping. Its inner port has ordinary coordinate zero relative to $P$. The start itself is constructed with the altered residue, so no occupied rank is moved in isolation. The quotient difference is $H$ and the
actual difference is $S$. Only this edge leaves the tip, since the
cut is inside a chain. The remaining continuation still has room
for the ordinary group. Even if the nominal tip rank is shared by
another exterior contact, each remaining component has a unique
edge back to the connected start. Attach it to its own actual vertex
when restoring the start.

\paragraph{The tip identity.}\label{terms-tip}
Let the start have order $a$ and band sizes $l_1,l_2$. Its folded
alpha order has every edge between bands. In the compressed order an edge $uv$ has length $1+z_u+z_v$. Sum over edges, then subtract twice the sum of all depths. Each band of size $l$ contributes depths $0,\ldots,l-1$, so
\[
 \sum_v(\deg v-2)z_v
 =\sum_{d=1}^{a-1}(d-1)-\sum_{i=1}^2 l_i(l_i-1)
 =1-\tfrac12(a+(l_1-l_2)^2),
\]
using $2(l_1^2+l_2^2)=a^2+(l_1-l_2)^2$. Tail interiors vanish. The tip has coefficient $-1$: increasing its required depth by $2e$ lowers the sum by $2e$. To compensate, increase the free vertex's prescribed depth by $2e c^{-1}\pmod D$, where $c$ is its degree in the start minus two, including the tail edge if attached there. In this branch $0<|c|\le d$, so $|c|\mid d!\mid W$ makes $c$ a unit modulo $D$. Appendix~\ref{app:prescribed-deficits}, local Section 2, realizes the adjusted prescription simultaneously with the other old depths. In the forward construction the preliminary tip is inside
the first chain. Set its deficit to the changed residue. The even
upper continuation keeps this deficit at the new tip. Its width is
a multiple of $D$, so all old residues persist, and the intervening
branch prescriptions use the ordinary formula. The interpolation
works at this entry since the same index and deficit margins apply
to every prescribed residue.

In the shifted construction take the hub high and the tip low
before any reflection of the inner coordinates. Deleting the $2k$
extra arms leaves an even path. Thus the low band exceeds the high
by $2k$. Summing degree minus two on each side gives $-2k-1$ and
$2k-1$. The coefficient of the exceptional tip is $-1$. The
necessary congruence, sufficient by the tip identity, is therefore
\[
 (-2k-1)(-1-e-R-b)+(2k-1)(R+b-e)-2e
   \equiv 1-E+e-2k^2\pmod D .
\]
Indeed $a/2=ND+E-e$ and $l_1-l_2=2k$. Each band has degree
sum $a-1$, giving the two coefficients above after subtracting
twice its size. The ordinary low and high residues are
$-1-e-R-b$ and $R+b-e$ by the affine formula. The extra $2e$
on the tip has coefficient $-1$. Expanding the left side gives
$2k+1+4k(R+b)$, since the two ordinary $e$ terms sum to $2e$.
Subtracting the right side and using $4R=D-1$ gives
\[
 E-e+2k+2k^2+4k(R+b)
 =E-e+k+2k^2+4kb+kD .
\]
Reducing modulo $D$ gives $E-e+k+2k^2+4kb\equiv0$.
We need $b$ divisible by four and $e\equiv2\bmod4$, with $e$ bounded. Write $b=4t$ and solve for $y=16kt-e$ first. The conditions are
\[
 y\equiv-E-k-2k^2\pmod D,\qquad y\equiv2\pmod4.
\]
Since $D$ is odd they give one class modulo $4D$. Choose its representative in $(-18-16k,4D-18-16k]$. Divide $y+18$ upwards by $16k$, so $t=\lceil(y+18)/(16k)\rceil$ and $0\le16kt-y-18<16k$. Thus $e=16kt-y$ has the required residue and lies in $[18,18+16k)$. The interval for $y$ gives $0\le t<D/(4k)$, hence $kb<D$. For $k\ge10^9$ this gives $b/W<3/k$ as required in A.3. Only the congruence is necessary. This choice also controls the shift.

In the general construction allow tip depth above $R_1U+10$. Finally use the cut spike for deficit $-1$ and only $U$ ordinary
spikes for deficits $0,\ldots,U-1$. An exterior contact at distance $j'+1$ from the inner
interval gives ordinary spike depth
$j'+1+h$ at deficit $h$. In the many-contact construction discard
candidate depths within $U+20$ of $j$ before the spacing selection,
increasing the initial branch count by a fixed factor if necessary.
In a backward or star start with repeated spikes, increase the
last lower extension by a multiple of $D$ before cutting, so the tip
deficit exceeds all old deficits by $(2U+50)D$ or more. Take the added width greater than the current order plus $(2U+50)D$. This increases $N$ accordingly while leaving old deficits unchanged. This increases only the fixed tail bound, which is
chosen before the grid in these cases. Where the grid precedes $U$
in the forward construction, the exceptional spike alone need only
have depth at least ten, supplied by the initial index margins.
Its two flanks and its label cost $O(1)$ exclusions on any scale
$s\ge U$, absorbed by increasing $U$. Reserve its flanks as for
the other isolated singletons. A later low site avoids these fixed
positions. If the exceptional spike is low, delete also the bounded
number of high candidates adjacent to it, at cost $O(1/s)$ in each
interval of scale $s\ge U$. At a negative supplying site $a_1$ the ordinary spikes
now occupy depths $-a_1,\ldots,U-1-a_1$, so the first unspent
candidate is still $M-U+a_1$. Skip any blocked positions in order and debit missed lengths to the same repair budget. This proves the claimed join.
\end{proof}

\paragraph{Worked join.}
Here is a finite test of the inventories, independent of the large-parameter existence lemmas. Take $W=4,D=9,e=2,b=-2,N=1,Q=5,E=4$, so $H=3$, $S=31$, $n=53$. Use the quotient path $4,0,3,1,2$ and $\ell=11$. From the low tip 0 run the exterior path $0,52,1,51,\ldots,10,42$, accounting for $52,\ldots,32$. In the other direction use the singleton and then two packets below, adding 11 to every entry:
\[
\begin{array}{c|l|l}
g&\text{inner labels in traversal order}&\text{internal lengths}\\\hline
3&20&\varnothing\\
1&2,28,1,29,0,30,5,25,6,27,3,26,4&19,\ldots,30\\
2&13,12,19,15,18,10,21,9,22,8,23,7,24,14,16,11,17&[1,17]\setminus\{9\}
\end{array}
\]
These partition $[0,30]$. Here $P(g)=9g+4$, the low tip is $P(0)-4$, and the singleton is $P(3)$. The links have lengths $31,18,9$ (the last uses common offset $2$). The exceptional correction matters since $27$ already occurs inside the first ordinary packet.
\section{A common supply of compensating vertices}\label{compensate}
A singleton is a single actual vertex represented by a quotient vertex.
An ordinary group represents a path whose total order is fixed but
whose division into packets may vary. Write $K=10^{22}$ and take
$L>10^9K^3$. Keep the short chains, skeleton vertices and initial
contacts of Section 2 of Appendix~\ref{app:general-asymptotic}. Their short
packet count is $O(Km)$ and the number of remaining long interiors
is $O(m)$. No vertex is added to the target in the following operation.

\begin{lemma}\label{groups}
One can reserve $m$ singleton vertices of degree two between ordinary
groups, each with two ordinary neighbors. All group targets $S_i$ can
still lie in $[KD,3KD]$. The quotient counts $k_i$ can be taken with
the required total, $k_i\equiv S_i\bmod2$ and $|k_i-S_i/D|<3$.
\end{lemma}
\begin{proof}
For each interior of order $S\ge2KD$ put $T=KD$ and
$g=\lfloor S/(T+1)\rfloor$. The sum $G$ of the $g$ is at least
$(HD-O(KmD))/(T+1)-O(m)$ and at most $(HD+2e)/T$.
In particular $H/(5K)\le G\le3H/K$, and there are more than $m$
internal boundaries since their number is $G-O(m)$.
Choose $m$ of them. In an interior with $j$ chosen boundaries
reserve $j$ vertices, one between the respective groups. Divide
$S-j$ as evenly as possible. We have
\[
gT\le S-j\le(g+1)(T+1)-1\le 3gT
\]
for $g\ge1$ and $T\ge3$. The neighboring groups have both ends
available.

Let $X$ be the set of short packets including the chosen vertices, with
orders $2w_x+1$. The order identity gives
\[
\sum_i S_i/D-(H-|X|)
=\sum_{x\in X}\bigl(1-(2w_x+1)/D\bigr)+2e/D<G.
\]
By Appendix~\ref{app:long-region-absorption}, $|X|\le2000Km$ while $G\ge H/(5K)$ and $H\sim mL$. Subtract the displayed excess divided by $G$ from every quota $S_i/D$. The new quotas total $H-|X|\equiv\sum_i S_i\bmod 2$ since $HD+2e$ has parity $H$ and short orders are odd. Round down to the lattices $S_i+2\mathbb Z$. The shortfall is an even integer in $[0,2G)$, so raise half that many distinct floors by two. Each error from the original quota is strictly below three. Thus even the groups flanking reserved vertices have at least $K-2$ ordinary packets.
\end{proof}

In case 4 take the exceptional vertices as low sites. By contraction, all but $o(m)$ of their incident directions lead into singly attached components, at most $(m+1)/C$ of which have more than $C$ skeleton vertices. Hence one can pair $\lfloor\eta H\rfloor$ bounded-degree contact roots with as many reserved singletons, for sufficiently small fixed $\eta$. Exclude one true leaf for parity first. Keep both edges of each compensator when cutting the placement forest. A contact root and its compensator have the same packet width zero. Opposite tilts (the two complementary label changes in Lemma~\ref{tilts}, p.~\pageref{tilts}) therefore preserve label density in each width class. The contact contributes $a(2d-1)$ to length density while all incident internal edges together cost only $O(a^2)$ in $C^1$ per pair.

Case 3 pairs the compensators with branching vertices instead. Appendix~\ref{app:fork} proves the slope surplus and specifies the substitutions. Both cases complete the same edited random pools simultaneously for every endpoint pairing, as required in Section~\ref{interfaces}.

\section{Simultaneous rounding for the placement forest}\label{round}
The incidence and count objectives must hold together even when
the maximum pair weight tends to zero arbitrarily slowly.
Here ${\mathcal N}$ is the
matching scale, independent of the starting-tree notation. All bounds
on row sizes and all positive probability floors are fixed as ${\mathcal N}$ grows.

\begin{lemma}[Simultaneous rounding]\label{joint}
There are $O({\mathcal N})$ components and $O({\mathcal N})$ numerical slots. A row uses
its component index and a bounded set of distinct slots. Each slot $x$
has an availability event of probability $p_x\ge p_*>0$.
There are $O({\mathcal N})$ independent trials. Each event uses boundedly many
trials and each trial occurs in boundedly many events, including the
eligibility events below.

There are finitely many cells. A cell has $\Theta({\mathcal N})$ potential positions
with a common positive eligibility probability, and its expected number
eligible exceeds its number of variables by $\Omega({\mathcal N})$. Eligible
positions are physically disjoint. In each cell inject its variables
uniformly into the eligible positions, independently between cells
given the trials. Independent orientations are permitted. Each component
sees boundedly many variables and each variable belongs to boundedly
many components.

For every component $i$ and every fixed local assignment $u$,
including the orientations, let $w_{ir}(u)$ be the nonnegative weight
of row $r$ with numerical slot set $S_{ir}(u)$. These depend only on
$u$. We require, uniformly in $i,u,x$,
\begin{equation}\label{aggregate}
 \sum_r w_{ir}(u)\le1,\qquad
 W_i(x;u):=\sum_{r:\,x\in S_{ir}(u)}w_{ir}(u)\le C/{\mathcal N}.
\end{equation}
The second inequality applies to the aggregate over all rows of
the component at $x$. A bound on individual rows would not suffice. For comparison draw the variables independently from the full
lists, ignoring eligibility. Assume the following under that comparison.
The mean load at $x$ is at most $p_x$, and the largest mean weight
$\lambda_{\mathcal N}$ through any two distinct numerical slots is $o(1)$.
Only the independent comparison has to satisfy this pair condition.

Allow polynomially many nonnegative scores. Each
score is a sum of row contributions bounded by a fixed constant
per row, uniformly over scores. A contribution can depend on the local assignment and
boundedly many additional trials specified by that assignment and
the row, but cannot inspect the rest of the injection. For each score, trial
and component, require that the mass querying that trial as an extra
test is at most $C/{\mathcal N}$ for every local assignment. Include ordinary
scores with no extra tests. The target is the comparison sum using
the conditional expectation of the score given the row's slot events,
with variables held fixed and trials fresh. Impossible requests
contribute zero.

For every fixed $\varepsilon>0$, with probability tending to one
there exists a matching on the available slots attaining all targets
within absolute error $\varepsilon {\mathcal N}$.
\end{lemma}

\begin{proof}
Use the following common calculation for scores and loads. Delete rows with two slot events sharing a trial. Their comparison mass is $o({\mathcal N})$ by the pair bound on $O({\mathcal N})$ pairs. For each local assignment delete rows whose slots touch any eligibility trial of their own assigned positions. By \eqref{aggregate} the cost per component is at most $KC/{\mathcal N}$, since those trials touch at most a constant $K$ slots. For each score separately zero contributions whose extra tests touch those eligibility trials, at the same cost by its trial bound. Drop local assignments with repeated positions in a cell or overlapping eligibility trials of distinct variables. Their comparison probability is $O(1/{\mathcal N})$ per component by bounded participation. Shared variables within a component count once. All deletions together change each target by $o({\mathcal N})$.

For an actual assignment multiply each remaining row weight by $\prod_{x\in S}\mathbf1_x/p_x$, using its slot set $S$. To study a slot $x$ use only rows through it and omit $\mathbf1_x$ but retain $1/p_x$, so this modified load dominates its actual load. Given the trials, take the expectation over injections and orientations of either a total score or this modified load. In cell $c$ with $M_c$ positions, $Z_c$ eligible, and eligibility probability $q_c$, the local injection law for $j_c$ distinct specified images has density relative to independent full-list sampling
\[
 \prod_c \frac{M_c^{j_c}}{(Z_c)_{j_c}}\prod_v\mathbf1_{\{\text{image of }v\text{ eligible}\}},
\]
with falling factorials. Simultaneously $|Z_c-q_c M_c|\le {\mathcal N}^{2/3}$ except with probability $\exp(-\Omega({\mathcal N}^{1/3}))$ by bounded differences. On this event injections exist. Replacing the factorial ratios by $q_c^{-j_c}$ gives a function $F$ of independent trials defined even on bad counts. The relative error on good counts is $O({\mathcal N}^{-1/3})$ uniformly, since only boundedly many images occur locally. In expectation the new eligibility factors cancel by disjointness. The slot factors then give exactly the retained comparison score, or for the modified load the retained comparison mass divided by $p_x$, at most one.

Here is why this replacement avoids joint injection estimates. Each summand of $F$ uses boundedly many trials with bounded multipliers. Bound the change at one trial by a constant times the comparison mass of terms using it. For a score the bounds sum to $O({\mathcal N})$ and each is $O(1)$ by \eqref{aggregate}, the extra-test bound and the $O(1/{\mathcal N})$ probability of hitting a specified eligibility trial per component. For a modified load the bounds sum to $O(1)$ and each is $o(1)$. The indicator at $x$ is absent, any other slot contributes at most the maximum mean pair weight, and eligibility contributes $O({\mathcal N}\cdot {\mathcal N}^{-1}\cdot {\mathcal N}^{-1})$ by the pinned bound in \eqref{aggregate}. Thus the squared bounds sum to $O({\mathcal N})$ and $o(1)$ respectively. Bounded differences gives exponential tails at fixed linear tolerance for every score, and variance $o(1)$ uniformly for modified loads.

Conditional on trials with good counts, exposing the cell permutations and orientations costs bounded increments for scores and $O(1/{\mathcal N})$ increments for modified loads. Couple two next images by transposition, affecting boundedly many components. There are $O({\mathcal N})$ exposures. Thus all scores differ from their targets by $o({\mathcal N})$ simultaneously with high probability. For loads, set them to zero on bad counts. The expected positive excess on good counts is bounded by the conditional standard deviation $O({\mathcal N}^{-1/2})$, the uniform $O({\mathcal N}^{-1/3})$ approximation error and $\sqrt{\operatorname{Var}F}=o(1)$ by Cauchy--Schwarz.

At a component index fix its local assignment and use fresh trials. The mean is at most one and the variance $O(1/{\mathcal N})$ by the $O(1/{\mathcal N})$ slot influence bounds. For the actual law on good counts the displayed density is bounded by a constant even before averaging trials. Apply this bound to the nonnegative excess and average the fixed-assignment estimate to get $o(1)$ here too.

The sum of positive excesses is $o({\mathcal N})$ in probability by Markov's
inequality. Trim incident weights greedily until every load is at most
one. The lost mass is at most this sum and hence costs $o({\mathcal N})$ for
\emph{every} bounded score at once. To control all numerical pairs, condition on any trial outcome with good
counts. For a fixed pair the uncolored weight has conditional mean
at most $C_0\lambda_{\mathcal N}$ since the local density displayed above is
uniformly bounded by a constant $C_0$. One transposition or orientation
change alters this weight by $O(1/{\mathcal N})$ by \eqref{aggregate}.
Thus, uniformly in those trials, exceeding $C_0\lambda_{\mathcal N}+{\mathcal N}^{-1/3}$
has probability at most $2\exp(-\Omega({\mathcal N}^{1/3}))$ per pair.
A union bound over $O({\mathcal N}^2)$ pairs and the bounded slot multipliers
give maximum pair weight $o(1)$ even before trimming. Component
and slot pairs have load $O(1/{\mathcal N})$. Freeze all the trials, marks and scores at this point. The remaining
hypergraph has $O({\mathcal N})$ vertices (including component indices), bounded
edge size $r$, loads at most one and maximum pair weight $p=o(1)$.
Only available slots occur. Apply Lemma~\ref{roundboth} with deterministic availability and constant score bound. Indeed each total is $O({\mathcal N})$ by the component loads. The scores are fixed before the new Poisson counts are drawn, so conditioning on our earlier choices is legitimate. Together with the preceding $o({\mathcal N})$ errors this gives absolute error $\varepsilon {\mathcal N}$, using tolerance $\varepsilon {\mathcal N}/2$ at this last step.
\end{proof}
\paragraph{One round by hand.}
For two rows $\{i,x\},\{j,x\}$ of weight $3/5$ each, trim the second to $2/5$, losing exactly the excess $1/5$. Pad $i,j$ by singleton weights $2/5,3/5$. For a real row of weight $w$ the Poisson clocks meeting it have total rate $2-w$. Its expected matching gain is $tw e^{-t(2-w)}$ (one ring on it alone), and its mean surviving weight before trimming is $we^{-t(1-w)}$ (no rings, then multiplication by $e^t$). This illustrates the local calculation in Lemma~\ref{roundboth}, not its vanishing pair-weight hypothesis.

\subsection{Application to the placement forest}
We check the inputs on the main scale ${\mathcal N}=Q$ or $H$. This step uses
the tree decompositions and the uncolored density calculations of
the appendices. The rows for a component are all its local placements,
with their conditional probabilities. Count a marker pair as one
variable with an orientation, also if its ends belong to different
components. Its degree of sharing is at most two. The component
bound is fixed before ${\mathcal N}$ tends to infinity.

\paragraph{Point estimates after exposure.}
Condition on the level and the local mark cells as specified
in the comparison law. To bound individual point masses expose the
transition indicators and latent coordinates outside the independent
windows. On nine uniform transitions the eight internal labels are
independent before subtracting the gap law. Its probability at any
tuple is $O({\mathcal N}^{-8})$ and its support has original point probability
at least ${\mathcal N}^{-8}$. Choose its mixing weight small enough to leave
at least half the mass at every such tuple. The remaining law is
bounded above by twice the original product law. In a selected gap
only the two independent central endpoints remain. The isolated
deletion uses latent labels and coins, before adding the noise.
Thus a fixed list of $j$ mobile labels has point bound $C_j{\mathcal N}^{-j}$
in either forest. The bound also holds when fixing any local marks.
In particular, at fixed local marks each ordinary label request
has mass $O(1/{\mathcal N})$ at a prescribed value. For a difference with
one fixed neighbor there are at most two mobile values, and for
two mobile endpoints there are at most $2{\mathcal N}$ pairs of mass
$O(1/{\mathcal N}^2)$ each. A bundled request implies its label request.
Summing these bounds over the bounded number of roles, rather
than counting rows, proves \eqref{aggregate} for these placements.
The true conditional independence is between blocks, not necessarily
between the coordinates of a retained eight-position block.

Root the forest of blocks before deleting gap interiors. For an
exclusion set of size $\epsilon {\mathcal N}+o({\mathcal N})$ in either inventory, test a
block only on its own coordinates, its edge to its predecessor and
its fixed neighbors. The block size is at most eight, the number
of tests is bounded independently of the component cutoff, and each
tested form has a nonzero mobile coefficient. Thus at most
$C\epsilon+o(1)$ probability is lost at that step, uniformly in
earlier values. Sequential renormalization increases the joint
probability on any specified $j$ blocks by a factor at most
$(1-C\epsilon-o(1))^{-j}$, by summing from the last specified block
backwards. This gives total variation $O_j(\epsilon)+o(1)$ for those
blocks and preserves the point bounds. Use the same estimate for
forbidden neighborhoods by enlarging the exclusion size by a fixed
factor. Reject internal collisions afterwards. They impose a nonzero
linear equation up to signs, since each mobile coordinate has at most
one fixed or marked neighbor and distinct edges inside the forest
have different supports. Equal labels in the comparison assignment
of different mark variables cost $O(1/{\mathcal N})$ per bounded component.
The collision constants may depend on the final component bound.

\paragraph{Slot pairs and numerical trials.}
Two nonproportional forms at fixed signs have joint mass $O({\mathcal N}^{-2})$
in a component by solving for two coordinates. For the additional boundary placements in
Appendix~\ref{app:fork} the offsets are independent conditional on
the base and orientation. These placements use no marks.

The only proportional distinct requests in the forests are a label
$y$ and a length $|y-z|$ to a fixed neighbor. If $z$ is on the
finite macroscopic list use a single slot. For the other fixed
neighbors a prescribed pair determines at most two possible ranks
$z$. If their maximum incidence is $d_{\mathcal N}$, the pair weight summed
over all components is $O((1+d_{\mathcal N})/{\mathcal N})$. In the integrable case
$d_{\mathcal N}=o({\mathcal N})$ by truncation. In the concentrated case, take limits
of the ordered incidence fractions. Their sum is bounded. Truncate
this series after a fixed term with tail smaller than the tolerated
loss divided by the component bound. Let the truncation index for
the diffuse part tend to infinity sufficiently slowly that the
intervening sum stays within this allowance. Drop components touching
that intermediate list, keeping their marks. The remaining maximum
outside the fixed list is $o({\mathcal N})$. For an injected mark at most one
variable owns a given rank. In the independent comparison its
expected number of owners is $O({\mathcal N})O(1/{\mathcal N})=O(1)$. This proves both
pair bounds. At a given length the extra separator tests
add at most $O(\epsilon)+o(1)$ by the point estimate per incidence.
Use the same unbundled color and take $\epsilon$ within the slack.
There is no need to divide by a partner probability at a pin.

\paragraph{Eligibility and loads.}
Use the disjoint numerical pairs wholly in each permitted interval.
Every retained cell has positive limiting width. With $v$ variables
and $s$ available candidate pairs prescribe eligibility probability
$v/s+\kappa$ for fixed sufficiently small $\kappa>0$. This gives
linear surplus even when the cells overlap. Use categorical thinning
on a shared pair. Protect the intervening
position using Appendix~\ref{app:joint-contact-rounding}, local Section 4.
Only the two actual ranks of an eligible
pair are charged as occupied. The additional position needs protection
against short packets. It remains available for an ordinary packet.
The probabilities refer to all eligible pairs, including the excess.

Every slot test uses boundedly many raw trials. For the low-site candidates
the assignment from labels to lengths is one-to-one. At a bundled
length there are at most two candidates per site and a fixed number
of listed sites. At any pair there are finitely many cells. These
observations also bound the number of events using a given trial.
For each width bin and receiver class take the prescribed marginal
plus a positive floor on its support, within the slack of the
color budgets. Keep the completion probabilities unchanged where
prescribed. For slots of tiny or zero demand this distinction
avoids dividing by a vanishing probability.

Before pairing, each first moment uses at most one mark per edge.
Thus pairs may be chosen after concentration of the component
sums. At any one pin the summands from independent components
are bounded by $C/{\mathcal N}$ and there are $O({\mathcal N})$ summands. Bounded
differences gives simultaneous errors below any fixed positive
tolerance at all pins. In both cases use (2)--(5) of Appendix~\ref{app:general-asymptotic}. Take mesh approximation
errors in the length bounds before fixing cell masses. The short
bins and receivers are not marks and incur no cell discretization
error before local exclusions. After fixing the cells take the
separator loss, empirical errors and extra floors within the
remaining tolerances. The per-coordinate renormalization above
allows that order of choices. The estimate for the incidence
objectives is given in Section~\ref{interfaces}.

\paragraph{Margins for the low-site construction.}\label{terms-margins}
Write $x$ for the boundary fraction denoted by $e(h)$ in
Appendix~\ref{app:boundary-segments}. It is unrelated to the
integer remainder in Section~\ref{app:cut-tip-splice}. At depth
or deficit $h$, $x$ is the fraction of dyadic levels with $h<T_i$.
Put $\gamma=.04$, $r=10^8$,
$f=\max(0,1-11x)$ and $u=1-x-f=\min(10x,1-x)$.
Suppress the arbitrarily small profile errors for the calculation.
The path family in Appendix~\ref{app:boundary-segments} costs at most
$(1+1/r)u$ per side. The three-vertex estimates there add at most
$.75\gamma x$ high and $3.6\gamma x$ low. High contacts add
$(1-\gamma)x$ high. Thus the two label envelopes are
\[
\begin{aligned}
 f+(1+1/r)u+(1-\gamma+.75\gamma)x
 &=1-.01x+u/r\le1-.009x,\\
 f+(1+1/r)u+3.6\gamma x
 &=1-.856x+u/r\le1-.85x .
\end{aligned}
\]
Both bounds use $u/r\le10^{-7}x$. At a regular label the budget including both
completion colors is at most $(1-\beta)L_y$ up to the profile
errors, where $L_y$ is the smoothed one-label density. The
probability of an active flag is already included in the interior
color. A further primary receiver is needed only for its neighbors.
Their charge is absorbed by the receiver profile on the middle
interval by choosing the flag rate much smaller than $G/H$.
At boundary fraction $x\ge .01$ the label gap $.009x$ covers
the repair rate $\beta/1000$ for small $\beta$ and also $.0001$
on the initial scales where $x=1$. At $x<.01$ either $L_y\ge.5$
and the deletion saves $\beta/2$, or the regular
envelope $f=1-11x>.89$ leaves $f-L_y>.89-.5=.39$. A regular short or mark triple
meets at most three high contacts including its flanks.
On its support $x\le.1$ up to arbitrarily small errors. Even an
additional bundled length costs at most another $.1$ in this test.
The union bound leaves at least $1-3(.1)-.1=.6$ before errors, so losses below $.2$ leave more than $.4$. Use the bounded proposal and thinning rule of
Section 4 of Appendix~\ref{app:joint-contact-rounding}.

At a length the total regular and special unscaled request is at
most $f+\gamma x+u-\Pr(D_0)$ up to profile errors, where $\Pr(D_0)$
denotes that length's reserve probability. Adding the contact cost
$(1-\gamma)x$ gives $1-\Pr(D_0)$ since $f+u+x=1$. The available fraction $a=1-\Pr(D_0)-(1-\gamma)x$
is at least $\gamma/2$ since $x\le1$ and the completion
density is chosen with $\Pr(D_0)\le\gamma/2$.
For unscaled demand $w\le a+\epsilon$ this gives
\[
 a-(1-\sigma)w\ge\sigma a-(1-\sigma)\epsilon
 \ge .02\sigma-\epsilon .
\]
This includes the length part of a bundle. Use
$1/l,Z,\omega$ sufficiently small compared with this room.
For the reverse estimates outside the reserve support, both
ordinary endpoints survive the cutoff for deficits at least
$4T_i+2$. The uncertain levels have $T_i$ within a constant factor
of the deficit, hence cost $O(1/l)$ in the average. A single
deletion never removes a length there. The loss on an interval
of scale $S$ in the main range is consequently
$O(b+Z+1/l+\omega+\sigma)S$ plus the special path approximation
error and an arbitrarily small multiple of $H$. Choose the latter
after the least main ratio $S/H$ is fixed. These are the interval
scores used in Section 7 of Appendix~\ref{app:general-asymptotic}.

For the alternative margins see Appendix~\ref{app:fork}.

\paragraph{Other objectives and the small scales.}
A neighboring color query specifies boundedly many possible receiver
ranks per trial. Each such query therefore satisfies the same
extra-test condition. Cumulative length counts, covered order,
selected windows and prescribed cell counts are bounded row scores
with no extra trials. Include them simultaneously, using
Lemma~\ref{joint}. On each earlier dyadic scale use its
separate numerical colors and the local version with no injected
variables. For the infinitely many possible scale indices one needs
a summable error rather than just convergence in probability.
With pair weight $O(1/S)$ there, a pinned load with its own trial
omitted has bounded differences $O(1/S)$ in $O(S)$ trials.
The fixed shrinkage leaves a fixed margin. The union bound is
$O(S\exp(-cS))$ per scale, and deterministic sparse rounding
applies past a uniform threshold. Use the early fixed constants
as specified in Appendix~\ref{app:fork} or local Section 7 of
Appendix~\ref{app:general-asymptotic}.
The sum over doubling $S$ can be made arbitrarily small. The main
matching uses the original trials without conditioning on successful
small matchings. Disjoint colors and a union bound suffice.

\section{Cell errors and exact completion}\label{interfaces}
\paragraph{A fixed-cell estimate.}
For a receiver slot $z$ and its left or right neighbor $y$, let
$L_C(z)\le R_z$ be the scaled row load from a specified cell.
Set $U_y=\sum_j t_j X_{j,y}$. Then
\[
\left|\sum_{z:R_z>0}L_C(z)(U_y/R_z-\mu)\right|
 \le\sum_z |U_y-\mu R_z|.
\]
For zero receiver probability the corresponding load is zero.
If $R_z$ and $U_y$ have respective profiles $rF_z$ and $\mu rF_y$
with total absolute errors at most $\alpha H$ each, the right side
is at most $(1+|\mu|)\alpha H+|\mu|r\sum_z|F_y-F_z|$.
The sum of neighboring variations is $o(H)$ for a fixed smoothed
profile. This argument also applies with arbitrary signs on the
terms, as needed for the common shift. After the mesh is fixed,
choose $\alpha$ relative to the smallest positive cell mass and
$G/H$. No pointwise lower bound on $F_z$ at an end is needed.

For the conditional incidence objectives the trial overlap charge
has a similar direct bound. For each receiver slot there are at most
$a_*$ further slots whose tests overlap its neighboring test. If
the maximum comparison pair load is $\lambda_H=o(1)$, dropping
these rows costs at most $a_*H\lambda_H=o(H)$ for fixed $a_*$.
For a row with at most $u$ local marks, each of whose trials meets
at most $v$ slots, the uniform conditional bound $C/H$ per slot
in one component gives cost at most $uvC/H$ there. These constants
may be large after fixing the separator and the finite list of sites.
This reasoning applies to integrated scores.

\subsection*{From placements to full inventories}

Fix the completion tolerance first. On the original probability space
intersect the following events, before choosing a matching.
\begin{enumerate}
\item The initial pools admit completion after \emph{every} allowed
edit, and, for paths, for \emph{every} pairing of surviving endpoints.
\item The original greedy lists have the asserted sizes for every
permitted neighbor tuple and both parities. The pool counts meet
their prefix and cell tolerances.
\item The small-scale placements succeed and a single main matching
meets the prefix, count, mark and incidence scores. For the main
matching use Lemma~\ref{joint}, with per-score error below
the smallest fixed main-scale tolerance. For an upper bound on
missed order include covered order, not just component count.
\end{enumerate}
No conditioning on a successful later selection is required. The
first two failure probabilities tend to zero. The third is bounded by
$o(1)$ plus the summable early-scale tail of Section~\ref{round},
which we take below $1/4$. Thus the intersection is nonempty.
Fix one outcome and its placements. In the remaining argument a
list is debited for every already used resource it can meet. A list
for $d$ assigned neighbors loses at most one candidate per used label
and $2d$ per used length. The remaining choices need no new
probabilistic independence.

\paragraph{Clearance and exact counts.}
In local Section 6 of Appendix~\ref{app:general-asymptotic} define clearance
before the middle flags, excluding the earlier high contacts (or short colors of Appendix~\ref{app:fork}) and
their flanks. A flag is a subset of the reserved interior labels.
Its neighbors are clear by construction and must be receivers.
If $X_y$ is the regular short probability and $p_y$ the flag
probability, excluding competing proposals through distance two gives
forced probability
\[
 C_z=X_{z-1}+X_{z+1}+p_{z-1}+p_{z+1}
\]
in folded coordinates, with absent terms zero. These events are
disjoint. Count $C_z$ inside $R_z$ and top up only $R_z-C_z$.
A flag consumes no further label probability. This convention is
essential since the flag probability is fixed before the single
deletion margin. The two budgets of Appendix~\ref{app:joint-contact-rounding},
Section 4, now apply with precisely the probabilities in the cell
estimate above.

For long lengths of deficit $s$ the four shares in local Section 5 of Appendix~\ref{app:general-asymptotic} are $f_s,u_s,.04e_s,.96e_s$ and sum to one.
The three-vertex measure uses ordered tips of deficits $h,k$ with
weight $w_{hx}w_{kx}/(2\sum_j w_{jx})$ at center depth $x$,
in the concentrated case, where $w_{hx}$ spreads $.04e_h$ uniformly on $[.6h,.8h]$ within
one dyadic interval. Summing both tip orders gives exactly $.04e_h$
before collisions. For integrable degrees use the entire $e$ share of Appendix~\ref{app:fork} instead. The alternating paths provide the $u$ share by
Section 1 of Appendix~\ref{app:boundary-segments}. Taking the small-scale
constants before $L$ as in Section 7 of Appendix~\ref{app:general-asymptotic}
leaves fewer than $10^{-4}p_1^2 S$ repairs on an early interval
$[S,2S)$ and at most $\delta S$ elsewhere. A pair for $h$ can
conflict only with previous repairs of deficit at least $2h/3$.
Thus only the same and preceding intervals matter. Each earlier
pair excludes at most two choices. At the changeover the stronger
$p_1$ supply still applies throughout the overlap. This pays every
length outside the completion support.

With $t$ holes selected and $c$ opened for repairs, $6t-2c$ positions and $7t-c$ edges remain. Thus the additional cancellations in Appendix~\ref{app:general-asymptotic}, local Section 8, fit since $\beta$ follows $q$. Each central singleton or pair leaves room on both sides for the middle lists. Let $T$ denote the quotient and $U$ the assigned vertices after filling every
$Q(Q-1)/2$ modulo two. For the calculation let $T$ denote the quotient and $U$ the assigned vertices after filling every
cancelled hole, $F$ the edges already paid, $E$ the endpoints of
the intact holes, and $D'$ the unused lengths. The unassigned
vertices have degree two, and each endpoint has one incident
edge still to pay. Consequently
\[
 \sum_{d\in D'}d\equiv \binom Q2-\sum_{v\in U}\deg_F(v)g(v)
 \equiv \binom Q2-\sum_{v\in U}\deg_T(v)g(v)+\sum_{v\in E}g(v)
 \equiv\sum_{v\in E}g(v)\pmod2 .
\]
This leaves exactly $2r',6r',7r'$ endpoints, labels and lengths for $r'$ intact holes. Choose $\beta$ so the $O(\beta H)+o(H)$ edits fall within tolerance on the interval of order $\Theta(H)$. Appendix~\ref{app:bare-path-completion}, local Section 1, applies to this very pairing.

\paragraph{Recovering every group.}
Appendix~\ref{app:general-asymptotic}, local Section 9, routes integer demands of magnitude at most $(r+11)D$ per connection. Each connection has $B$ marked pairs. By Appendix~\ref{app:joint-contact-rounding} their entire folded triples are disjoint, even between cells. Their middle positions are protected from shorts, including flags. Thus each triple gives a two-edge walk of ordinary groups, with intermediate group arbitrary. Keep loops and parallel edges as distinct boundary occurrences. Split each demand evenly into integer shares on its walks, oriented along the walk with the appropriate sign. Intermediate contributions cancel and each edge carries at most $\lceil(r+11)D/B\rceil<.009W$ for large $W$. Unused edges initially carry zero.

The connection graph is connected by local expansion and the common graph on designated groups. Take the first walk of each connection. Their union connects every group and thus contains a spanning tree. The second walks give another, edge-disjoint from the first. Section 1 of Appendix~\ref{app:automatic-midpoint-ports}
adjusts an integral flow using these trees. Its Sections 2--6 and
the shift calculation of Appendix~\ref{app:integrable-skeleton-degrees},
Section 3, realize the prescribed orders. Each group is a path
with its original two external links, so changing the internal
division preserves the tree. Lemma~\ref{join} gives the exact partition of the spectrum.

\begin{proof}[Conclusion of the proof of the main theorem]
Suppose there were failures of unbounded order. Section 1 reduces
them to a subsequence with both skeleton size and mean length tending
to infinity. With uniformly integrable skeleton degrees use the three-arm construction
of Appendix~\ref{app:fork}. Otherwise use the low sites and compensators of Section~\ref{compensate}.
In either case Lemma~\ref{joint} gives
one matching meeting all the required scores. The estimates of this
section give the common integer completion on that same
placement. The order transfers and Lemma~\ref{join} recover a
graceful labeling of the original tree, a contradiction.
\end{proof}

\clearpage
\phantomsection\label{contents}
\noindent\textbf{Guide to the detailed constructions.}
\hyperref[terms-structure]{Skeleton, packet and quotient}
(p.~\pageref{terms-structure}) precede the reduction.
For \hyperref[terms-grid]{ports, flanks, spikes and the two coordinates}
see p.~\pageref{terms-grid}. The \hyperref[terms-tip]{tip identity}
is on p.~\pageref{terms-tip} and the \hyperref[terms-margins]{boundary
margins} on p.~\pageref{terms-margins}.

\begingroup\small
\newcommand{\road}[2]{\par\noindent\makebox[4.2em][l]{\textbf{\ref{#1}}\hfill\pageref{#1}\quad}#2\par}
\medskip\noindent\textbf{Section, page and role in the proof.} Local section numbers restart within each construction. For the case split and the two independent exclusions see Proposition~\ref{cases} on p.~\pageref{cases}. For the common rounding and final accounting see Sections~\ref{round} and \ref{interfaces}.
\medskip
\road{app:general-asymptotic}{Build the placement forest, budget its colors and prove group balance.}
\road{app:fork}{Replace hub contacts by three-arm trees when degree tails vanish.}
\road{app:integrable-skeleton-degrees}{Track the common shift through the two neighboring increments.}
\road{app:bounded-degree-arbitrary-chains}{Construct the start in either direction along a chain.}
\road{app:concentrated-leaves}{Count losses at fixed sites and repair the longest differences.}
\road{app:unrestricted-quotient-start}{Select a start before fixing the final grid.}
\road{app:prescribed-deficits}{Control the tip and contact depths simultaneously modulo $D$.}
\road{app:alpha-tail-merge}{Merge two alpha orders while retaining one temporary tail.}
\road{app:hub-walk-bias}{Correct the length density without changing the label marginals.}
\road{app:stationary-chain}{Pass to integers and reserve eight positions for a seven-edge gap.}
\road{app:boundary-segments}{Shield regular groups from consecutive demands at the ends.}
\road{app:long-region-absorption}{Use 24 permutations so every smaller side has at least its size in crossing edges.}
\road{app:sparse-objective-rounding}{Specify where the deterministic form of weighted rounding applies.}
\road{app:joint-contact-rounding}{Reserve labels and lengths together, protecting whole triples for routing.}
\road{app:bare-path-completion}{Complete the edited pools for every pairing satisfying counts and parity.}
\road{app:automatic-midpoint-ports}{Realize integer flow by changing packet orders at fixed link offsets.}
\road{app:isolated}{Implement the two returns beside an isolated short packet.}
\medskip
\road{fixedcase}{Restore the long chains of a fixed skeleton by prefix corrections.}
\road{dense}{Round a fractional matching while controlling both signs of all score errors.}
\road{completion}{Absorb remaining leaf requests at distinct parents using parity switches.}
\road{parents}{Apply that completion to a forest or to many copies of one rooted tree.}
\road{ports}{Prepare signed labels and distinguish two attachment sites.}
\road{anchorsec}{Construct a linear range of labels at a single prescribed root.}
\road{shared}{Compress long internal chains and restore their labels in sections.}
\road{payments}{Spread the cost of corrections over smaller leaf piles.}
\road{degree}{Pack pairs in sorted order and exclude any linear maximum degree.}
\road{power}{Handle repeated parents using longer reflection paths and weighted tests.}
\road{positive-density}{Place the remaining large sites near the ends and close the final inventory.}

\paragraph{Three checks when moving between sections.}
\emph{Which tree?} The quotient contains an alternating path in place of the start. In E the local quotient order is only $H$, so link lengths $D,\ldots,(H-1)D$ are supplied by the full quotient, including links to the exterior. The interior alone need not be connected. In F the seed is an actual smaller tree, and in J--P the internal tree is obtained by removing the original leaves once.

\emph{Which randomness?} In A.1, fix the hole density and its edit tolerance before the flag rate and deletion budget. Fix the finite mesh before asking for small errors per cell. Lemma~\ref{joint} first averages over independent comparison assignments, then controls actual injections. Only after freezing an outcome do we draw the Poisson counts of G. In D.3 the pairing may depend on the pools: the estimates must hold simultaneously before a pairing is selected.

\emph{Which error scale?} If $s$ ranges over dyadic scales from a fixed $U$, an error $o(H)$ alone says nothing about the earliest intervals. A.5 and I use summable failure bounds there. At scales $s\ge cH$ with fixed $c>0$, requesting error $\varepsilon cH$ suffices for error $\varepsilon s$. In O, where many leaves share one parent, the number of deleted positions must also be tested with parent multiplicities. In P, small means $N^{o(1)}$, much stronger than $o(N)$.
\endgroup
\clearpage\appendix
\begingroup\small\setlength{\parindent}{1.2em}
\setlength{\emergencystretch}{4em}
\section{The two degree regimes}
\subsection{Escaping degree mass and the concentrated construction}\label{app:general-asymptotic}
Use the following choices for case 4 and the substitutions of Appendix~\ref{app:fork} for case 3. Both use the grid and bias of Appendices~\ref{app:stationary-chain} and \ref{app:hub-walk-bias}. At large hubs reserve a label together with its length as in Appendix~\ref{app:concentrated-leaves}.

\subsubsection*{$1.$ Reduction and starting assignment}
Take $H_0=X_j$ of Proposition~\ref{cases}, allowing $o(m)$ extra vertices. Put $r=10^8,B=10^{12},K=10^{22}$. Use Sections~\ref{app:cut-tip-splice}--\ref{compensate} with $L>10^9K^3$. In the possibly reflected folded order the cut pays deficit $-1$ and the $U$ ordinary high spikes pay $0,\ldots,U-1$. Require both preliminary tip margins at least $(R_1U+30)D$, increasing $N_0$ before $L$ in the forward case. All spikes have inner numerical depth at least $R_1U$. Section 7 below fixes $U,R_1$ before $L$.
\textbf{Choosing the start.} Suppose some edge of length $\Omega (A)$ is within bounded skeleton distance of a vertex $x$ of diverging degree. Minimize the number of intervening edges, so all intervening degrees are bounded and the intervening edges have length $o(A).$ If there is a vertex of degree $\Omega (m)$ adjacent by one actual edge off this path to an intermediate vertex, we may end at it instead, as in Appendix~\ref{app:concentrated-leaves}, \S{}2. Thus either $x$ has degree $\Omega (m)$ or the immediate off-path neighbors of the intermediate vertices have total degree $o(m).$ All intermediate vertices include the near end of the long edge when different from $x.$ Use the shifted $2k-\mathrm{arm}$ start there, with $x$ low in our coordinates. The old portion including the arms is $o(A)+O(1).$ The required tail is at most a fixed constant times $D,\allowbreak $ since there are boundedly many prescribed pieces. The constant depends only on the path order in skeleton edges, the fixed $k$ and starting margins once the old portion is shorter than $D.$ Thus choosing $L$ sufficiently large leaves the required tail and $3KD$ of continued chain. Choose the $2k$ auxiliary and $U$ ordinary spike arms with total skeleton order $o(m)$ by averaging. Add $x$ to $H{_{0}}$ if necessary. Only $x$ in the assigned part can then have degree $\Omega (m).$ All other assigned vertices together have $o(m)$ incidences.

Otherwise apply Appendix~\ref{app:unrestricted-quotient-start}, local Section 2. Assigned skeleton vertices and their immediate neighbors then have bounded degrees. Reflect if necessary to put the spikes high.

In the first case if deg $x=\Omega (m)$ use $x$ as first supplying site. Otherwise we can use an outside site at low label $2,\allowbreak $ having at most $x$ as a previously assigned neighbor, with a diverging number of suitable arms. We justify this supply below. In either construction the extreme path represents a connected assigned tree, including the spikes. Exterior contacts have labels outside the inner interval. Common shifts are already included in the choice of start. All lengths remaining to pay have $1\le d\le M-U.$

\subsubsection*{$2.$ Quotient roles, low sites and initial omissions}
Use singletons at all remaining skeleton vertices, at all true leaves and at the first remaining actual vertex on every unused direction at a site of $H{_{0}},\allowbreak $ including $x.$ On a continued chain beyond a spike this rule may prescribe one extra singleton. Give the last vertex before a true leaf a singleton too. Shared positions are counted once. Beyond the exceptional singleton retain an ordinary continuation. Reserve its two folded flanks on isolated receivers as for the other spikes. A bounded number of cut ends can have an ordinary vertex next to a fixed vertex for this reason. Decompose short chain interiors as in Appendix~\ref{app:long-region-absorption}, \S{}2, applying the length threshold $2KD$ after the singleton removals. Modify the long chains as follows.

Lemma~\ref{groups} reserves $m$ degree-two singleton boundaries. We have $G=HD/(KD+1)+O(m)+o(H/K)$ groups, $H/(5K)\le G\le3H/K$, and at most $2000Km$ short positions $X$. Each group has both external links and only degree-two packets, with
\[
 |S_i/D-k_i|<3,\qquad K-2\le k_i\le3K+2,\qquad k_i\equiv S_i\pmod2.\qquad(1)
\]

\textbf{Supplying sites.} Root the picture at the connected start. At most $O(|H{_{0}}|+1)$ directions at sites of $H{_{0}}$ can go directly to another site or into a complementary component meeting at least two sites, counting the contracted start as one site. This follows by contracting such components and using the forest edge bound. All but $o(m)$ of the $\Omega (m)$ incidences therefore have distinct first vertices outside $H{_{0}}.$ The degrees there are uniformly integrable (including new degree-two positions). A fixed positive fraction of $m$ directions have a singleton root of bounded degree with all its nonfixed neighbors of bounded degree as well. This follows by first cutting off large root degrees and then large neighbor degrees, using the degree tail and a bounded number of possible roots per neighbor of bounded degree, or directly counting incidences of the high neighbors. Omit directions meeting a second exceptional vertex, and those already spent in the start. At a linear-degree $x$ this gives linear supply there by the same argument. Otherwise directions based at outside sites touching the assigned tree other than through $x$ cost $o(m)$ by the choice of the arms and intermediate vertices. The same assertion holds with no $x.$ Thus the first outside site of \S{}1 exists by averaging. Choose a sufficiently large fixed degree bound for all these conclusions. Retain supplying sites with a diverging minimum number of suitable directions, losing $o(m)$ such directions, and retain a linear supply at the first site when it is $x.$ We can reserve less than half of these directions for the boundary and keep $\Omega (m)$ ordinary root contacts unused by that reservation. In fact we may and do take these directions in singly attached branches of \textbf{bounded skeleton order}. The components are disjoint, so the number with more than $C$ skeleton vertices is at most $(m+1)/C.$ Choose $C$ large before choosing the suppliers. The same thinning works at $x$ if linear. Every skeleton vertex in such a branch has degree at most $C+1.$ Use a later skeleton separator threshold above $C+1,\allowbreak $ root each such branch at the attachment, and put no skeleton cuts in it. The two-neighbor closure cannot enter it through its only attachment. If needed the later degree-two cuts on a very long chain can stay away from its first and last ten packet positions. Consequently even the very first supplying site keeps the directions promised here, independently of all later separator choices.

Place all other outside $H{_{0}}$ sites at low labels, closing under vertices with two fixed neighbors and using Appendix~\ref{app:concentrated-leaves}, \S{}2. A positive short pair cannot be first in the closure of singletons, since one of its two neighbors would have to be its mate. Ordinary groups have the same protection. Give priority to supplying sites, processing the others afterwards. In particular place the first site at $2$ if not using $x.$ This choice meets the spacing constraints since the spikes are far away, and a possible first edge to $x$ is new. All other outside sites can use multiples of a sufficiently large fixed constant $B{_{0}}.$ Use middle labels for any forced nonsites, and the same isolated short rule. The increasing supplying labels $a{_{j}}$ satisfy

{\par\smallskip\noindent\leftskip=1em plus 1fil\rightskip=1em plus 1fil\parfillskip=0pt\small $a{_{1}}=2$ $\mathrm{or}$ $a{_{1}}<0,\allowbreak $ $a{_{j}}$ $\le $ $C$ $j$ $(j\ge 2),\allowbreak $ $\mathrm{max}$ $|a{_{j}}|=o(H).$\par\smallskip}
Indeed after requesting $j$ suppliers the closure has $O(j)$ new vertices, and sorting can only improve the bound. Here if $H{_{0}}$ includes further sites forced in this closure they also use the low rule. The fixed labels and lengths cost $o(H)$ altogether outside the starting assignment. At extreme scales the spikes and the $B{_{0}}$ spacing give the local bounds of concentrated leaves, including for a low site adjacent to a high fixed contact. The remaining fixed nonsite incidences have total $o(H)$ by uniform integrability. Additional separator vertices used below receive middle labels only.

\textbf{Unbounded degrees near the fixed part.} Use as regular hub contacts only the edges from the low $H{_{0}}$ sites (including $x$ if used at negative label) to free singleton neighbors. Discard from this designation all fixed edges, all nonsite contacts, and contacts at the other starting or spike vertices. The last sets of edges together have $o(H)$ incidences. Nonexceptional neighbors of these edges have total degree $o(H)$ by uniform integrability. They can be added to the fixed separator before final closure when singletons, or omitted when of degree two. In particular we need not give a linear number of contacts at a high exterior label the low-site law. The start and closure remain fixed throughout. An unassigned vertex has at most one fixed neighbor after closure.

\subsubsection*{$3.$ Reservations, tolerances and the placement forest}
We describe the parameters with their order of choice. Constants depending on $K,\allowbreak L,\allowbreak $ the positive supplies, and fixed degree bounds are allowed.

\noindent\hangindent=1.3em\makebox[1.3em][l]{\(\bullet\)}Reserve two equally numerous sets of order $\eta H$ (use floors), for sufficiently small fixed $\eta >0.$ One consists of bounded-degree regular contact roots. The second consists of the new degree-two singletons between groups, with both incident edges retained. There are $m$ of these before any deletions. The two sets are in the same short bin of width zero and every compensator is far from the protected windows and marks. Choose the later path cuts away from these singletons and their immediate neighbors, using the ample interior of each group. They cannot enter a two-neighbor closure of fixed vertices since their neighboring ordinary groups have length at least two. The other sparse omissions spoil at most a small fraction of the choices.

\noindent\hangindent=1.3em\makebox[1.3em][l]{\(\bullet\)}Reserve one true singleton leaf outside the starting assignment solely for parity before allocating the boundary directions or the tilt sets. There are at least $(m+3)/2$ true leaves and the start uses $o(m)$ of them. A leaf cannot be forced into the two-neighbor closure. Exclude its singly attached branch from the boundary supply if needed, losing at most one candidate since the supplying branches are disjoint, and omit this leaf and its edge from regular placements. Its parent may already be fixed, even at a hub. If the parent was eligible as a tilted root, omit it from that selection. An unfixed parent can be placed before the leaf. The leaf itself needs just one length in the final greedy step.

\noindent\hangindent=1.3em\makebox[1.3em][l]{\(\bullet\)}In the interior of every ordinary group reserve a mark segment of length $\mathrm{floor}(K/10),\allowbreak $ with space for $96B$ marks at mutual distance at least four, all at the same parity of indices. Reserve an ordinary receiver position, and two windows of eight and three positions with their exterior neighbors. Keep these reservations at distance at least ten from each other and the ends, all within a protected interval of length $K/3$ with spare positions. The marks and receiver lie off the windows. The two windows will carry $9$ and $2$ special transitions respectively. Let $c=11G/H.$ Use the choices in \S{}4 to fix the bias and a positive floor for all those transitions. Then fix $q$ for Appendix~\ref{app:bare-path-completion} on $I=[\mathrm{ceil}(.03M),\allowbreak \mathrm{floor}(.97M)],\allowbreak $ sufficiently small for \S{}4. Write $E{_{0}},\allowbreak P,\allowbreak D{_{0}}$ for those colors, and $J$ for their length support. Fix the tolerance $\rho $ of that result. The laws and bounds can be chosen uniformly over the allowed $G/H$ and the bounded choices of degrees at the tilted vertices.

\noindent\hangindent=1.3em\makebox[1.3em][l]{\(\bullet\)}Use a sufficiently small designation probability $\theta >0$ for the common marks in \S{}4. Fix a positive flag probability $p{_{0}}$ in the middle, sufficiently small relative to $\theta ,\allowbreak G/H$ and the $P$ probability there. Greedy lists using $P$ flags and $D{_{0}}$ will have fixed positive densities by \S{}8. Choose $\beta >0$ sufficiently small for the single-position selection, for the greedy counts and for the edits of the completion pools. Set $p=\beta /1000$ for long repair labels except at the initial scales. Choose $\delta $ sufficiently small compared with $p{^{2}}.$ Errors in paying long lengths will be less than $\delta $ times the interval scale.

\noindent\hangindent=1.3em\makebox[1.3em][l]{\(\bullet\)}Choose a much smaller fraction $b>0$ for free receivers. Take $b$ sufficiently small relative to $\delta ,\allowbreak $ $\theta /K$ and the preceding tolerances. Choose a shrinkage $\sigma >0$ much smaller than $b.$ Choose $l$ very large and then $\xi >0$ very small so that $1/l$ and $Z=2{^{l}}$ $\xi $ are sufficiently small compared with $\sigma .$ Use $T{_{0}}=\mathrm{floor}(\xi H),\allowbreak $ $T{_{i}}=2{^{i}}$ $T{_{0}},\allowbreak $ and the profiles $e,\allowbreak f,\allowbreak u$ of Appendix~\ref{app:boundary-segments}, \S{}1. Use regular level probabilities given by the jumps of $f.$ In particular $f=0$ through a long initial interval. Small noise and the local mark mesh are chosen after $\xi .$ All further tolerances on scale $H$ can be taken arbitrarily small after the cell probabilities, including compared with $\delta \xi .$ The fixed starting constants only need the early estimates of \S{}7.

\noindent\hangindent=1.3em\makebox[1.3em][l]{\(\bullet\)}Reserve $\mathrm{floor}(bH)$ free ordinary receivers with their two neighbors omitted from the placement forest. Reserve $O(T{_{l}})$ separate segments of each of the three orders $2,\allowbreak $ $3$ and $r+1,\allowbreak $ with isolated omitted neighbors, to take long repairs for $h\le 4T{_{l}},\allowbreak $ three-vertex paths and special paths. Use distinct groups for these reservations, away from the protected intervals. At $h>4T{_{l}}$ use two interior positions of an opened hole for each repair, as explained in \S{}7. This avoids paying in advance in missing long differences for the very repair edges needed to cover them.

The hub contacts for the boundary use at most $T{_{l}}$ suitable singleton roots. As in Appendix~\ref{app:concentrated-leaves}, \S{}3, process high labels from $M-U+a{_{1}}$ downwards, one distinct direction per candidate in order of increasing $a{_{j}}.$ Use candidate probability $(1-.04)e(M-y),\allowbreak $ continuing through depth $T{_{l}}$ with zero probability if needed for a bounded shift. For a negative $a{_{1}}$ the ordinary spikes used the preceding $U$ consecutive depths. Skip any conflicts with the exceptional spike neighborhood, costing $O(1)$ candidate positions on each scale $S\ge U$ as in the splice. Reserve each such root regardless of success, charging one each, not its probability. Omit the root and its off-hub neighbors from the placement forest. When the contact succeeds only its root is fixed. Other incidences are filled greedily. The roots and omitted neighbors have bounded degrees, and different directions used here lie in different components off the sites. The required local estimates for moving from $y$ to $d=y-a{_{j}}$ are those of concentrated leaves, by the diverging minimum number of available directions and the prefix bound on $a{_{j}}.$ In particular switching loses an arbitrarily small proportion in every first-scale interval where it occurs, and $o(H)$ globally.

\textbf{Remaining cuts.} Use the separator procedure below outside the fixed sites, on the uniformly integrable part. We spell out the needed order of choices. The two windows, the fixed marks and receiver must remain intact. The optional single deletion within a window occurs only after the cuts. The free receiver can instead occupy a different isolated unprotected position of its group. The optional extra reserved segments all have two omitted neighbors. All omissions through this point cost $O(bH+T{_{l}})+o(H)$ incident edges, with constants independent of the later cuts. Root contacts to the low sites are retained as numerical tests, not omissions. If a direction at a site was discarded from the boundary supply, it can still be such a test.

After fixing the mesh take a new arbitrarily small $\varepsilon >0.$ Include in a separator all remaining skeleton vertices above a sufficiently large fixed bound, and then use deepest-subtree cuts in the remaining skeleton with an arbitrarily large fixed threshold. One may cut the skeleton before replacing its edges by paths. The number of cut vertices is arbitrarily small on scale $H$ and uniform integrability makes their degree sum arbitrarily small as well. Include these vertices as singletons in the earlier two-neighbor closure, giving them isolated middle labels as in \S{}2. The closure costs at most twice the new count plus $O(|H{_{0}}|+1)$ by edge counting, and has arbitrarily small additional degree sum outside the sites. All new differences at these middle labels are below max $J.$ The total additional cost in labels and lengths, including the flanks to reserve, can be made $\le \varepsilon H.$ Middle labels for this additional closure can be taken in $[.4M,\allowbreak .6M]$ while avoiding all fixed short adjacencies, marker end positions of the folded word, used lengths and midpoints. The two-earlier-neighbor order is still valid. No additional closure vertex is a hub, since these were already fixed. Complete any preliminary choices of omitted neighbors of the initial assignment before this step. Outside the fixed part every vertex has at most one fixed neighbor. To bound component order, cut the paths as needed by omitting degree-two positions away from the protected intervals, with arbitrarily small additional total cost. The bounded skeleton degree and component order and a fixed maximum intervening path length now give a fixed component bound. All contacts to the new separator count as extra tests. Their total number is $\le \varepsilon H$ after decreasing the preliminary tolerance. Immediate neighbors of any omitted positions need not be omitted in turn. We choose the two tilt sets of the first bullet from the retained supply, with all their nonhub incidences present, and the spare parity leaf stays omitted regardless of the status of its parent. The choice is possible by the degree-sum bounds and the supply slack.

Classify the remaining hub contacts as in Appendix~\ref{app:joint-contact-rounding}, \S{}3 by ranked degree limits. Use a fixed finite large-site list, with an intermediate omitted tail of arbitrarily small total incidence, then individual degrees $o(H).$ The list is chosen after the component bound. Keep the original components. Give those meeting an intermediate test no placements and charge their total order and incident edges as missed components. This costs an arbitrarily small multiple of $H$ by the fixed component bound. Keep their prescribed marks just as for every missed component. Use the same comparison calculation before deleting their rows, accounting for the deletion as a loss. Thus the finite list can be taken as large as needed after the other errors. Estimates can be chosen uniformly over which surviving contacts are put in the list. We detail the probability minima in \S{}6.

\subsubsection*{$4.$ A single comparison measure including the marks}
All density calculations are first made on $[0,\allowbreak 1]$ before the inner scaling, noise and colors. Each retained component gets an independent regular level $i.$ First assign latent uniform variables on its tree. On ordinary edges use deterministic complementation. On the eleven designated edges of the two windows per group use the reversible \textbf{uniform-marginal} transition specified below. All transitions preserve the uniform law and may be run from an arbitrary root. Contacts to fixed sites are external edges, not part of this random tree. At the $\eta H$ selected root contacts and the same number of compensating degree-two singletons apply respectively the transforms $G{_{a}}$ and $G{_{-a}}$ of Appendix~\ref{app:hub-walk-bias}, \S{}1 to their latent variables. The special window edges see no such transforms. No untransformed marginal changes, and the sum of the singleton label densities stays exactly constant. All edges touching tilted vertices apart from the fixed contacts have the internal law of that lemma, since their underlying variables are complements. The normalized change in total length density relative to uniform, with hub contacts idealized at zero, is

{\par\smallskip\noindent\leftskip=1em plus 1fil\rightskip=1em plus 1fil\parfillskip=0pt\small $\eta a$ $h{_{1}}(d)+E(d),\allowbreak $ $h{_{1}}(d)=2d-1,\allowbreak $ $\Vert E\Vert {_{C{^{1}}}}$ $\le $ $C$ $\eta a{^{2}},\allowbreak $ $\int E=0,\allowbreak $\par\smallskip}
where here $\eta $ is the actual rounded fraction. The constant only uses the degree bound at the two tilted sets. In particular each new compensator has two ordinary untransformed neighbors and adds two internal error terms of order $a{^{2}}.$ It has no hub edge. We count each retained placement edge with mass $1/H.$ Temporarily include all regular hub contacts at zero, counting even intermediate ranks. Fixed-separator contacts other than these hubs are handled as errors.

A mark segment has no special transitions. All its marks have the same latent variable $X,\allowbreak $ uniform. Designate each group independently with probability $\theta .$ Its first $48B$ marks are local, as are all further marks in undesignated groups. At the remaining $48B$ marks of a designated group replace the label by a fresh independent uniform variable for the one-mark comparison calculation. These are called global. Each of the two affected length densities changes from $1$ to $2(1-d),\allowbreak $ since the neighboring variable is still uniform. Marks within a group are separated. We count both edges even for global marks eventually paired together. Only one mark occurs in any edge. Thus, averaging also over designation, the net change attributable to this replacement is $-\lambda {_{0}}h{_{1}},\allowbreak $ with $\lambda {_{0}}=96B$ $\theta G/H.$ Choose a sufficiently small fixed $a>0,\allowbreak $ then $\theta $ so small that $\lambda {_{0}}\le \eta a/4.$ Use the density $w(d)=1-((\eta a-\lambda {_{0}})h{_{1}}(d)+E(d))/c,\allowbreak $ $c=11G/H$ on the special transitions. This is feasible by Appendix~\ref{app:hub-walk-bias}, \S{}3. Indeed $0<\tau =(\eta a-\lambda {_{0}})/c<.1,\allowbreak $ and the $C{^{1}}$ error is $\le \tau /1000$ for small enough $a.$ The pointwise floor $\tau /2$ has a fixed positive lower bound independent of subsequent decreases of $\theta .$ Hence the aggregate label and length profiles are constant, each equal to its respective count in units $H.$ This is an exact identity before omissions and scaling, not an approximation with error of order $\theta .$ Using the full count of marks also for components later missed is harmless for the upper estimates.

\textbf{Scaling and windows.} At level $i$ send a continuous label $x$ to $z+(1-2z)x$ with $z=T{_{i}}/H,\allowbreak $ add independent uniform noise on $[-\omega ,\allowbreak \omega ]$ and take the integer part after multiplication by $H.$ Use $\omega $ arbitrarily small compared with $\xi ,\allowbreak $ the relative long-length accuracy and the earlier tolerances. A global mark instead uses a uniform grid label between depths $2T{_{l}}$ and $M/2$ on either side, with the few exclusions described below. The ideal law of global marks after scaling would have been the same noisy uniform label as at the other untransformed positions. Replacing it by this common law raises the label upper bound by $O(Z+\omega ),\allowbreak $ since the new law cuts away both ends, and changes each affected length density by $O(Z+\omega )$ uniformly, by the $L{^{1}}$ change of the independent mark and the bounded density of its neighbor. It loses label mass $O(Z+\omega )$ at the ends. These changes do not use a fixed error of order $\theta .$

Use the independent uniform parts of mass $\kappa$ and the
eight-position mixture of Appendix~\ref{app:stationary-chain}. In a
selected window retain both endpoints with $E_0$ requests and remove
the six interior labels and seven edges. Otherwise use the residual
law on the all-uniform event and the original law off it. Selection
is decided before exposing the grid labels.

In the second window use the two edges through a central vertex, with both exterior neighbors untransformed. When both transitions use the uniform part, the middle label is independent of the exterior and its two neighbors are independent uniforms before scaling. We can omit the middle vertex and its two edges with unconditional probability $\beta H/G$ at each window, requiring both neighboring latent labels in $[.45,\allowbreak .55]$ and thinning accordingly. This probability is feasible by the lower bound on $\kappa .$ In particular no omitted length exceeds $.56H.$ Its label saving is exactly $\beta $ times the level's noisy uniform grid density in units of one per label. These omitted positions in the quotient will be filled greedily. Neither of the window selections depends on any numerical colors.

\textbf{Conditioning.} Expose all levels, designations, transition coins, and latent variables, except for the independent interiors treated by the eight-label mixture and for unneeded omitted labels. Expose which windows are selected, but no retained mobile noises or retained grid labels. In the all-uniform eight-label case keep the entire sampling on that window until after this exposure. In the selected outcome draw only the two independent endpoints. Fixed conditional joint point bounds for $b$ specified remaining coordinates are $O{_{b}}(H{^{-b}})$ since the noise has fixed width, the independent-window remainder has a bounded density relative to eight independent noisy coordinates, and the selected endpoint law is uniform on a fixed relative interval. The constants for any fixed $b$ do not depend on the component bound. In particular conditional on the exposure the mobile coordinates form independent blocks of order at most eight. Each tilted vertex has its noise added after the tilted transform.

\subsubsection*{$5.$ Cell comparison, loads and precision}
Partition the support of the scaled pre-noise mark coordinate into finitely many cells of interval length at most $\nu ,\allowbreak $ much smaller than $\omega .$ These are cells of the \textbf{group}, using the same pre-noise value for all local marks of the group. Ignore cells of probability zero. The law is the same in each group, and each remaining probability $p{_{C}}$ is positive. We can use fixed intervals in $[0,\allowbreak 1]$ independent of floors by choosing all interior endpoints away from the support ends. Use a representative in the support of each cell. For each cell with $v{_{C}}$ groups use the $24-\mathrm{permutation}$ graph of Appendix~\ref{app:long-region-absorption}, \S{}4. Each incident edge takes $B$ distinct marks per group, connecting corresponding pairs. The degree with multiplicity is $48.$ Use the first marks for this graph. Use the further marks of designated groups for the same graph over all designated groups together, and pair the unused further marks internally in each group. Thus local mark variables have common cells and global ones a single common pool.

Each potential position is a pair of successive \textbf{numerical} labels at folded distance two. Partition the numerical line into disjoint consecutive pairs, ignoring pairs spanning the change of side or meeting a folded endpoint. The local list is all pairs wholly inside the radius $\omega $ noise interval at the cell representative. The global list is all pairs in the common global range. Independently ordered within a pair, the one-mark marginal is uniform on that list's labels. The difference from the intended uniform noisy label at the actual center is $O(\nu /\omega )+o(1)$ in total variation. On averaging centers, the pointwise excess of the scaled label density is at most $O(\nu /\omega )+o(1),\allowbreak $ since only centers within $\nu +O(1/H)$ of an interval endpoint can gain a given label, apart from the $O(1)$ loss of labels in the denominator. The center has bounded density. For individual length probabilities multiplied by $H$ the error is $O(\nu /\omega {^{2}})+o(1)$ by the other endpoint's conditional noise bound. Numerical labels and lengths reserved by the initial assignment and later separator can be excluded from the lists where relevant, removing also pairs with an intervening label or neighbor at a fixed short. The cost in all these bounds is arbitrarily small by choosing $\varepsilon $ after $\omega ,\allowbreak \nu .$ In particular a list still has $\Theta (H)$ positions. No length test is made yet on a mark.

Here are the resulting estimates for regular placements. Write $L{_{y}}$ for $H$ times the probability at $y$ of a single untransformed noisy uniform grid label, averaged over the regular levels. Then $0\le L{_{y}}\le 1+O(Z),\allowbreak $ successive values in either order (numerical or folded) differ by $o(1),\allowbreak $ and at depth $s$ $L{_{y}}$ $\le $ $f(s)+O(1/l+Z)+o(1).$ In fact the two sides are symmetric and a level gives a constant plateau up to its two noise bands. Only levels within a factor two of $s$ can contribute a transition error. No label in a regular placement can be at depth $s$ with $e(s)>.1$ for $l$ sufficiently large. This follows from the minimum cutoff with a positive jump of $f,\allowbreak $ the scaling and the noise width. The same holds for all requested lengths at deficit $h,\allowbreak $ allowing a fixed factor in the comparison to $T{_{i}}$ and the smaller global-mark cutoff rule. The low hub displacement is $o(H).$ The additional separator contacts use middle labels and have length below max $J.$

For every regular vertex kind with uniform label law, the predicted occupancy at $y$ is its count divided by $H$ times $L{_{y}}.$ This applies to every width bin of shorts after including the two cancelling tilted sets in the same bin, and to the one regular receiver position per retained group. For the eight-position choices subtract exactly the probabilities of $P$ and $E{_{0}}$ from the ordinary-label count, moving the latter to a separate endpoint class. Subtract $\beta $ $L{_{y}}$ from the single-position deletions. The upper bound for \textbf{all} regular label requests together, including marks and $E{_{0}},\allowbreak $ is consequently

{\par\smallskip\noindent\leftskip=1em plus 1fil\rightskip=1em plus 1fil\parfillskip=0pt\small $L{_{y}}$ $-$ $\mathrm{Pr}(y\in P)$ $-$ $\beta $ $L{_{y}}$ $+$ $\mathrm{arbitrarily}$ $\mathrm{small}$ errors. $(2)$\par\smallskip}
The count before removals was at most $H.$ The upper error includes the $O(Z)$ changes at global marks and the mesh and conditioning errors. Where $L{_{y}}$ is small one must retain the comparison with $f$ and the support information, rather than subtracting a constant saving at every position.

At a length $d>0$ the total regular demand is bounded above by

{\par\smallskip\noindent\leftskip=1em plus 1fil\rightskip=1em plus 1fil\parfillskip=0pt\small $f(h)$ $-$ $\mathrm{Pr}(d\in D{_{0}})$ $+$ $O(1/l+Z+\omega )$ $+$ $\mathrm{arbitrarily}$ $\mathrm{small}$ errors, $(3)$\par\smallskip}
with $h=M-d.$ For $d$ outside $J$ and $h\ge T{_{1}}/4,\allowbreak $ the lower estimate on a dyadic range $[S,\allowbreak 2S)$ is its sum of $f(h)$ minus

{\par\smallskip\noindent\leftskip=1em plus 1fil\rightskip=1em plus 1fil\parfillskip=0pt\small $O(b+Z+1/l+\omega )$ $S$ $+$ $\mathrm{arbitrarily}$ $\mathrm{small}$ $\mathrm{multiples}$ $\mathrm{of}$ $H.$ $(4)$\par\smallskip}
Here the last errors can be made small after $\xi ,\allowbreak $ so they cost arbitrarily little compared with $S.$ We give details, since the cancellation in \S{}4 is needed to high accuracy.

At one level each bounded Lipschitz length law on internal edges changes by $O(Z+\omega )$ away from the upper truncation, using the common factor $1-2z$ on differences and then convolution with the difference of two independent noises. For the convolution use the even extension across zero divided by two for the signed density, which is valid for absolute differences with symmetric noise. Thus the upper error holds everywhere, and the lower estimate for long lengths holds once $h\ge 4T{_{i}}+2.$ The special law $w$ is uniformly Lipschitz by its definition. For contacts, use the scaled label law and one noise, then translate by $a{_{j}}/H=o(1),\allowbreak $ with the same upper and long lower bounds. The true regular length count before window removals differs from $H$ by $O(bH+T{_{l}})+O(\varepsilon H)+o(H),\allowbreak $ by the bounded cost of omissions and the number of fixed edges, counting the regular contacts. The window savings in the length calculation are exactly the $D{_{0}}$ probability and the short lengths of the single deletions. The diagonal estimate of Appendix~\ref{app:stationary-chain} applies
since all latent marginal densities are bounded. Global marks use the earlier independent comparison. The only possible cutoff losses in the comparison to $f$ at a fixed long $d$ are within a fixed factor of $T{_{i}},\allowbreak $ affecting $O(1/l)$ of the measure, or the $O(Z+\omega )$ perturbation of global mark edges. No low-scale term from global marks is required since their neighbors have regular depth at least $T{_{i}}-\omega H-1.$ This proves $(3)$ and $(4)$ before conditioning.

\textbf{Errors from fixed positions.} Give the fixed labels and lengths and the immediate folded neighbors of fixed shorts no regular use, reserving their flanking labels for free receivers. Exclude a regular short from the two folded endpoints. When preassigning the separator keep its positions at folded distance at least four from other shorts where possible. Fixed active neighbors of other fixed positions are dealt with by reserving the ordinary flanks once. A fixed outer contact uses no inner position. These prohibitions cost $O(\varepsilon H)+o(H)$ labels and lengths. We only exclude the extra flanking positions in this rule for regular placements. Special paths in the extreme region may themselves supply ordinary flanks of fixed shorts. In particular, if this alternative is used, reserve for the free receivers just the flanks still unused.

Apply the block conditioning of Section~\ref{round} before internal collision rejection. A retained window remains one block even after opening, with only two exterior edges. Isolated deletions can break a path. Each mobile vertex has at most one fixed neighbor including marks, so the exclusion and point estimates there apply independently of the component cutoff. Collision losses are $O(1/H)$ per component with the cutoff now fixed.

The costs of trials omitted for initial or separator contacts have to be distinguished. A regular edge to a low site is counted in $(3).$ An additional edge to a separator contributes a total point load $O{_{\omega }}(\varepsilon )+o(1)$ by its one-label conditional bound. Such edges may be kept with their actual positions. All the effects of deleting intermediate components on integrated lower objectives are arbitrarily small after the earlier choices.

By the pin concentration in Section~\ref{round}, comparison loads agree with the estimates to any fixed tolerance simultaneously. Apply the same bounded differences argument to integrated cell and main interval counts, designating groups independently. Before color trials we thus have $v_C=p_C G+o(H)$ and at least $\theta v_C/2$ designated groups per cell.

\subsubsection*{$6.$ Color budgets for the joint placement}
All colors and tests below have bounded participation in independent basic trials. The bounds can depend on fixed constants including the final finite large-site list. When use of an individual slot is possible we give it a fixed positive minimum availability. We can make all \textbf{additive} probability floors and arbitrary slacks introduced in this section smaller than any fixed tolerance after the preceding choices, including the cell sizes and finite number of types. This keeps their total cost below any required fraction of the margins. They need no uniform lower bound as these constants vary. For small scales well below $T{_{1}}$ only absolute constants are needed.

\textbf{Earlier reservations.} Draw $E{_{0}},\allowbreak P,\allowbreak D{_{0}}$ as in path completion. Give labels an additional disjoint repair color of probability $p,\allowbreak $ increased to $p{_{1}}=.0001$ at depths below $T{_{1}}/16.$ Use independence from length colors. Make the high boundary contacts using the candidate map of \S{}3. Only take those clear of the fixed assignments, flanks of fixed shorts, and two end positions. Their labels, neighboring positions and lengths lie outside the completion supports. Conditional on a label not having a repair mark, activate independently to give the prescribed probability $(1-\gamma )e(M-y),\allowbreak $ $\gamma =.04.$ This is feasible including at the first scales. The high contacts are isolated automatically. Both the label and length of a successful contact are now occupied, with distinct lengths by ordering. Write $e{_{s}}=e(s)$ for short. At all depths and deficits the probability removed from a slot by these contacts is at most $.96e{_{s}}+O(1/l).$ For a label this is direct, and for a length use the $o(H)$ shift, which can straddle at most one cutoff. Here the incidence is on high labels only. Their neighboring low labels must not hold any regular placement, since they will receive increments in the separately reserved segments or at free receivers.

In the middle $[.4M,\allowbreak .6M]$ give a subset of $P$ an active flag of probability $p{_{0}}.$ Require both folded neighbors free of all earlier colors, the position and its neighbors away from fixed positions and their flanks, and flags at mutual distance at least three. This can be done by independent proposal coins and thinning as in Appendix~\ref{app:joint-contact-rounding}, \S{}4. More explicitly take iid proposals of sufficiently small constant probability, require $P$ at the position and all indicated neighbor tests, exclude rival proposals within distance two, and thin down to $p{_{0}}$ where admissible. All eligibility probabilities before proposing are bounded below independently of small $\beta $ there, using the $P$ minimum, since $q$ was chosen small. The construction is independent of $D{_{0}}.$ The flags themselves are still in $P.$ Both neighbors of any flag must be regular receiver colors. For ordinary short proposals prohibit distance at most two from a flag, and for marking positions prohibit the flag and its neighbors. This costs $O(p{_{0}})$ in the preliminary tests. We will not deduct the flag probability a second time from the label budget.

\textbf{Requests.} Use the regular component rows of \S{}\S{}4--5 with a component index and all requested resources, except for injected marks whose labels are tested by the injection. Multiply all row weights by $1-\sigma .$ Do not scale the marks themselves. The regular $X$ requests comprise the ordinary short bins (partition the values $(W-w)/W$ into bins of sufficiently small fixed mesh with a separate width-zero type). When a short is a contact to a listed large site, use a single bundled label-length slot of that bin and site. A small-site contact requests its label in the bin and a separate length. Retain the same unbundled convention for extra separator length tests. Other regular label slots are receiver, ordinary and $E{_{0}}$ endpoint. There is one regular receiver in the protected interval of every group, in addition to the free and special reservations. No receiver is a mark or a window position. Regular component placements never use a repair position.

For each regular $X$ type and receiver use its comparison demand plus tiny slack as the target probability. Use the actual comparison sums over local marks. They can be taken from the retained rows after any local rejections. For the upper envelopes below one may also use the unrejected marginals of single slots, since deletion only reduces demand. For the incidence comparison it is enough that total \textbf{absolute} discrepancy from those envelopes is arbitrarily small on scale $H.$ For instance one can use the retained loads plus small floors. The omitted intermediate components and internal rejections have arbitrarily small total weight counted with their orders. For the other ordinary placements one needs only upper bounds. For $E{_{0}}$ the actual unscaled available probabilities are the defining ones in the completion lemma. The expected loads before scaling agree to arbitrarily small absolute precision by \S{}\S{}4--5, and the factor $1-\sigma $ gives slack even at the minimum positive $E{_{0}}$ probability. These slots are isolated from the other regular color budgets. Use no marks at $E{_{0}}$ label positions.

For specificity all regular requests at the folded endpoints can simply be dropped, at $O(1)$ total cost with fixed components. At labels within the fixed exclusion zones drop any requests conflicting with them. Require regular $X$ positions to have two unconstrained adjacent positions, and do not request regular marks on triples meeting a fixed prohibition. This changes $O(\varepsilon H)+o(H)$ possible labels. When a full row rejection there would multiply $\varepsilon $ by a late component bound, impose the position exclusion on the sampling of that short in the local renormalization of \S{}5. The extra eligibility criteria for its neighboring \textbf{receiver} positions concern only fixed prohibitions. Receiver positions can themselves be in the flanks of such extra excluded $X$ candidates. Thus this does not require iterative enlargement. Exclude marker pairs whose middle or endpoints would be compulsory receivers of a fixed short.

Give each eligible marking pair type its required probability, the number of mark pairs assigned in that cell divided by the number of potential pairs there, plus tiny slack. At any label the sum of marking probabilities there agrees, apart from the slacks, with the comparison mark load, since the mark pairs are ordered fairly. The sum through a triple position is bounded by the sum of these loads at up to three nearby points. It is below $.001$ by $G/H\le 3/K,\allowbreak $ the $96B$ marks per group, the near-uniform upper estimate of \S{}5 and the bounds on $B,\allowbreak K.$ For example even $10\cdot 96B\cdot 3/K<.001.$ The total short probability at a label is bounded by $3|X|/H$ plus tiny errors. Likewise the sum of the bundled probabilities at a length is $<.001.$ Indeed each large contact has a root uniform or with density $\le 1+a$ before scaling, and its length after shifting has scaled upper bound $2+o(1)$ since the surviving root exceeds the low site. Use the empirical estimates of \S{}5. All these probabilities are small independently of the size of the finite list. They are supported where $e\le .1$ up to bounded neighboring shifts, for sufficiently large $l.$ At a requested length the same is true. Thus the preliminary tests for a regular short, with or without a bundle, and for a marking pair have probability above $.4.$ A triple and its flanks meet at most three high positions with possible boundary contacts, costing at most $.3$ plus $O(1/l),\allowbreak $ and a requested length costs at most $.1$ plus $O(1/l)$ there. The small independent completion, flag and repair costs fit the remaining margin. This includes a length near the short end where $D{_{0}}$ has positive probability.

Apply Appendix~\ref{app:joint-contact-rounding}, \S{}4, with the forced receiver count increased by the flag contributions. We justify that the prescribed receiver probabilities can cover this. Let $R{_{y}}$ be the resulting target for a receiver, and $X{_{j,\allowbreak y}}$ the sum of ordinary and bundled targets in short bin $j,\allowbreak $ excluding flags. Let $r{_{0}}=G/H$ and $x{_{j}}$ the unscaled count in that regular bin divided by $H.$ With arbitrary precision in total absolute error on scale $H$ these targets are

{\par\smallskip\noindent\leftskip=1em plus 1fil\rightskip=1em plus 1fil\parfillskip=0pt\small $R{_{y}}$ $\approx $ $(1-\sigma )r{_{0}}$ $L{_{y}},\allowbreak $ $X{_{j,\allowbreak y}}$ $\approx $ $(1-\sigma )x{_{j}}$ $L{_{y}}.$ $(5)$\par\smallskip}
The $x{_{j}}$ include only the regular forest, before any tiny row omissions. This follows from uniform label marginals within each bin, the empirical estimates and the conditional local comparison. Neither total includes global marks, which are elsewhere. In particular there is no $O(Z)$ \textbf{absolute error in $(5)$} from replacing $L{_{y}}$ by one. We use $L{_{y}}$ itself. Before deletions the upper envelopes also hold pointwise with arbitrarily small error. Increase $R{_{y}}$ as needed to cover neighboring targets and flags. This costs arbitrarily small total and pointwise upper error relative to its envelope, since $r{_{0}}>100\sum $ $x{_{j}},\allowbreak $ neighboring L's differ by $o(1),\allowbreak $ and flag contributions are at most $2p{_{0}}$ supported in the middle where $L{_{y}}\ge .9.$ Near fixed prohibitions allow the envelope for a forced receiver even when that position has no surviving regular requests. There are only $O(\varepsilon H)+o(H)$ such extra positions. The actual $R{_{y}}$ is zero on prohibited labels, where no adjacent $X$ or flag is allowed. Take any tiny positive floors only on the support of potential requests. Formula $(5)$ holds in total absolute error even after this enlargement.

\textbf{Special demands.} Take three-vertex placements and r-edge placements as in Appendix~\ref{app:boundary-segments} and Appendix~\ref{app:concentrated-leaves}, \S{}4, scaled by $1-\sigma .$ Their respective demands before scaling at a long deficit $h\ge U$ are $\gamma e(h)$ and $u(h)$ up to the stated errors. The three-vertex placements are split on $[S,\allowbreak 2S),\allowbreak $ $S=2{^{j}}$ $U.$ For the first few scales we specify a different fixed scaling in \S{}7. The special families use only numerical resources and do not need a component index, since all the corresponding reserved segments of a given order are interchangeable. Discard special rows using prohibited labels or lengths, except that a flank of a fixed short is allowed. No special placement reaches the middle, so fixed separator positions there do not cost a new loss at the early scales.

Use the two envelopes and length calculation of Section~\ref{round} (\hyperref[terms-margins]{margins}), counting $P$ once and $E_0$ already as an endpoint request, with its scaling slack unused. For the separate clear budget, $1-2(.96)e-f\ge9e$ when $f>0$, in addition to the $\beta L_y$ saving. At $f=0$ regular requests require $e\le.1$, leaving fixed room. The completion interval has $e=0$, so subtract $P,E_0$ there. Divide remaining labels among special colors and lengths after bundles, allowing positive floors only on needed slots. Each slot occurs at boundedly many dyadic sizes. The first scales are treated next.
\subsubsection*{$7.$ Matching, early scales and long repairs}
Use Appendix~\ref{app:joint-contact-rounding} for all regular placements. A component is a whole retained tree of the placement forest, even if some individual deletions or selections split it into smaller pieces. Its slots include one deterministic index and the mobile requests. Inject the paired marks even for components receiving no row. Section $5$ gives the uniform local assumptions for one slot and for each fixed number of coordinates. For the comparison pair bound use Section~\ref{round}.
A separator outside $H_0$ has $o(H)$ incidences. At any fixed
rank the independent marks have $O(1)$ expected owners since
each list has linear size. Large-site requests are bundled. All color probabilities are fixed once the pre-exposure and comparison choices are made, and every type used has the stated positive minimum. Eligibility probabilities equal within each cell were obtained by thinning, even though the lists are different. The local rounding proof allows a fixed number of cells containing $\Theta (H)$ positions even if their constants are very small.

Use the following objectives, with arbitrarily small additive tolerance on scale $H$ after all fixed choices. Whenever an upper as well as a lower estimate is used, apply Appendix~\ref{app:joint-contact-rounding}, using Appendix~\ref{app:sparse-objective-rounding}. In particular we do not infer an upper bound from two lower objectives whose sum only tracks matched real rows. The missing mass from the fixed factor $1-\sigma $ could be larger than the requested tolerance.

$1.$ Count covered component order using the original orders, retained seven-edge holes and isolated single deletions, numerical slots of each regular bin and receiver type, and all long lengths paid in each dyadic interval meeting $h\ge T{_{1}}/4.$ Use the upper as well as the lower estimate of Lemma~\ref{joint} on each scaled count. The counts before scaling are as in \S{}\S{}4--6 with the same arbitrary errors for any intermediate deletions. The number of original component vertices missed is at most $\sigma H$ plus an arbitrarily small multiple of $H.$ The retained hole count is $(1-\sigma )q|I|$ to the final tolerance. The single deletion count is $O(\beta H).$

$2.$ In each cell count successful receiver positions, missed positions by complement, and incidences with the different regular $X$ bin colors and flags in each of the two neighboring positions, whether or not those positions are occupied. Use both the scores and their complements among successful receivers. Each of these extra tests queries boundedly many trials associated to a requested receiver label. Reject rows with a further request intersecting that test in trials, at cost $o(H)$ by Appendix~\ref{app:joint-contact-rounding}, \S{}4. Use also the count of selected groups of each prescribed type of extra reservation in each cell. The latter is already known by concentration of the centers.

$3.$ For each regular bin count its occupied numerical positions, including those of bundled contacts and the unbundled ones together. Their target probabilities sum, up to the tiny slacks, to their scaled comparison counts. Thus only an arbitrarily small multiple of $H$ of these colors are unoccupied, since color totals concentrate by bounded differences. The same applies to the receiver color, by $(5)$ with the actual enlarged probabilities. The comparison count here includes all retained regular receivers. In particular we need not spend $\sigma H$ free receivers on unoccupied $R$ colors. It is the \textbf{scaled} count that was used to color them. A missed regular receiver is an unassigned vertex and can eventually go to a different position. Zero-probability rows and the tiny errors of the integrated tests can be charged to the final tolerance.

The special families use disjoint numerical colors and the numerical version of the same rounding, or Appendix~\ref{app:concentrated-leaves}, \S{}5. The bounded $r$ gives pair weights $O(1/H)$ on the support of the new paths. For three-vertex placements on $[S,\allowbreak 2S)$ prune the $B{_{x}}$ of that construction below a tiny constant, losing an arbitrarily small multiple of $S.$ Use pair weights $O(1/S).$ In any such family disallow two requests on the same row sharing trials. This costs $O(1)$ weight as there are $O(S)$ slots for three-vertex placements, or $O(H)$ for the other family. After multiplying by indicators and inverse probabilities, a load with its own indicator omitted concentrates with exception probability $O(S$ $\mathrm{exp}(-cS))$ for a fixed margin, by bounded differences. The same holds for any of the fixed integrated scores at a linear tolerance. Use this at $H$ for the r-edge family. Apply uncolored sparse rounding with objectives for each long interval. There are boundedly many such objectives for the r-edge family since it cannot reach below $T{_{1}}/2.$ Matched rows are assigned to distinct reserved segments of the corresponding order, since each uses distinct deficits below $2T{_{l}}.$ Include the two end links of each reserved segment only later. Boundary contacts use the specified roots, not these segments.

\textbf{Absolute starting constants.} We specify why the lower threshold needed for small sizes is independent of $L,\allowbreak \theta ,\allowbreak p$ and all the cell data. If $2S<T{_{1}}/1024,\allowbreak $ the only demands at the deficits and depths concerned and in all intersecting special slot supports are the high contacts, the repair marks of probability $p{_{1}},\allowbreak $ and the dyadic three-vertex families. Indeed a row at $x$ or a low tip only uses scales within fixed factors of that depth. There are no regular or new r-edge demands there, nor any marking pools. The high contacts have probability $.96$ on the candidates and the lengths have remaining probability at least $.04.$ The $.75\gamma $ high and $3.6\gamma $ low upper bounds leave absolute room in the labels. Use an absolute scaling $1-\sigma {_{1}}$ and absolute pruning and matching errors on these intervals, all sufficiently small compared with $p{_{1}}{^{2}},\allowbreak $ to have fewer than $10{^{-4}}p{_{1}}{^{2}}$ $S$ unpaid deficits per such interval. This is possible by Appendix~\ref{app:concentrated-leaves}, \S{}\S{}3--5, including the early switching and spike losses. In particular fixed lower bounds for the split availability of each of the constantly many label families can be given there by the absolute label slack, even when a nearby family uses the smaller main scaling loss. A length belongs to one dyadic family only. Its slack there is determined by the early scaling. All trials in these early tests are independent basic trials with bounded participation by absolute constants, since only the ordered candidate map, not any macro bundles or late marking tests, is used. At the interface one may instead apply the main argument to a bounded number of extra intervals comparable with $T{_{1}}.$ For clarity use the early estimates only for $2S<T{_{1}}/1024,\allowbreak $ and the main estimates from $2S\ge T{_{1}}/1024,\allowbreak $ extending all regular long objectives to include that fixed number of extra intervals. The dyadic small-family label split can use absolute slack on the entire band where early and later three-vertex supports intersect, since there $e=1$ and no r-edge or regular labels intervene.

Choose $U,\allowbreak R{_{1}}$ large enough for these absolute estimates and the repair tests below. Choose $B{_{0}}$ after the start. In the proof of the switch loss the first change of site occurs at a diverging count even when the bounds on the labels of sites are large fixed constants. The $B{_{0}}$ and $R{_{1}}$ parameters handle the other local losses. The sum of the failure bounds over $S=2{^{j}}$ $U$ is as small as desired. One detail for mixed color trials is that an early high or length candidate can use the basic coin of its own paired label or length. The paired depth differs by a bounded constant at the first site, and by $o(S)$ at switches. If the first site is negative it can be a large fixed constant. Even in that case both supports are eventually below $T{_{1}}/16$ throughout the early scales. There is no late color test on that candidate. Thus all early constants can indeed precede $L.$ The estimates for stored direction counts use that all these scales together are $O(T{_{l}}).$

\textbf{Remaining large differences.} For $d$ outside $J,\allowbreak $ combine $(4),\allowbreak $ the special length estimates and the ordered contacts. For intervals of order at least $T{_{1}}/2048,\allowbreak $ the shifts and switches at the sites give only $o(H)$ missing candidates apart from $O(1/l)$ pointwise errors at cutoffs and the already counted fixed deletions. The candidates cover the full range where $e>0$ up to these errors. The boundary activation counts concentrate since a trial affects only boundedly many candidates. The lower estimate thus uses the identity $f+u+.04e+.96e=1.$ The loss in such an interval is at most $\delta $ $S.$ Indeed the costs proportional to $S$ are $O(b+Z+1/l+\sigma +\omega )$ plus the special path and pruning errors, with constants fixed before choosing their accuracy. All further additive tolerances on $H$ can be taken arbitrarily small compared with $\delta \xi .$ The r-edge law can be made accurate to a prescribed fraction of $\sigma $ before fixing $l,\allowbreak $ and its $O(1/l)$ errors have absolute constants. There is no $\beta $ term, because the single deletions only lose short differences. For early scales use the stronger absolute loss specified above in place of $\delta .$

For each missing $h$ use $x,\allowbreak M-(h-x)$ with $.4h\le x\le .6h,\allowbreak $ both repair-marked, as in Appendix~\ref{app:concentrated-leaves}, \S{}6. On the early intervals there are at least $.05p{_{1}}{^{2}}h$ disjoint choices, and elsewhere at least $.05p{^{2}}h.$ Fixed labels and the exclusions of \S{}2 fit these bounds and we may exclude fixed flanks too. Use bounded differences and the same summation of early failure probabilities. Choose pairs greedily. A previous repair cannot obstruct the list when its deficit is below $(2/3)h,\allowbreak $ by the depths. To avoid a mismatch of tolerances at the changeover, first make the repairs for $h$ in the early intervals. For any later $h$ whose range of intersecting repairs meets an early interval, all its candidates still lie below $T{_{1}}/16$ in depth. Hence the $p{_{1}}$ list bound holds there too. Taking $\delta $ sufficiently small proves success. Repair marks were excluded from every matching and high activation.

Through $h\le 4T{_{l}}$ place these pairs on separate reserved two-position segments. All special segments and their omitted buffers are on the preselected groups of \S{}3. They may receive extra increments on any of their numerical positions. There is at most one such reservation per group. For $h>4T{_{l}}$ take a separate retained hole for each repair, cancel that hole and place the pair in slots three and four of its six interiors. These labels are clear of fixed short flanks and the high boundary contacts. They cannot be adjacent to a regular $X$ color or a flag because the latter require both neighbors free of repair marks. Hence no new increment is created there. There are enough holes since the late repairs cost $O(\delta H)$ and $q$ was fixed earlier.

\subsubsection*{$8.$ Exact numerical completion}
Keep all marks. After the repairs of Section 7 fill every vacancy flanking regular $X$, flags, fixed shorts or activated boundary contacts with distinct free receivers. Their tree neighbors are unassigned. Section 7 bounds unfilled forced receivers by an arbitrarily small fraction of $H$; fixed shorts and boundary contacts cost $O(\varepsilon H)+o(H)$ and $O(T_l)$ respectively. Only ordinary special segments could already occupy these latter flanks. Subsequent shorts must use flags.

Leave hole interiors aside except for the repair pairs. The remaining greedy assignments and incident differences cost $O(\beta H)+o(H)$ independently of the late separator cutoff. Indeed each missed component (including intermediate omissions) has at most twice its order in internal edges and fixed contacts together. Other edges meet omissions. Deletions, special segments, buffers, path cuts and receiver neighborhoods have bounded incidence per counted vertex. Omitted contact neighborhoods have degree bounded before $\beta$ is chosen. Extra separator incidences and prior fixed uses of $P,D_0$ cost $O(\varepsilon H)+o(H)$, and new receivers consume at most $bH$ labels of $P$.

Above that earlier degree bound (increased to at least three) process the unassigned vertices first in rooted forest order. They are in missed components with at most one fixed and one earlier high neighbor by closure and rooting. Other components are separated by omissions or fixed vertices, marks and prefilled paths have buffers, and preplaced boundary roots have only bounded-degree omitted off-site neighbors. Thus a fixed number of earlier neighbors suffices throughout, including the final parity leaf.

For any such neighbor tuple and either parity there are $\Omega(H)$ middle flagged $P$ labels giving distinct lengths in $D_0$. Exclude the boundedly many zeroes and midpoints. Even exterior neighbors are within $N$ of the inner interval, so lengths lie in $J$. The flag and distinct length tests are independent with fixed positive floors. Each trial affects boundedly many candidates, giving simultaneous concentration over polynomially many tuples, including the empty one. Used labels forbid one choice each and lengths at most twice the tuple size. The parity leaf sets the odd-degree rank sum to $\binom Q2\bmod2$ in original quotient coordinates.

Compare the exact counts in Section~\ref{interfaces} with $6q|I|,7q|I|$ up to $o(H)$ for the original pools. There were $q|I|+O((\sigma+\delta)H)$ holes with disjoint $E_0$ endpoints. Cancellations and pool uses therefore leave only $O(\beta H)+o(H)$ surplus labels and lengths outside the pools. Each surplus label is clear of shorts and goes third in a fresh hole. For each surplus length $d\in J$ use positions three and four of another hole with a fresh $P$ pair. There are linearly many such pairs simultaneously by $|I|-d\ge.2|I|$ and bounded participation of independent membership trials. Finish all cancelled interiors with the same middle lists above, now needing at most two neighbors and no flag (A.5). No further shorts occur. All three surviving pools are subsets of the original draws with $O(\beta H)+o(H)$ edits. Section~\ref{interfaces} now gives exact completion for the surviving pairing.

\subsubsection*{$9.$ Checking actual group orders}
Let $v{_{C}}$ denote the number of groups in a local mark cell. Let $J{_{C}}$ be half the sum of base increments received by the packets of that cell from short neighbors. With $w{_{x}}$ the half-width of short packet $x$ define $A{_{X}}=\sum {_{x\in X}}$ $(W-w{_{x}}).$ We claim, with the parameters above chosen sufficiently accurately, that $|J{_{C}}-p{_{C}}$ $A{_{X}}|$ $\le $ $\theta $ $v{_{C}}$ $D/20.$ $(6)$ The proof of this estimate is the reason for distinguishing the special and regular label uses. We give the error accounting.

Each group has one primary receiver. Weight regular short colors in bin $j$ by a representative $t_j$ of $(W-w_x)/W$, counting either flank whether occupied or not. Set $\mu=\sum_j t_j x_j/r_0$. At receiver $z$ with flank $y$, D.2 gives the factor $\sum_j t_j X_{j,y}/R_z$. By (5) and Section~\ref{interfaces} its replacement by $\mu$ costs arbitrarily little on scale $H$ per cell. Repeating with weights one and separating receiver parities, the difference between the two flank counts has zero main term. Thus the opposite increments of magnitude $2b_{\rm shift}$ from A.3 cancel to the same accuracy. Here the shift differs from the free receiver fraction $b$.

Flags matter only in the middle and its immediate flanks, where $L_z\ge.9$. By (5) discard positions with $R_z<.8r_0$ at arbitrarily small integrated cost. The flag factor is then at most $4p_0/r_0\ll\theta$. Section 7 gives $2\mu(1-\sigma)v_C$ weighted incidences and at most $\sigma v_C$ missed receivers up to arbitrarily small additive errors on scale $H$. Each vacant regular short color or missed receiver costs at most two incidences. Multiply by $W/2$ for the half-order. The $\pm4$ corrections cost $O(v_C)$, negligible as $W\to\infty$. Thus the primary contribution is $\mu Wv_C$ within any prescribed small multiple of $\theta v_CD$: choose bin mesh, flag ratio and $\sigma$ small relative to $\theta$, and additive tolerances after the positive cell masses are fixed.

For the other recipients, count all vertices of the predetermined extra segments and all free receivers whether or not they actually receive increments. The concentration in \S{}7 puts at most $O((b+rZ)$ $p{_{C}}$ $H)$ $+$ $o(H)$ such vertices in groups of that cell. This uses their preselected groups, without any assumptions on assignment success or on which extra edges occupy them. Each vertex receives at most two increments of size $\le W+4+2b{_{\mathrm{shift}}}.$ There are no other recipients. Indeed the regular and flagged flanks use the receiver color or a free receiver, and boundary and fixed flanks use special segments or free receivers. The remaining repair pairs in holes and all subsequent ordinary placements avoid these flanks. Hence this further cost fits any sufficiently small multiple of $\theta $ $v{_{C}}$ $D$ by $b,\allowbreak rZ\ll \theta /K.$ In each group the number of possible recipients is at most $r+5,\allowbreak $ since the free and special reservations use distinct groups.

Finally

{\par\smallskip\noindent\leftskip=1em plus 1fil\rightskip=1em plus 1fil\parfillskip=0pt\small $|\mu WG-A{_{X}}|$ $\le $ $\mathrm{bin}$ $\mathrm{mesh}$ $\cdot $ $W|X|$ $+$ $O((b+Z+\varepsilon )$ $H$ $W)$ $+$ $o(HW).$\par\smallskip}
The regular counts excluded only fixed or omitted shorts, covering the reserved boundary directions, the neighborhood costs and the separator, and included both opposite tilts in the singleton bin. Any intermediate deletion can instead be charged to the arbitrarily small error. On multiplying by $p{_{C}}$ this bound fits the same accuracy. Together these estimates prove $(6).$

Write the base order of group $i$ as $S{_{i}}{^{0}}.$ Its half-balance $h{_{i}}=(S{_{i}}-S{_{i}}{^{0}})/2$ is integral. By the rounding bound of \S{}2 and the $r+5$ receiver bound, $|h{_{i}}|$ $\le $ $(r+10)D.$ By concentration of the centers the sum of $(S{_{i}}-k_iD)/2$ over a cell is $p{_{C}}$ times its total plus $o(HD),\allowbreak $ since the deterministic summands are bounded in units $D$ and each component governs a bounded number of groups. That total is $A{_{X}}+e{_{\mathrm{start}}}$ where $e{_{\mathrm{start}}}$ is the starting correction in the packet grid, by summing orders. Its location contributes a further $O(D)$ error. Thus $(6)$ gives $|\sum {_{i\in C}}$ $h{_{i}}|\le \theta v{_{C}}$ $D/4.$ The total balance is zero.

Distribute each cell balance over its at least $\theta v{_{C}}/2$ designated groups, each receiving an integer assignment of magnitude at most $D.$ Route the assignments in the common $24-\mathrm{permutation}$ graph and the residual balances within each local graph as in Appendix~\ref{app:long-region-absorption}, \S{}4. Each connection needs at most $(r+11)D$ by the expansion cut bound. Indeed every cell has a designated group, the designated balances are at most $D$, and subtracting them leaves local zero sums of norm at most $(r+11)D$. Section~\ref{interfaces} lifts these flows through the disjoint triples.

\subsection{A boundary supply without high degrees}\label{app:fork}
We prove case 3 of Section 1. We use the notation and construction
of Appendix~\ref{app:general-asymptotic}, here called A.1.
There are no low sites and no bundled requests. Two ingredients
must replace the contacts at these sites: a positive bias towards
long lengths in the regular forest, and a supply for the entire
$e$ share of the boundary. We give both, including the estimates
needed to retain the order of the constants in A.1.

\subsubsection*{1. Selection before the placement forest}
Uniform integrability implies that any $o(m)$ skeleton vertices
have total degree $o(m)$, by splitting at a fixed degree cutoff.
Induction gives the same conclusion for each fixed-radius
neighborhood. Consequently for any fixed radius we may restrict
to balls with all degrees bounded by a fixed constant, losing as
small a fraction of centers as desired. Otherwise take a diagonal
subsequence with cutoff tending to infinity and apply the preceding
observation to the vertices above it.

Use the unrestricted start of Appendix~\ref{app:unrestricted-quotient-start},
with the absolute starting requirements in part 5 below. Its
bounded skeleton set, including spike vertices, has $o(m)$ incidences
even after any fixed enlargement. Keep the singleton conventions
of A.1, local Section 2, with no $H_0$ sites. Add every singleton neighbor of the fixed start to the
middle separator before final closure. Omit only the remaining
degree-two neighbors from the matching. Omitting an unbounded
degree vertex with many already matched neighbors would not
justify the final greedy step. The extra separator incidence is
$o(m)$ by the neighborhood bound. Initially any such neighbor
has just one fixed neighbor since the start is connected. Insert
the separator vertices one at a time, closing after each insertion
as in Appendix~\ref{app:concentrated-leaves}, local Section 2.
In particular no new vertex has more than two earlier neighbors.
The parity leaf is chosen away from this neighborhood.
New fixed vertices use the middle interval, so their lengths to
the start are below the upper end of $J$. A chain continuing the
exceptional tip still has the prescribed ordinary continuation.
The only fixed exclusions near the ends on the early scales are
the spikes and their flanks.

There are $\Omega(m)$ disjoint copies of a tree $T$ with arms
$32,32,1$ in the actual tree, with bounded degrees throughout their
two-neighborhoods. Indeed strip the skeleton of leaves 32 times.
The remainder has linear order: otherwise its radius-32 neighborhood
has order $o(m)$, although it covers the tree. If stripping empties
the tree, a ball of radius 33 suffices, equally impossible.
Each survivor has two directions of length at least 32 in the
original skeleton, by tracing the successive pruning rounds, and
has a third edge since it was not a leaf. Take the first 32
\emph{actual} edges of each of those two directions and one actual
edge of a third. Restrict to bounded degree balls of radius 72,
avoid the start and a reserved parity leaf, and thin greedily to mutual
skeleton distance greater than 70 between centers. All these losses
leave linear supply. Make every vertex of the selected trees and
its immediate neighbors a singleton. This removes bounded prefixes
at skeleton vertices before splitting the remaining interiors.
Only this bounded additional cost per skeleton edge is incurred.
The estimates in A.1 for $X,G$ and the intergroup singletons still
hold: even the crude bound of $2KD/(W/32)$ positive pairs per
short interior leaves room for these prefixes in $2000Km$.
Take a sufficiently sparse fixed subfamily so that linearly many
other bounded-degree branches remain available.

One boundary placement will use 128 such trees and a separate
path on one million ordinary packets, all with the same numerical scale.
Reserve $\lceil 2T_l\rceil$ bundles of this form, using one segment
per group away from the protected interval, with unassigned buffers
on both ends, in place of the three-vertex reservations of A.1.
Use disjoint groups also for the other special and free reservations.
This fits since $Z=2^l\xi$ can be arbitrarily small. The supply
of trees was chosen before these reservations, and the grouping
did not depend on which trees would be used. Omit all reserved
trees and their immediate neighbors from the placement forest.
Their total incidence is $O(T_l)$ with constant fixed before
$\beta$. As in A.1 cut the skeleton at high degrees and then by
deepest subtrees: detaching a deepest remaining subtree of order
at least $R$ behind its root charges $R$ vertices per cut and
leaves pieces of order at most $1+R$ times the degree bound.
Take both thresholds sufficiently large. After closure discard
from the supply any bundle whose tree or buffer meets a fixed
separator vertex or whose tree touches a fixed vertex. These
cost $O(\epsilon H)+o(H)$ bundles by the separator degree bound,
with $\epsilon$ chosen after $Z$. Keep the omissions. Fewer than
$T_l$ bundles will be used, since each uses distinct deficits below
$T_l$. The ordinary segments remain deep inside groups, away from
any path cuts. There are no edges between different placed pieces.
An unused tree or segment is filled greedily with its buffers.

\subsubsection*{2. Balancing the regular lengths}
There are linearly many branches by the preceding pruning argument.
Choose a positive fraction of a single bounded skeleton degree
$d\ge3$ away from the reservations. Take $\eta H$ such singletons
and as many degree-two singletons between groups, rounding down.
They can be chosen separated by at least three, with every incident
edge retained and ordinary complementation on these edges.
Indeed first restrict the branch neighborhoods to bounded degrees,
then thin, and take $\eta$ sufficiently small. The intergroup
singletons are separated by long ordinary groups. The omissions
and separator incidence can be made smaller than the spare supply.
Select the actual sets after these cuts, keeping their counts
fixed. Both types have short width zero.

Write $h(t)=2t-1$ and let $G_b$ invert $t\mapsto t+b(t^2-t)$.
Instead of the contact tilt of A.1, at a uniform latent label $x$
keep its side of $1/2$ and replace $|2x-1|$ by $G_b(|2x-1|)$.
Use $b=a$ at the branches and $b=-a$ at the compensators.
The resulting densities $1+b h(|2x-1|)$ cancel exactly in the
singleton bin. Against the unchanged opposite endpoint $1-x$
the distance is $(t+G_b(t))/2$ with $t$ uniform. At distance $s$
write $z=G_b(t)$, so $s=z+b(z^2-z)/2$. The density is
\[
 R_b(s)=\frac{1+b h(z)}{1+b h(z)/2}
        =1+\tfrac12 b h(s)+O_{C^1}(b^2).
\]
The remainder is uniform through both endpoints by the implicit
formula with derivative bounded away from zero. Thus in A.1,
local Section 4, replace $\eta a$ by $(d-2)\eta a/2$ and $E$ by
$\eta[d(R_a-1)+2(R_{-a}-1)]-(d-2)\eta a h/2$.
This has integral zero and $C^1$ norm $O_d(\eta a^2)$.
Choose $a$ small and then the designation probability small as
there. The same positive-floor transition follows from
Appendix~\ref{app:hub-walk-bias}. The total label cancellation
survives common affine scaling, independent noise and discretization.
For the length estimates both signs of the difference are equally
likely given its magnitude, so the even-extension noise calculation
applies also at zero. Point bounds conditional on the latent
variables still follow from independent noises. This supplies
(2)--(5) of A.1 for the regular rows, with all contacts to the
middle separator treated as extra tests of arbitrarily small load.

\subsubsection*{3. A strict surplus from varying the depth slopes}
Give the center of $T$ slope 1, the short tip slope $5/2$ and the
vertex at distance $i$ along either long arm slope
$(1-3i/128)^{-2}$. All path vertices of the separate ordinary
segment have slope 1. For the entire bundle write
\[
 A_*=\sum_{vw}\frac1{a_v+a_w},\qquad B_*=\frac12\sum_v\frac1{a_v}.
\]
Here and below $vw$ ranges over the internal edges of the pieces.
To see the gain put $z_v=a_v^{-1/2}$. Then
\[
 4(A_*-B_*)=\sum_v(\deg v-2)z_v^2-
 \sum_{vw}\frac{(z_v^2-z_w^2)^2}{z_v^2+z_w^2}.
\]
For one tree the first term is $1-2/5-2/16$. The loss on the
short edge is $9/35$ and the other losses total at most
$128(3/128)^2$, by $(z_v+z_w)^2\le2(z_v^2+z_w^2)$.
The separate path costs just $1/2$ in $A_*-B_*$. Hence the
whole bundle has $A_*-B_*>4$, $499999<A_*<505000$.
In particular $B_*/A_*<1-7\cdot10^{-6}$.
The short contribution to $B_*/A_*$ is below $.009$.

\subsubsection*{4. From slopes to integer rows}
Take $U$ even. Use a continuous base $0\le t\le T_l/64$.
Give each piece a fair bipartition orientation to the two ends of
$[0,M]$. Use independent $V_v$ uniform on $[0,\alpha]$ for a fixed
absolute $\alpha>0$ sufficiently small. Take the integer depth
\[
 d_v=\lfloor U/2+a_v t+(t+U)V_v\rfloor .
\]
An edge has deficit $d_v+d_w$. Put
$A'=\sum_{vw}\mathbb E[1/(a_v+a_w+V_v+V_w)]$
and give bases mass $e(t+U)\,dt/A'$, with the profile $e$ of
Appendix~\ref{app:boundary-segments}. No deterministic component
slot is needed: reserve the actual copies first and assign any
selected rows to distinct copies afterwards. The depth and deficit
supports are below $T_l$ for large $H$ and no deficit is below $U$.

At depth $s$ on either side the label load is at most
\[
 (1-6\cdot10^{-6})e(s)+O(1/l),
 \qquad\text{of which at most } .009e(s)+O(1/l)
 \text{ is short}.
\]
Indeed condition on the slopes including their noises and change
variable to the unrounded depth. A unit cell has preimage length
at most $1/(a_v+V_v)$. The arguments $s$ and $t+U$ are comparable
within absolute factors, so the profiles differ by $O(1/l)$.
Use part 3 and continuity at $\alpha=0$.

More precisely we can take $\alpha\le10^{-9}$, since
$A'\ge A_* /(1+10^{-9})$. The exact finite sums and these margins
are checked in \texttt{Fork.lean}.

For deficits the corresponding continuous calculation gives
$e(h)+O(1/l)$ by the definition of $A'$. The lower bound can fail
on $[U,U+2\alpha U+2]$ and at the upper cutoff. At that cutoff
or beyond, $e(h)=O(1/l)$ whenever a slope misses the upper end,
since all sums of slopes are at least two. To pass to the two
floors, condition on $t$ and one endpoint noise. Rounding the first
endpoint down translates the unit interval for the second by less
than one. Its probability changes only if the translated or original
interval meets an end of the second uniform window within distance
two. Over the first noise this has probability $O(1/(\alpha(t+U)))$,
and the conditional change is at most $1/(\alpha(t+U))$.
Integration over $t+U\asymp h$ costs $O_\alpha(1/h)$.
Thus the upper estimate holds everywhere with this extra error.
The total lower loss on the first scale is additionally
$O(\alpha U+1)$.

Separate the bases by $S\le t+U<2S$, $S=2^j U$.
Every touched slot has depth or deficit in $[S/3,70S]$.
Conditional on the base and orientations, distinct label or edge
forms have rank two in the independent coordinates, since the
pieces are simple and disjoint. A specified pair therefore has
mass $O_\alpha(1/S)$ after integration. Reject label and length
collisions and labels within any required fixed folded distance
of one another, at cost $O_\alpha(1)$ per scale by a nonzero
linear constraint. Exclude the two word ends and the fixed spike
neighborhoods. The exceptional spike costs $O(1)$ and the others
cost $O(U)$ only when $70S\ge R_1 U-O(1)$ by the start margins.
Constants may include the fixed bundle order. There is no cost
here from later middle exclusions. Formally the continuous law
assigns weights to finitely many integer rows by integration.
Independent offsets supply a uniform bound $1/(\alpha S)$ per
coordinate, and the total mass in the scale is at most $S/A'$.
All implied constants here precede the choice of $U$.

\subsubsection*{5. Simultaneous budgets and the first scales}
Keep the $u$ paths of A.1 of length $r=10^8$ and the regular $f$
forest. Replace the high contacts and three-vertex rows together
by the preceding rows. Before shrinkage the combined label envelope
at either end is
\[
 f+(1+1/r)u+(1-6\cdot10^{-6})e
 \le 1-5\cdot10^{-6}e
\]
up to the errors of the three laws, since $u\le10e$.
Take $p_1=10^{-9}$ here for repair labels below $T_1/16$, and
$p=\beta/1000<p_1$ elsewhere. For $e\ge .01$ the displayed gap
suffices at the ends. For smaller $e$ use the deletion saving
$\beta L_y$ or the gap from $f$ as in A.1. In the middle, $P$
and $E_0$ are accounted for exactly as there. Take $1/l,Z$ and
the mesh errors sufficiently small compared with the later
shrinkage and $\beta$. The rounding error $O_\alpha(1/h)$ at the
first scales is treated below.

Reserve a distinct short color for each base scale at a label
with demand there. Draw repair labels first. Orient folded adjacency
edges independently and fairly, with dummy edges at the ends.
At a sink outside repair colors choose at most one of the short
colors by thinning to the required marginals. Their sum is below
$.01$, and their supports are outside the middle pools. Suppress
them at fixed prohibitions. Thus no adjacent short colors are
possible. Forbid ordinary regular placements at these colors
and their two flanks. The probability lost is at most
$.03e+O(1/l)$ at a label by the neighboring estimates, so the
clear-position inequality for the regular budget still holds:
when $f>0$ the difference from $f$ is at least $10e$
before errors and the deletion saving. When $f=0$ regular requests
are absent or in the transition with $e\le .1$.
Apply the regular marking, short and flag trials of A.1 on clear
positions, testing required flanks too. Their preliminary probabilities
stay above $.4$: even five neighboring positions lose at most $.05$
to the new exclusions, there are no bundles, and all other costs
are as in A.1. The forced receiver count and top-up are unchanged.
Allocate the ordinary parts of the new rows and the $u$ paths
from the remaining total label probability, including positions
beside the new short colors. These are precisely the special
segments allowed to take extra increments. At lengths the demands
are $f+u+e$ before the deductions of A.1, so shrinking supplies
the same slack. Use separate colors by family and base scale,
allocated with one categorical draw per remaining slot.
A slot sees only a bounded number of scales. Classify slots
by the actual label or length, and by the requested color. Alternative
colors at one object are disjoint, so matchings in different families
cannot use the same object. The resulting trials
have bounded participation. Reject rows querying overlapping
blocks as above, increasing the fixed folded distance if necessary.

Here are details on uniformity of the early estimates. Fix
$\zeta>0$ sufficiently small compared with $10^{-4}p_1^2$,
allowing for the bounded number of intersecting scales and the
bundle size. Choose $\alpha\ll\zeta$ as well as small enough
for part 4. Call base scales $S\le\sqrt H$ early.
There $e=1$ throughout every touched slot and its neighboring
supports. There are no $u$ or regular demands there.
Shrink early rows by $1-\zeta$, later rows by $1-\sigma$ as
in A.1 with $\sigma\ll\zeta$. Give each early scale probability
at least $(1-\zeta/2)$ times its unshrunk load at every slot,
and later scales at least $(1-\sigma/2)$ times theirs.
These budgets fit also at the interface: wherever a later scale
can intervene the lattice error tends to zero, while at purely
early lengths it is below $\zeta/4$ by taking $U$ large.
For labels the fixed envelope slack at $e=1$ suffices.
At later lengths take $1/l$ and all approximation errors within
the $\sigma$ slack. A color with load below a small threshold
may be omitted by deleting the corresponding rows. With $O(S)$
slots the loss is at most the threshold times $O(S)$.
Choose the threshold and all matching errors separately for
early and late scales, below the respective desired losses.
Thus early requested probabilities have an absolute floor even
where some competing later probabilities are smaller. Categorical
draws with these marginals do not require a bound on the inverses
of competitors' probabilities.

On scale $S$ divide by the requested probabilities on available
rows. With its own indicator omitted a pinned load has expectation
at most $(1-\zeta)/(1-\zeta/2)$ on early scales, with $\sigma$
replacing $\zeta$ later. One trial changes the pin by $O(1/S)$
using the pair bound, and any covered-count objective by $O(1)$.
Only $O(S)$ trials matter. The simultaneous failure probability
is $O(S\exp(-cS))$ at fixed tolerances by bounded differences.
On success apply the deterministic rounding of Section~\ref{round}
with an objective for each intersecting deficit interval.
All constants for early tests are independent of $L$, including
the degree of trial dependence, since only repair, sink and
special categorical draws occur there. Choose $R_1,U$ large
before $L$ for the spike, lattice, collision, repair and rounding
bounds and the summable tails. Later scales start at diverging
size, so their fixed constants may depend on all later choices.

For $[s,2s)$ with dyadic $s\le128\sqrt H$ these estimates leave
fewer than $10^{-4}p_1^2 s$ misses, by the choices of $\zeta,\alpha$
and the later tolerances. Indeed only boundedly many contributing
base scales occur, each at most $3s$ up to an absolute factor,
and the first strip loss is $O(\alpha U+1)$. For larger $s$
no early base contributes. Use tolerances small compared with
$\delta$ there. Above the first regular support include the
finitely many interval objectives in the main matching as in
A.1. At the changeover all intersecting repairs are still below
$T_1/16$. Thus the disjoint repair lists and the greedy argument
of A.1, local Section 7, pay the same lengths with the stated
early and later budgets.

\subsubsection*{6. Returning to the common proof}
Give selected rows distinct reserved copies. Every neighbor of a
new short color is either in a special ordinary segment, a repair
segment, or vacant. Indeed a repair adjacent to such a color has
deficit below $4T_l$ by its depth ratio, so uses a reserved segment.
Fill vacancies there with free receivers, charging even unused
short colors. This costs $O(T_l)$ since all are at depth below
$T_l$. The flagged middle and the regular incidence scores
are unchanged. Outside assigned pieces the buffers have bounded
degree fixed before $\beta$, so the high-degree greedy order
of A.1, local Section 8, gains no extra earlier neighbor there.
Unassigned tree vertices in these bundles use the same flagged
greedy lists as other omitted singletons. The bound on extra
incidences is $O(T_l)$ with a fixed constant. Thus the same
parity leaf and the same seven-edge completion suffice.

The segment of one million positions fits within the $r+1$ allowance
of A.1, local Section 9. There is at most one reservation per
group and their set is fixed before center sampling. Their cost
in a cell of mass $p_C$ is therefore still
$O((b+rZ)p_C H)+o(H)$ recipient positions. In particular no
assumption about which copies were eventually used enters this
estimate. All branch pieces consist of short singletons already
charged to $X$. This verifies the incidence and transfer bounds
and completes the reduction to the common argument.

\subsection{A common shift at the contacts}\label{app:integrable-skeleton-degrees}
\subsubsection*{$3.$ Shifting every contact}
Fix $k\ge10^9$ and take $b,e$ from Section~\ref{app:cut-tip-splice}.
In particular $kb<D$ and $b/W\le10^{-7}$.
In Appendix~\ref{app:automatic-midpoint-ports}, \S{}\S{}1--3 add $b$ to \textbf{every} endpoint coordinate $p,\allowbreak p{}^{\prime},\allowbreak $ including those for singleton packets. Keep the signs from the unshifted calculation. At depth $j$ the state becomes the old $s{_{j}}$ plus $2b$ if $j$ is odd, with no change at even $j.$ It remains $2$ modulo four and all states are between $14$ and $e+12+2b.$ Use $M{_{0}}=4(e+12+2b)+8$ for the lower flow bound. For sufficiently large $W,\allowbreak $ $(\mathrm{floor}(W/100)-8M{_{0}})$ $>$ $.009$ $W.$ The cut capacity is checked in Section~\ref{interfaces}.

For a short position of width $w,\allowbreak $ with new incoming and outgoing states $s,\allowbreak t,\allowbreak $ keep $l=(W-w+t-s)/2$ and $r=W-w-l.$ The congruence $W-5w-4+s+t\equiv 0$ modulo eight holds since the change in $s+t$ is $2b.$ In the two return paths of Appendix~\ref{app:automatic-midpoint-ports}, \S{}4 the bound on states still holds. The interval $[l,\allowbreak l+w]$ shifts bodily by $(-1){^{j}}$ $b.$ The two prescribed ends undergo exactly this translation, including at a singleton. For positive width the offset from its own midpoint is unchanged. The ordinary endpoint indices also shift by $(-1){^{j}}$ $b.$ Their required sum changes by exactly the change in $t-s.$ The four-block inequalities in \S{}6 there still hold, since the endpoints before subtracting the low start are within $.001$ of the relative midpoint for all sufficiently large $W,\allowbreak $ and the same $.031$ bound holds on both start widths. The donated and terminal starts work with the same congruences and the new lower bound $M{_{0}}.$ All internal links have the same shift at both ends. The exterior cut tip uses the extra displacement in the splice.

The two changes at a short position are opposite, of
magnitude $2b$. Thus total demand is unchanged. For the primary
receiver use their signed difference. At special positions charge
$W+4+2b$ per incidence.

At the high endpoint $x$ take $2k$ single edges in other directions.
Continue from $x$ along the approach path and into the long edge to
total order $2(ND+E-e)$ for sufficiently large fixed $N$.
Prescribe all contacts including $x$ and the arm ends as in
Appendix~\ref{app:bounded-degree-arbitrary-chains}, local Section 2,
replacing $R$ by $R+b$. Split the approach into singly marked paths.
Appendix~\ref{app:prescribed-deficits} applies with margin $(R_1U+30)D$,
since the approach is $o(D)$ and the number of pieces is bounded.
All internal degree-two coefficients vanish, so the low tip receives
its extra $2e$ automatically by Section~\ref{app:cut-tip-splice}.
The exceptional spike is the singleton just beyond the cut tip, paying $HD+2e$ where $H=Q-2N.$ Use Section~\ref{app:cut-tip-splice} throughout. The $U$ ordinary spikes may all use unused edges at $x.$ At the opposite end their numerical depths are consecutive, still beyond $N+R{_{1}}U$ by the margin at $x.$ In folded order these are separated by two. Preassign each distinct flanking label once, on a fresh free receiver, allowing both increments to that receiver when between two spikes. The proofs of the load and edit estimates only charge $O(U)$ forbidden labels on the scales reached by the spikes. The two-incidence bound per receiver remains valid. The whole fixed initial assignment is connected. In the integrable case its fixed-radius neighborhoods cost $o(Q)$. In the concentrated case use the low-site treatment of Appendix~\ref{app:general-asymptotic}, local Section 2.

\subsection{Forward and backward starting paths}\label{app:bounded-degree-arbitrary-chains}
Use the notation of Appendix~\ref{app:unrestricted-quotient-start}.
Here $\Delta$ bounds only the local degrees used to define the first
star. The parameter $r$ in this construction counts required branches,
independently of the length of the special paths in Appendix A.
\subsubsection*{$2.$ A start along a path with prescribed contacts}
Use the forward path below from Appendix~\ref{app:unrestricted-quotient-start}.
Put $k=2r+4$. The whole path has length $O(D)$ and both end lengths exceed $C_kD$.

At the first vertex $x$ spend exactly one actual edge on each incidence except the first path edge. The resulting small star, possibly a singleton, has all these new vertices marked as contacts. Append a tail along the first path edge. The old coefficient at $x$ in Appendix~\ref{app:prescribed-deficits} is $\mathrm{deg}(x)-2,\allowbreak $ a unit modulo $D$ since the skeleton degree is one or at least three. Choose an even total order $2(N{_{0}}D+E-e)$ with $N{_{0}}$ a sufficiently large fixed integer. Choose the sides consistently with the star and this tail length. Prescribe every contact and the tail tip to have deficits $a{_{U}}=-1-e-R,\allowbreak $ $a{_{V}}=R-e$ $\mathrm{modulo}$ $D,\allowbreak $ on their respective sides, \textbf{adding $2e$ to the tip deficit only} for Section~\ref{app:cut-tip-splice}. Use the free $x$ coefficient to pay for the tip. This works by Appendix~\ref{app:prescribed-deficits} with both indices and deficits at least $(T{_{k}}+20)D,\allowbreak $ where $T{_{k}}$ is from its \S{}4. Write $l,\allowbreak b$ for the band sizes, $t$ for the tip deficit. Both $t$ and the order are at most $(2N{_{0}}+2)D.$ Take $C{_{k}}>10{^{4}}(N{_{0}}+K+10),\allowbreak $ where $K$ is the fixed ordinary group parameter in the applicable case. We allow this additional dependence on $K$ throughout.

Continue with an even number $2p$ of vertices, $p$ a multiple of $D,\allowbreak $ stopping within $D$ of the middle of the last edge. Take the upper extension of entry $t.$ At every further branch prescribe the new local index to be $e+R$ $\mathrm{in}$ $U,\allowbreak $ $e-1-R$ $\mathrm{in}$ $V$ $\mathrm{modulo}$ $D.$ The Appendix~\ref{app:prescribed-deficits} applies with entry $t$ and width $p$ as the end margins exceed $100t$ and every internal half-gap is $o(D)$ or exceeds $100t$, using the side opposite the old tip first. Its endpoint has the required deficit. Set $N=N{_{0}}+p/D.$ The last edge has ample length remaining.

As in Section~\ref{app:cut-tip-splice}, put $F=l+p-ND+e=E+(l-b)/2.$ Each ordinary external contact has label $Dg+F+R.$ The tip label has an extra $-2e$ on the low side or $+2e$ on the high side. The initial contact deficits are preserved modulo $D$ since $p$ is a multiple of $D.$ The two displayed residues for local indices follow directly by inserting $l+y$ or $n-1-b-y$ into the label formula. At an end-band contact with final deficit $z$ (subtract $2e$ from $z$ for the tip) the quotient label is $N+(-1-z-e-R)/D$ $\mathrm{in}$ $U,\allowbreak $ $Q-N+(z+e-R)/D$ $\mathrm{in}$ $V.$ All such labels are on the quotient path with labels $0,\allowbreak Q-1,\allowbreak 1,\allowbreak Q-2,\allowbreak \ldots ,\allowbreak N-1,\allowbreak Q-N.$ Indeed the low and high labels lie below $N$ and at least $Q-N$ respectively by nonnegativity and the congruence, and the exterior margins follow from the starting band sizes, $|l-b|=O{_{\Delta }}(1)$ and $|E|\le W.$ The exterior tree uses precisely the lengths above $(Q-2N)D+2e.$ Assign the first remaining vertex on the tail as a singleton at quotient distance $Q-2N$ from the nominal tip. Its actual edge pays $(Q-2N)D+2e.$ This is the exceptional first spike. Allow nominal quotient labels to coincide at the tip and an ordinary contact. Components outside the actual initial tree have one link each to it. Attaching them to the corresponding quotient labels preserves the tree property and gives exactly the required lengths after the expansion.

For the other $U$ spikes of Section~\ref{app:cut-tip-splice} it suffices to have $r=1000(R{_{1}}+10)(U+1)$ internal branches, rounding up. Every branch has an off-path direction. Keep one side with at least half the contacts. Discard numerical depths $\mathrm{min}(g,\allowbreak Q-1-g)>N-R{_{1}}U-20$ and thin to spacing at least ten. At most $R{_{1}}U+20$ are lost in the first step, and every ten successive depths give at least one choice by greedy spacing. Discard the neighborhood of the exceptional depth before thinning, using Section~\ref{app:cut-tip-splice}. Use the decreasing order of the retained depths for the $U$ ordinary spikes. Each first off-path vertex used is a singleton, even if a branch itself. Its two flanks in the folded word go to fresh free receivers with unassigned tree neighbors as in Appendix~\ref{app:general-asymptotic}, local Section 8. These exceptions use $O(U)$ labels away from the first $2N$ positions, at numerical depths at least $N+R{_{1}}U$ except that the one tip neighborhood can be shallower as detailed in the splice. Increasing $R{_{1}}$ absorbs their cost. The quotient degree bound is increased by at most two at initial positions.

\subsubsection*{$3.$ Backward tail}
For a prescribed number $r$ of branches let $B=C_{2r+10}$ and
choose $P$ as follows.
For any $a\ge B,\allowbreak $ take an initial core formed by at most $2r+4$ consecutive skeleton edges of lengths $\le aD$ with their subdivisions. At its first vertex $x$ reserve an extra direction for the tail. Include one actual edge of each other direction at $x$ outside the core, to make its final degree exact there. Mark the new tips and all other skeleton vertices on the core as possible contacts. Then a tail of length at most $PaD$ suffices to realize an even order $2(ND+E-e)$ with all contacts and the tip having the residues of \S{}2. We can ensure all their indices and deficits are $\ge (R_1U+30)D$. Indeed the free coefficient at $x$ works as before, and the number of singly marked path pieces is bounded in terms of $r,\allowbreak \Delta $ alone. Choose a sufficiently large admissible total order, increasing by at most $2D$ for its congruence. This gives the uniform $P$ by Appendix~\ref{app:prescribed-deficits}, \S{}\S{}1--2. Increase $P$ to exceed $10K+100.$ If $x$ is a branch this construction includes its full degree, so it needs no further contact.

Among the $r$ interior branches of this core repeat the
same-side selection and thinning as in local Section 2. Thus only
the endpoint $x$ needs to have every direction included.

\subsection{Local estimates for concentrated leaves}\label{app:concentrated-leaves}
\textbf{1. Coordinates.} Use the coordinates of Appendix~\ref{app:general-asymptotic},
$M=H-1$, deficit $M-d$ and dyadic scales from $U$ with $\gamma=.04$.
\subsubsection*{2. Fixed sites}
Process the supplying sites first. After each insertion close under
vertices having two assigned neighbors. Before an insertion an
unassigned vertex has at most one assigned neighbor. A cascade grows
from the insertion, so by acyclicity each forced vertex has at most
one earlier new neighbor and at most one old one. Contract the
connected start. If $j$ insertions force $q$ more vertices then
$2q\le j+q$ by the forest edge count. Thus the closure adds at most
$j$ vertices. Place forced nonsites in the middle two tenths. A
low site must avoid used labels, adjacent folded positions, used
differences from each of at most two neighbors and at most one
midpoint. Taking the first legal multiple of $B_0$ excludes only
$O(j+N+U+1)$ choices at step $j$. For fixed parameters the sorted
supplying labels thus satisfy $a_j\le Cj$ for $j\ge2$.
The first site is handled separately as in the main construction.
 Multiples near spikes may be skipped. This also follows if some parents were already inserted by closure. Differences to any outer vertex are at most $M-U$ by the large minimum for new low labels and the middle restriction for other labels. The only possible newly used lengths near $M$ are between a low site and an outer high vertex or spike. Their number with $0\le h<2S$ is $O(S/B{_{0}})$ for $S\ge U,\allowbreak $ since each such site has at most one edge to the connected start, and a site contributing there has $a{_{j}}\le 2S+N.$ The first site creates no such edge.

\subsubsection*{3. Switching sites}
Process successive high labels $y$ in decreasing order, with
nondecreasing assigned site $a_j$. The requested lengths $y-a_j$
strictly decrease. Each switch skips exactly $a_{j+1}-a_j$
deficits in an uninterrupted run of candidates. Through site $j$
the loss is therefore only $a_j-a_1$. Globally this is $o(H)$
since the number of sites is $o(H)$. On $[S,2S)$ the first switch
requires a diverging number of candidates and subsequent switches
have diverging minimum spacing. Hence wherever switches occur the
loss through this interval is $o(S)$ uniformly, using $a_j\le Cj$.
For the portion at a negative $a{_{1}}$ the candidate depths are $h-a{_{1}},\allowbreak $ just beyond the spikes. An exceptional spike and its flanks may block $O(1)$ such candidates, an arbitrarily small proportion as $S\ge U.$ Ordinary spikes and adjacent low sites other than this exception cannot block the first candidates there, since $B{_{0}}>100(N+U).$ More precisely, once $h$ approaches $B{_{0}}$ their possible losses are $O(S/B{_{0}}).$ At later sites, or throughout when $a{_{1}}=2,\allowbreak $ candidate depths are bounded by $2S,\allowbreak $ and the spikes cost at most $U+1$ only when $2S\ge R{_{1}}U.$ The low site at $2$ has no effect for large $U.$ The other fixed low sites cost $O(S/B{_{0}})$ by spacing. The same bound holds for fixed lengths by \S{}2. These bounds prove the estimate, with constants controlled by $B{_{0}},\allowbreak R{_{1}},\allowbreak U.$ Here the assertion about adjacent low sites for the negative first site concerns depths near the spike block. For all $h$ the number of such sites through depth $2S+N$ is at most $(2S+N+2)/B{_{0}},\allowbreak $ zero if $2S+N+2<B{_{0}}.$

\subsubsection*{4. Three-vertex paths}
Split $h\ge U$ into dyadic intervals $[S,\allowbreak 2S),\allowbreak $ $S=2{^{j}}$ $U.$ Set $\gamma {_{h}}$ $=$ $\gamma $ $\cdot $ $\#\{i$ : $h<T{_{i}}\}/l.$ Only intervals meeting $[U,\allowbreak T{_{l}})$ are needed. For each $h$ use

{\par\smallskip\noindent\leftskip=1em plus 1fil\rightskip=1em plus 1fil\parfillskip=0pt\small $w{_{hx}}=\gamma {_{h}}$ $/$ $|[.6h,\allowbreak .8h]\cap \mathbb Z |$ $\mathrm{for}$ $\mathrm{integral}$ $.6h\le x\le .8h$\par\smallskip}
and zero elsewhere. For each $x$ set $B{_{x}}=\sum {_{h}}$ $w{_{hx}}$ \textbf{in that interval}. Give a path with high center $M-x$ and low tips $h-x,\allowbreak k-x$ weight $w{_{hx}}$ $w{_{kx}}$ $/$ $(2$ $B{_{x}})$ for every ordered $h,\allowbreak k$ in the interval when $B{_{x}}>0.$ Counting multiplicities before exclusions, its family pays demand $\gamma {_{h}}$ at each deficit, uses high label $M-x$ with load $B{_{x}}/2,\allowbreak $ and uses each low position $y$ with load $\sum {_{h}}$ $w{_{h,\allowbreak h-y}}.$ The two label bounds summed over intervals are at most $.75\gamma $ and $3.6\gamma $ respectively. In fact at level $i$ both vanish at depths $\ge T{_{i}},\allowbreak $ and otherwise the respective upper bounds in level units follow from $(5/2)$ $\mathrm{log}(4/3)<.72,\allowbreak $ $5$ $\mathrm{log}$ $2<3.47$ by harmonic summation with $O(1/U)$ errors. For application of a level bound split the high and low marginals according to $w,\allowbreak $ even when the two tips of an individual row have different level contributions.

Discard $B{_{x}}$ smaller than a sufficiently small fixed $\tau >0,\allowbreak $ at cost $O(\tau $ $S)$ per interval. Every remaining row weight is $O{_{\tau }}(S{^{-2}}).$ Before requiring $h\ne k$ the five numerical slots have linear parts $x,\allowbreak $ $h-x,\allowbreak $ $k-x,\allowbreak $ $h,\allowbreak $ $k$ up to signs, pairwise nonproportional in the three free coordinates. Hence any pair has weight $O{_{\tau }}(1/S).$ Remove $h=k$ at cost $O{_{\tau }}(1).$ Remove rows using any fixed assignment in labels or lengths. This costs an arbitrarily small multiple of $S$ for the early scales by \S{}2 and the spike count, since $x$ and the tips all lie below $2S$ and a single resource has bounded load. For $2S\ge T{_{1}}/2$ the cost is $o(H).$

\subsubsection*{5. Rounding on an early interval}
At scale $S$ there are $O(S)$ slots. Each trial is used by boundedly
many slots and each row has bounded size. Deleting rows with two
slots testing a common trial costs $O(S)O(1/S)=O(1)$ in weight by
the pair bound above. For the other rows multiply by the indicators
of availability divided by their probabilities. At one slot omit
its indicator, keeping the divisor. A trial then changes the load
by $O(1/S)$ because only a bounded number of other slots can
change. The expectation is the uncolored load divided by availability.
A fixed shrinkage inside the available margin and bounded differences
give failure probability $O(S\exp(-cS))$ over all slots. A bounded
score changes by $O(1)$ per trial, with the same exponential tail
at fixed linear tolerance. Apply Section~\ref{round} to the resulting
deterministic weights. Summing over doubling $S$ costs arbitrarily
little as $U$ grows. Use the actual constant floors for the first
scales in Appendix~\ref{app:general-asymptotic}, local Section 7.

\subsubsection*{6. Repair lists}
For $d=M-h$ use $x,M-(h-x)$ with $.4h\le x\le .6h$.
For the long lengths in question these pairs have distinct low and
high entries and are disjoint as $x$ varies. Each requires two repair
marks. The expectation is at least $(.2h-O(1))p^2$ before exclusions
with the local marking probability $p$. Bounded participation gives
exponential tails. Use the fixed-site bounds above to retain
$.05p^2 h$ choices, with $p_1$ on the first scales. The debit for
earlier uses is computed in Section~\ref{interfaces}.

\subsubsection*{7--8. Final joins}
Use A.1, local Section 8, for the simultaneous greedy lists. On either side of a prescribed middle singleton or pair only one or two assigned neighbors occur. Exclude their ranks and midpoint. Each used length removes at most two choices per neighbor. For these ordinary vertices the same proof uses all middle $P$ positions without requiring a flag. The final counts and parity are proved in Section~\ref{interfaces}.

\section{Starting trees and the exceptional attachment}
\subsection{A starting tree with no degree or length-distribution condition}\label{app:unrestricted-quotient-start}
\subsubsection*{$1.$ Starting data}
Consider \textbf{any} sequence of skeletons with $m\to \infty $ edges and no degree-two vertices, with arbitrary positive chain lengths of mean $A\to \infty .$ Fix the integers $U,\allowbreak R{_{1}}\ge 1$ and the group parameter $K.$ After subselection there are fixed constants $L{_{0}},\allowbreak d$ such that for any fixed $L\ge L{_{0}}$ the following holds eventually. Take $W$ rounded down from $A/(2L)$ to a multiple of $8\cdot d!,\allowbreak $ $D=2W+1,\allowbreak $ $R=W/2,\allowbreak $ $Q$ nearest $n/D$ of the parity of the target order $n=mA+1,\allowbreak $ and $n=DQ+2E.$
We can make the initial assignment of Appendix~\ref{app:bounded-degree-arbitrary-chains}, \S{}\S{}2--3, allowing the shift of Appendix~\ref{app:integrable-skeleton-degrees}, \S{}3. In detail there is a bounded $N,\allowbreak $ $e\ge 18$ bounded with $e\equiv 2$ modulo four, $b\ge 0$ divisible by four with $b\le 10{^{-7}}W,\allowbreak $ and a connected actual tree with a folded alpha order occupying $l$ low and l' high positions, where $l+l{}^{\prime}=2(ND+E-e),\allowbreak $ $|l-l{}^{\prime}|=O(1).$ Use the ordinary label $Dg+l-ND+e+R+b$ on the extreme quotient
path $0,Q-1,\ldots,N-1,Q-N$, allowing several attachments at one
contact. Section~\ref{app:cut-tip-splice} gives the tip correction,
the exterior lengths and the $U+1$ spike depths. A bounded number
of skeleton vertices suffices even with unbounded contact degrees.
Reserve ordinary flanks separately, sharing where required.

\subsubsection*{$2.$ Selection before fixing the scale}
All selections below precede fixing $L$ and include the larger tip margins in Appendix~\ref{app:general-asymptotic}. First use the nearby diverging-degree vertex if one exists, as in
Appendix~\ref{app:general-asymptotic}, local Section 1. The preceding
shift construction only needs a fixed multiple of $D$ in an edge of
length $\Omega(A)$, including $3KD$ for continuation.

Otherwise set $r=\lceil1000(R_1+10)(U+1)\rceil$, $t=2r+4$.
Within skeleton distance $t+2$ of any edge of length at least $A$
degrees are uniformly bounded by some $d$, by subselection if necessary.
Choose $E_0$ of length at least $A$ followed by $2r+2$ edges of
length $O(A)$ on a path. Indeed, if the maximum is $O(A)$, extend
a maximum edge toward a vertex outside its bounded neighborhood.
If the maximum divided by $A$ diverges, fix $Z>4(1+d)^{t+2}$.
At most $m/Z$ edges exceed $ZA$. The radius-$t$ balls of their endpoints
cover fewer than $m$ vertices. Follow a path from such an edge to an
uncovered vertex and restart at the last such edge.

Pass to limits of the selected lengths divided by $A$, allowing infinity.
If the first limit is infinite, use $E_0$ as backward tail on a core
of the next $r+1$ edges, whose total length is $O(A)$.
Otherwise, if some $E_j$ with $j>r$ has positive limit, use
$E_0,\ldots,E_j$ forward. In the remaining case use the last edge
of positive limit as backward tail on the next $r+1$ edges of total
length $o(A)$. In both backward cases the required length, a fixed
multiple of core order plus $D$, fits with $3KD$ to spare.
Indeed fix $L$ only now. Since $D\sim A/L$, every positive limit
supplies any previously required fixed multiple of $D$, and every
zero limit gives $o(D)$. In the forward case impose also the
$100t'$ half-gap condition for every positive limit, where $t'$
is the entry bounded by $(2N_0+2)D$ in
Appendix~\ref{app:bounded-degree-arbitrary-chains}. This proves all
the selection assertions.
\subsubsection*{$3.$ Shift accounting}
At a receiver of given folded parity, the two neighboring
increments change with opposite signs, as proved in
Appendix~\ref{app:integrable-skeleton-degrees}, local Section 3.
We impose the two directional scores separately in
Appendix~\ref{app:general-asymptotic}, local Sections 7 and 9.

\subsection{Prescribing all marked residues in an alpha extension}\label{app:prescribed-deficits}
This deterministic result uses Appendix~\ref{app:alpha-tail-merge} and the path orders. It does not depend on the probabilistic matching arguments.

For an alpha labeling of order $n$ use the two bands $U,\allowbreak V$ of sizes $l,\allowbreak b,\allowbreak $ with indices equal to the label in $U$ and to $n-1$ minus the label in $V.$ Adjacent indices sum to each integer from $0$ to $n-2$ exactly once over the edges. Define the deficit $z$ of a vertex as the size of its band minus one minus its index. In ordinary labels this is $l-1-\mathrm{label}$ in $U$ and $\mathrm{label}-l$ in $V.$ Complementation preserves all deficits.

\subsubsection*{$1.$ Simultaneous prescription}
Let $T$ be a tree of order $a,\allowbreak $ partitioned into $c$ connected alpha pieces, each containing at most one marked vertex. Singletons are allowed. Fix a base $x$ anywhere in $T,\allowbreak $ an odd integer $D\ge 3$ and any residues modulo $D$ for the deficits of \textbf{all} marked vertices, including $x$ if marked. Then every sufficiently long path appended at $x$ gives an alpha tree realizing the prescriptions. A sufficient length is $C{_{c}}$ $(a+D).$ More precisely, if one can recursively split the piece tree across edges to single pieces at depth $d,\allowbreak $ one may take $C{_{c}}=2{^{20(d+1)}}.$ In particular on an arbitrary bounded-degree tree one may mark every vertex and use a length polynomial in a times $(a+D).$ On a path with $k$ marks one may take a polynomial in $k+1$ times $(a+D),\allowbreak $ regardless of the positions of the marks. All prescriptions use the final cut. Either bipartition orientation can be chosen.

We first build a seed as in Appendix~\ref{app:alpha-tail-merge}. The tail has positive length at $x.$ Temporarily allow one common additive error in all prescribed deficits modulo $D.$ The parity of the tail length and the side of every vertex relative to the tip will be independent of the prescribed residues for a fixed choice of splits.

For one piece start an ordinary seed with a tail at $x,\allowbreak $ of order at most $6a$ as in Appendix~\ref{app:alpha-tail-merge}. Its one possible error is common. For a split across uw write $F$ for the side containing $x$ and $u,\allowbreak $ $B$ for the other side containing $w.$ Construct the $F$ seed first, with its given targets and base $x.$ Prepare it with $u$ and its tip low. The preparations in the exchange preserve all old deficits, including when an ordinary odd path is appended at the low tip. Indeed the old low labels and the cut increase by the same amount, as do the old high labels. Write $f{_{U}},\allowbreak f{_{V}}$ for the prepared band sizes.

Choose $w$ to be high in $B,\allowbreak $ so the band $s$ of each $B$ vertex is already determined. Subtract $f{_{s}}$ from every $B$ target on that side. Construct $B$ with these targets and base $w,\allowbreak $ and prepare it with $w$ high and its tip low. Denote the prepared orders by $f,\allowbreak b{_{0}}.$ Write $x{_{0}}$ for the ordinary low label of $u$ and $z{_{w}}$ for the high offset of $w$ in $B.$

Use the exchange with these widths, for $0\le v<D.$

\noindent\hangindent=1.3em\makebox[1.3em][l]{\(\bullet\)}The first inverted even extension of $B$ has width $q=b{_{0}}+2f+v.$

\noindent\hangindent=1.3em\makebox[1.3em][l]{\(\bullet\)}The ordinary even extension of $F$ has width $p=z{_{w}}+q-x{_{0}}.$

\noindent\hangindent=1.3em\makebox[1.3em][l]{\(\bullet\)}The inverted even extension of $F$ has width $y=f+2p+3(b{_{0}}+2q).$

These are the original lower bounds or larger. Complete the outer odd path and tail exchange unchanged. On the old vertices the final deficits are exactly

{\par\smallskip\noindent\leftskip=1em plus 1fil\rightskip=1em plus 1fil\parfillskip=0pt\small $F$ $\mathrm{on}$ $\mathrm{either}$ $\mathrm{side}$ $z{_{F}}$ $+$ $y,\allowbreak $\par\smallskip} $B$ $\mathrm{on}$ $\mathrm{side}$ $s$ $z{_{B}}$ $+$ $q$ $+$ $f{_{s}}$ $+$ $p$ $+$ $y.$ Indeed an inverted even extension increases all old deficits by its width, and an ordinary one preserves them. Inserting a tree as the inner block preserves its own deficits and adds its two band sizes to the respective old deficits of the outer tree. The final change of edges moves no labels. Neither equality assumes balanced bands.

If the two input errors were $\alpha $ and $\beta $ relative to their own targets, the new errors relative to the original targets are $\alpha +y$ and $\beta +q+p+y.$ Their difference changes by two up to sign per step of $v.$ There is a solution since $D$ is odd. If one side has no marks, take any $v.$ Only the preparatory odd extensions and the one outer odd path affect parity, independently of $v$ and the targets. Relative sides follow from the core and tail parity. This completes the induction. By the same estimates as in the exchange the output order is at most $2048$ times the sum of the two unprepared orders and $D.$ For example $b{_{0}}+2q\le 24M$ for $M$ the sum of the two unprepared orders and $D,\allowbreak $ and all later estimates there follow as written. Inductively the order is bounded by $6\cdot 8192{^{d}}(a+D).$

Now request the parity of the intended final order. If an odd addition is needed, use an odd upper extension at the tip of width $p$ twice the current order, by the following calculation. Use folded indices measured
from the exterior of each band. If the current tip has deficit $z$,
put $p$ new positions on its side and $p+1$ on the opposite side
at the inner ends. Join to local index $z$ in the latter and traverse
the odd order of Appendix~\ref{app:alpha-tail-merge}. The entry is
legal since $2z<p$. For old band sizes $l,b$, the join has sum
$l+b-1$ and the new internal sums run from $l+b$ to $l+b+2p-1$.
The new tip is on the opposite side with deficit $z$. It increases all old deficits by $p$ and those on the side opposite the old tip by one further unit. Subtract that unit from the targets on that side \textbf{before} the relative construction. This is possible because its parity and relative sides are independent of targets. The resulting errors are again common.

An even upper extension at the new tip with width greater than its deficit adds an arbitrary common residue to the old deficits, so choose the width between the current order and that order plus $D-1$ to make all prescriptions exact. An even lower extension of any width greater than the current tip index leaves these deficits unchanged. It can reach any sufficiently large requested order of the selected parity. The odd extension multiplies order by at most six, the even upper one gives at most three times its input order plus $2D,\allowbreak $ and reaching at least four times the resulting order suffices for the last extension. This proves the claimed bound.

For the bounded-degree consequence use singleton pieces. On $r\ge 2$ vertices a centroid has a branch of size at least $(r-1)/\Delta $ and at most $r/2,\allowbreak $ by the centroid property and averaging. Splitting at its first edge reduces both sizes by a fixed fraction. Thus $d=O{_{\Delta }}(\mathrm{log}$ $a).$ For a path cut into at most $\mathrm{max}(1,\allowbreak k)$ intervals each with at most one mark and halve the piece count recursively.

\subsubsection*{$2.$ Simultaneous control of the cut tip}
In any folded alpha tree one has $\sum {_{v}}$ $(\mathrm{deg}(v)-2)$ $z{_{v}}$ $=$ $1-n/2-(l-b){^{2}}/2.$ $(1)$ Indeed the sums of deficits along edges are also $0,\allowbreak \ldots ,\allowbreak n-2,\allowbreak $ by reflection. Subtract twice the sum of all deficits. In the tree extended at $x$ this gives

{\par\smallskip\noindent\leftskip=1em plus 1fil\rightskip=1em plus 1fil\parfillskip=0pt\small $z{_{\mathrm{tip}}}$ $=$ $n/2-1+(l-b){^{2}}/2$ $+$ $\sum {_{v\,\mathrm{in}\,T}}$ $(\mathrm{deg}{_{T}}(v)+[v=x]-2)$ $z{_{v}}.$\par\smallskip}
The half-integers sum to an integer, and $2$ is a unit modulo $D.$ Both $n$ and the squared imbalance are determined by the tree and requested tail length alone. Thus if one old coefficient is invertible modulo $D$ and its vertex is free, all other old deficits \textbf{and} the tip deficit may be prescribed simultaneously. Use \S{}1 with the computed target at the free vertex. For this application the pieces must accommodate all vertices with nonzero coefficients, taking arbitrary residues where otherwise unspecified. In a bounded subdivision pattern only a bounded number of extra marks are needed.

For any fixed $V$ one can ensure that all old contacts and the tip are at indices and deficits at least VD, increasing the bound by a constant times $(V+1)D.$ Indeed take the last even upper width at least the previous order plus $(V+2)D.$ All old deficits and the new tip index are then large. Leave at least $(V+2)D$ for the final lower width, which shifts all old indices up by that width, retains the latest tip index at the new tip and increases its deficit by that width.

\subsubsection*{$3.$ Local interpolation on a path}
In an even two-band path of width $b$ the sequence of indices starts in $U$ at $t$ and ends in $V$ at $b-1-t.$ The latter follows by summing the edge sums. Blocks of successive widths with the same local entry concatenate by translating by the sum of previous widths. The missing sum at a join after width $w$ is $2w-1.$ Reflecting both indices within the block changes entry $t$ to $b-1-t.$

For each fixed $k$ there is a constant $C{_{k}}{}^{\prime}$ with the following property. At up to $k$ positive path positions strictly below $u$ $(\mathrm{zero}-\mathrm{based}),\allowbreak $ prescribe arbitrary folded \textbf{index} residues $y{_{i}}$ modulo $D.$ For any integer $s\ge C{_{k}}{}^{\prime}(u+D),\allowbreak $ there is a block of width strictly between $s$ and $1.5s,\allowbreak $ entry $s,\allowbreak $ realizing all these residues. The width is an output.

Take the first $u$ vertices as a path, with base the last vertex and hence a tail continuing it. Prescribe deficit zero modulo $D$ at the first vertex, and $s-y{_{i}}$ at each specified vertex. By \S{}1 take even order $2b\le C{_{k}}{}^{\prime}(u+D)/2,\allowbreak $ increasing the constant if necessary. Both bands have size $b.$ If the first index is $a{_{0}},\allowbreak $ apply a lower extension at the tip of width $s-a{_{0}}>b.$ The first index becomes $s$ and each prescribed index becomes $y{_{i}}$ modulo $D,\allowbreak $ since differences of indices are the negatives of the differences of deficits. The new width is $s+1+z{_{\mathrm{first}}}$ with $z{_{\mathrm{first}}}<b.$ Complement if needed to start in $U.$

\subsubsection*{$4.$ A bounded set of marks}
Fix $k$ and $T_k>2C'_k+2$. In a path of width $B$ and entry
$t\ge T_kD$, let at most $k$ mark positions $h$ have half-positions
$\lfloor h/2\rfloor$ in $[100t,B-100t]$. Suppose consecutive
half-position gaps are either $o(D)$ or greater than $100t$.
Then all prescribed index residues are attainable for large $D$.

Break at the large gaps. In each cluster start a block at half-position
$a$ one before the first marked half-position. Its marked indices
$h-2a$ are positive and, since $k$ is fixed, their maximum plus one
is $u=o(D)$. Apply local Section 3 with $s=t$ and residues $y_h-a$,
as $C'_k(u+D)<t$. Each block uses less than $3t/2$ width.
All remaining intervals, including both ends, have width greater
than $t$ and admit the ordinary even order of entry $t$.
Concatenation adds exactly $a$ to both indices in the chosen block
and preserves the outer endpoints.

\subsection{Merging two alpha labelings with temporary paths}\label{app:alpha-tail-merge}

\paragraph{Endpoint orders used throughout.}
For prescribed labels on paths and their alpha labelings see
Cattell \cite{cattell}. We give the endpoint construction here.
In alternating classes of sizes $b+\delta,b$ with $\delta\in\{0,1\}$,
index both from zero. We need consecutive edge sums $0,\ldots,2b+\delta-2$
in some order, starting at index $e$ in the first class and ending at
$b-1+\delta-e$ in the last class. We take $0\le e<b+\delta$, excluding
$2e=b$ for positive $b$ when $\delta=1$. The actual ranks may be taken
as $b+i$ and $b-1-j$, so a sum gives a difference one larger.

Here is an induction on the order. For $e=0$ list $\lfloor i/2\rfloor$
for $0\le i<2b+\delta$. Reflect both classes if necessary to reduce to
$2e\le b-1+\delta$ (reflection also reverses the range of sums).
In the even case $b=2e+1$, concatenate the two lists
\[
 e-\lfloor(i+1)/2\rfloor,\qquad 2e-\lfloor i/2\rfloor
 \quad(0\le i\le2e\text{ in each list}).
\]
The first uses first-class indices $0,\ldots,e$ and second-class
indices $0,\ldots,e-1$ and the second uses their complements.
The sums descend from $2e-1$ to zero and from $4e$ to $2e+1$,
with joining sum $2e$.

Otherwise take $p=e+1$, increased by one if $\delta=1$ and $b=3e+1$.
Use the even construction of width $p$ starting at $e$, then the
construction of widths $b-p+\delta,b-p$ starting at local index $e$,
adding $p$ to its indices. Both orders are smaller. Indeed $b-p\ge e$
in the even case and $b-p\ge e$ in the odd case as well, including
$2e-1\ge e$ in the exceptional choice. The latter choice avoids
$2e=b-p$. The join has sum $(p-1-e)+(p+e)=2p-1$, precisely between
the two ranges. The last index is as required.

\subsubsection*{Statement}
An alpha labeling of a tree of order $n$ uses $0,\allowbreak ...,\allowbreak n-1$ with each length $1,\allowbreak ...,\allowbreak n-1$ exactly once, and all edges cross a cut. With cut a the low ranks are below a and the high ranks are at least $a.$ A seed for $(G,\allowbreak r)$ consists of such a labeling after appending a positive number of path vertices at $r.$ The path is called its tail, with its tip at the free end. Its order includes the tail.

Take seeds $F$ and $B$ on disjoint cores $G$ and $H.$ Fix any vertex $u$ of $G$ and any vertex $w$ of $H.$ Join the \textbf{cores} by the single edge uw. The joined tree has a seed at the original base of the $F$ tail, of order at most $2048$ $(|F|+|B|).$ The base of the $B$ tail is arbitrary. No part of it remains attached to $H.$ Both tails and all auxiliary vertices form one path on the $F$ side.

\subsubsection*{Operations}
Complementing all ranks exchanges the sides. Reversing the ranks within both sides (inversion) replaces each length $d$ by $n-d.$ For an inner tree of order $n$ with low port $x,\allowbreak $ and an outer tree with cut $c$ and high port $c+x,\allowbreak $ translate the inner by $c,\allowbreak $ raise the outer high ranks by $n,\allowbreak $ and link the ports. The lengths are the inner interval, $n$ on the link and the outer interval raised by $n.$ The cut is $c$ plus the inner cut.

For a low tip at $y$ one can append an even path of $2v$ vertices if $v>y,\allowbreak $ or an odd path of $2v+1$ vertices if $v>2y.$ Indeed use an outer alpha path with cut $v,\allowbreak $ first rank $v+y$ and last rank $y$ in the even case or $2v-y$ in the odd case. The even operation leaves the tip low at $y$ and adds $v$ to all old low ranks, preserving the offsets of old high ranks from their cut. The odd operation changes the tip's side. An even operation between two inversions increases the tip's low rank by $v,\allowbreak $ leaves all old low ranks unchanged, and increases all old high offsets from the cut by $v.$ For this variant take $v$ at least the current order so it works at the inverted tip.

\subsubsection*{The exchange}
Prepare $F$ so that $u$ and its tip are low and $B$ so that $w$ is high and its tip is low. If the relation of sides needs changing, orient the tip low, append an odd path with $v$ twice the current order, and complement as needed. This costs a factor at most six. For now denote the orders by $f,\allowbreak b$ and the low ranks of $u$ and the $F$ tip by $x{_{0}},\allowbreak y{_{0}}.$

On $B$ perform the inverted even operation with $v=b+2f.$ The high offset $x$ of $w$ is now at least $2f.$ Write b' for the new $B$ order. Append $2(x-x{_{0}})$ path vertices at the $F$ tip by the ordinary operation, possible since $x-x{_{0}}>y{_{0}}.$ Write f' for this intermediate order. Perform the inverted even operation on $F$ with $v=f{}^{\prime}+3b{}^{\prime}.$ The rank of $u$ is $x$ and the tip rank $y$ is at least $3b{}^{\prime}.$ Write f'' for this order.

In $B$ let $l,\allowbreak h$ be its low and high class sizes, $t$ the low rank of its tip and $d$ the length of the \textbf{first} edge of its tail from the base. Put $p=d+t-h+y.$ Then $p>2t$ since $y\ge 3b{}^{\prime}.$ Use an outer odd path on $2p+1$ vertices with cut $p,\allowbreak $ first rank $p+t$ and last rank $2p-t.$ Insert $B$ into this path at its tip by the block join. The new cut is $p+l$ and $w$ is high at offset $x.$ Now insert $F$ by linking $u$ to $w.$ This gives an alpha tree, with all the edges of the intended two cores.

Delete the first edge of the $B$ tail and join the $F$ tip to the last endpoint of the outer path. The deleted length is $d+f{}^{\prime}{}^{\prime}$ since $B$ edges were translated intact before the $F$ insertion. The new endpoints have ranks $p+l+y$ and $2p-t+b{}^{\prime}+f{}^{\prime}{}^{\prime}.$ Thus the new length is $p-t+h-y+f{}^{\prime}{}^{\prime}$ $=$ $d+f{}^{\prime}{}^{\prime}.$ It crosses the cut. The $F$ tail now continues backwards through the outer path and backwards through the detached $B$ tail to its first new vertex. The graph is exactly the claimed core plus one tail. This also covers a $B$ tail of one vertex before preparation.

For the order estimate let $M$ be the sum of the two orders before preparation. We have $f+b\le 6M,\allowbreak $ $b{}^{\prime}=3b+4f\le 24M,\allowbreak $ $f{}^{\prime}\le f+2b{}^{\prime}\le 54M,\allowbreak $ $f{}^{\prime}{}^{\prime}=3f{}^{\prime}+6b{}^{\prime}\le 306M$ and $p\le 2b{}^{\prime}+f{}^{\prime}{}^{\prime}\le 354M.$ Thus even $f{}^{\prime}{}^{\prime}+b{}^{\prime}+2p+1$ is below $2048M.$

\subsubsection*{Consequences}
A rooted tree of order $n$ partitioned into $c$ connected alpha pieces has a seed of order at most $6n\cdot2048^{c-1}$. Start a positive tail in each piece by the even operation at cost at most twice its order (one edge for a singleton). Merge from the root out, retaining the root tail. We use this for paths and stars. Only the subsequent constructions absorb the temporary tail.

\section{Placement laws and boundary loads}
\subsection{A uniform label law with an exact correction for hub contacts}\label{app:hub-walk-bias}
\subsubsection*{$1.$ Tilting two labels}
Write $G_b=H_b$ and $h=h_1$ as in Lemma~\ref{tilts}. Use common uniform input on one side and
its complement on the other. Opposite tilts $a,-a$ at a root and a
noncontact vertex cancel exactly in the label sum. The contact to
zero adds $a(2d-1)$ to the uniform length density, and all internal
edges together contribute a mean-zero $C^1$ error of norm at most
$Ca^2$ times the sum of the two degrees. For contact to one reverse
the tilts. The compensator may be in another component.
\subsubsection*{$2.$ A bounded right inverse that keeps the label law unchanged}
Let $\int_0^1g=0$ and $k(d)=g(d)/(2(1-d))$ extend continuously.
Write $Aq(x)=\int_0^1q(|x-y|)\,dy$ and
$Bp(d)=(1-d)^{-1}\int_0^{1-d}p(x)\,dx$, with continuous endpoint value.
On symmetric continuous mean-zero functions $p$ (symmetry about $1/2$),
$ABp$ is symmetric of mean zero by integration in $d$, as is $Ak$.
With $P(x)=\int_0^x p$, symmetry gives
$(ABp)'=-P(x)/(x(1-x))$. Thus twice the oscillation on the first half
is at most
\[
 2\|p\|_\infty\int_0^{1/2}\frac{\min(x,1/2-x)}{x(1-x)}\,dx
 =3\log(4/3)\|p\|_\infty .
\]
This bounds $\|2ABp\|_\infty$. Solve $p=Ak+2ABp$ by contraction.
With $q=k+2Bp$, the correction $C(x,y)=q(|x-y|)-p(x)-p(y)$
has row integral $Aq-p=0$ and distance density $2(1-d)(q-2Bp)=g$.
Its norm is at most $(1+4/(1-3\log(4/3)))\|k\|_\infty<32\|k\|_\infty$
for nonzero $k$.
\subsubsection*{$3.$ Realizing a small bias with uniform marginals}
Suppose a probability density $w$ continuous on $[0,\allowbreak 1]$ has

{\par\smallskip\noindent\leftskip=1em plus 1fil\rightskip=1em plus 1fil\parfillskip=0pt\small $w(d)=1+\tau (1-2d)+e{_{1}}(d),\allowbreak $ $0<\tau <.1,\allowbreak $ $\Vert e{_{1}}\Vert {_{C{^{1}}}}\le \tau /1000.$\par\smallskip}

Let $b=1-w(1)=\tau-e_1(1)$. Start with reflection $Y=1-X$
of a uniform $X$ with probability $1-b$, and two independent uniforms
with probability $b$. The respective distance densities are $1$ and
$2(1-d)$. Their mixture leaves the residual
\[
 g(d)=w(d)-1-b(1-2d)=e_1(d)+e_1(1)(1-2d).
\]
It integrates to zero, vanishes at one, and has derivative bounded
in absolute value by $.003\tau$. Hence $k$ of local Section 2 extends
continuously with norm at most $.0015\tau$. Use its correction $C$
and the transition
\[
 K(x,dy)=(1-b)\delta_{1-x}(dy)+(b+C(x,y))\,dy .
\]
This is a probability kernel because each row of $C$ integrates to
zero. Both terms are reversible for uniform measure, and the distance
density is exactly $w$. Moreover
$b+C\ge(.999-32\cdot .0015)\tau>\tau/2$. Thus each transition can
independently select a fresh uniform draw with probability $\tau/2$.
The reflection term need not have a two-dimensional density.

\subsection{From the transition to integer placements}\label{app:stationary-chain}
We record precisely where independence is needed. On a tree with a
uniform root use the kernel of Appendix~\ref{app:hub-walk-bias} on
the special edges and reflection on ordinary edges. Splitting off
a common uniform part of mass $\kappa$ below the floor leaves a
reversible probability kernel after normalization. Conditional on the
independent choices of parts, deleting the uniform edges gives
independent trees with uniform marginals. Indeed each deleted edge
starts a fresh uniform root, and reversibility allows either orientation.
This argument includes singular transitions.

At level $z$ contract every transformed coordinate by
$x\mapsto z+(1-2z)x$ and add independent noises uniform on
$[-\omega,\omega]$, with $\omega<z$ and $z+\omega<.02$.
A latent uniform coordinate has density $(1-2z)^{-1}$ throughout
$[.02,.98]$ after this operation. The grid probabilities are obtained
by taking the integer part after multiplication by $H$.
For any two mobile coordinates with bounded latent marginal densities,
the joint density after noise is a moving box probability divided
by $4\omega^2$. Moving the box by distance $h$ changes its probability
by $O(h)$ by the two marginal bounds alone. Thus for fixed $\omega$
the density has a uniform modulus of continuity. Summing along the
two grid diagonals for a positive difference $d$ gives its probability
times $H$ equal to the continuous distance density at $d/H$ up to
$o(1)$ uniformly, including $d=1$. Indeed the cell errors before
scaling are $o(H^{-2})$ on at most $2H$ squares. This justifies using
the distance law even on edges with a reflection component.

When the nine edges around eight consecutive vertices all choose the
uniform part, those vertices are independent of each other and the
exterior, conditional on the level. Their joint grid law dominates
$H^{-8}$ per tuple in $I^8$. The law of Appendix~\ref{app:bare-path-completion}
has mass at most $10^4H^{-8}$ per tuple for large $H$, by the sizes
of its central interval and its six-tuple set. Thus one may extract that
law with conditional probability $q|I|/(G\kappa^9)$ if this is below
$1/(2\cdot10^4)$. This leaves at least half the original mass pointwise
and selects $q|I|$ windows in expectation. The choice is uniform
over the levels since $G/H$ and $\kappa$ have positive lower bounds.
On the separate two-edge window, selecting two uniform edges makes
the central vertex independent of the two outer ones. Requiring both
outer latent values in $[.45,.55]$ still leaves probability
$.01\kappa^2$, sufficient for the thinning of
Appendix~\ref{app:general-asymptotic}, local Section 4.

\subsection{Keeping ordinary groups away from high concentrations of short packets}\label{app:boundary-segments}
Reserve bounded path segments so that a dense run of short contacts cannot force unbounded increments in one group.
\subsubsection*{$1.$ Loads for one end of the palette}
Use $H=M+1$, $d=M-h$ and levels $T_i=2^i T_0$, $1\le i\le l$, with $T_0/H$ small and fixed up to rounding and $T_l<M/100$. Set
\[
 e(h)=\#\{i:h<T_i\}/l,\quad f=(1-11e)_+,\quad u=1-e-f=\min(10e,1-e).
\]
Pay $f$ by the regular forest, $u$ by special paths and $e$ by the high contacts and three-vertex paths of Appendix~\ref{app:concentrated-leaves} in proportions $.96,.04$, reflecting if necessary. Use the same functions at label depth $s$. Each varies by $O_{c,C}(1/l)$ on $[cs,Cs]$ for fixed $0<c<C$, by counting intervening levels. The jumps of $f$ define a probability distribution on cutoffs. Regular positions must avoid contact flanks.

Use a separate family of paths of exactly $r=10^8$ edges. For any fixed accuracy $\varepsilon >0$ choose $l$ sufficiently large and then take $H$ large with the levels fixed as fractions of $H.$ There are fractional placements of these paths satisfying the following.

\noindent\hangindent=1.3em\makebox[1.3em][l]{\(\bullet\)}At every $h$ the length demand is $u(h)$ to within $\varepsilon .$ No deficit outside $[T{_{1}}/2,\allowbreak 2T{_{l}}]$ is used.

\noindent\hangindent=1.3em\makebox[1.3em][l]{\(\bullet\)}On either side at depth $s$ the label load is at most $(1+1/r)u(s)+\varepsilon .$

\noindent\hangindent=1.3em\makebox[1.3em][l]{\(\bullet\)}All rows have distinct labels and lengths. Their weights on any pair of distinct numerical resources total $O(1/H).$ There are $O(T{_{l}}/r)$ paths in total weight.

For a proof take a small positive constant $a<.01.$ At each integer $h$ of positive $u$ give total mass $u(h)/r$ to its path. Alternate low and high sides with fair first side. On the low side take depth $\mathrm{floor}(h/2)$ and on the high side $\mathrm{ceil}(h/2),\allowbreak $ in both cases plus an independent uniform integer from $[-w{_{h}},\allowbreak w{_{h}}],\allowbreak $ where $w{_{h}}=\mathrm{floor}(ah).$ The deficit is $h$ plus the sum of two independent noises. For a fixed label depth $s,\allowbreak $ the contributing $h$ satisfy $h=2s(1+O(a))+O(1).$ The number possible is at most $8as(1+O(a))+O(1),\allowbreak $ from the interval $(s-1)/(.5+a)$ $\le $ $h$ $\le $ $(s+1)/(.5-a).$ Each has noise probability at most $(1+O(a))/(4as)$ for large $H.$ Multiplication by the mean $(r+1)/2$ vertices of that side and by the input weight gives the label estimate with error $O(a+1/l)+o(1).$

For fixed target deficit $b,\allowbreak $ let $p{_{w}}$ be the convolution of two such uniform noises of radius $w.$ Its values are $(2w+1-|i|){_{+}}/(2w+1){^{2}}.$ On the entire union of the supports in $h$ of $p{_{w{_{h}}}}(b-h)$ and $p{_{w{_{b}}}}(b-h),\allowbreak $ $h=b(1+O(a))$ and $|w{_{h}}-w{_{b}}|=O(a{^{2}}b+1).$ The pointwise change is $O((a{^{2}}b+1)/(ab){^{2}}).$ Summing over $O(ab+1)$ terms costs $O(a)+o(1)$ when $b\ge T{_{1}}/2.$ With the constant radius the sum is one. Replacing $u(h)$ by $u(b)$ costs $O(1/l).$ This proves the claimed accuracy by the choice of constants.

Given $h$ the independent noise widths are $\Omega (H).$ The pair-weight assertion follows from rank two for any two distinct label or length forms. Coincidences can be rejected at cost $o(1)$ \textbf{per slot}. Indeed a label coincidence or signed length equality not identically zero is one homogeneous equation on the actual path labels. Together with a specified label or specified positive absolute length it has rank two unless proportional to the pin. In the latter case the coincidence forces the pinned value zero, which is outside the support. Thus a fixed pin and coincidence cost $O(1/H{^{2}})$ per unit weight. The support gives total path weight at most $T{_{l}}/r.$

\subsubsection*{$2.$ Simultaneous margins}
On the special support, shifts by $o(H)$ cost $O(1/l)$ by the dyadic bound. The harmonic estimates of Appendix~\ref{app:concentrated-leaves} give high and low three-vertex costs $.75\gamma e$ and $3.6\gamma e$ respectively, since contributing levels have $s<T_i$. Use the envelopes proved in Section~\ref{round} (\hyperref[terms-margins]{margins}), including the extra path endpoint only in label costs. Without independence the clear probability is at least $1-2(.96)e$ up to cutoff errors, exceeding $f$ by $9e$ wherever $f>0$. At $f=0$ a regular position can occur only for $e\le1/11+O_c(1/l)$: its level has a positive jump of $f$ and its depth is at least $cT_i$. This gives the transition margin. The first scales use no special $r$-edge paths.

For unused and clear probabilities $A,B$ and budgets $F\le B,F+S\le A$, take a regular color with probability $F/B$ on clear positions and a special one with probability $S/(A-F)$ on remaining unused positions, skipping zero demands. Subdivide proportionally. This uses one extra independent uniform per position and only neighboring contact tests. Appendix~\ref{app:joint-contact-rounding} incorporates bundles and marks.

\subsubsection*{$3.$ What this supplies}
Assign at most one segment per reserved group, costing $O(rW)$ in neighboring increments. With $\Omega(H)$ groups of sufficient order this fits by taking $T_l/H$ small, independently of final matching accuracy.

\subsection{Group counts and connections}\label{app:long-region-absorption}
\subsubsection*{$2.$ Short interiors and rounding}
Split each remaining interior shorter than $2KD$ by
Appendix~\ref{app:automatic-midpoint-ports}, local Section 1.
A maximal positive pair costs more than $W/32$ vertices, and the
last remainder needs at most 50 packets. With the prescribed
singleton endpoints this fits $2000Km$ short positions, including
the extra singletons between groups. Section~\ref{compensate} gives
the counts and their parity simultaneously.
\subsubsection*{$4.$ Connections before the demands}
For any finite vertex set use the graph of $24$ permutations with at least $s$ edges leaving each set of size $s$ at most half the order. Such permutations exist by the union bound over subsets and their exceptional images, since the failure probability is at most the sum of $(24$ $\mathrm{exp}(2)(s/v){^{22}}){^{s}}$ for $v$ vertices. Retain the $48$ incidences per vertex with multiplicity. On such a graph any integral balances summing to zero and bounded by $b$ in absolute value can be carried with capacity $b.$ Indeed use the cut of the smaller side and integral flow. Loops can be ignored in routing.
For the union bound expose the images of a fixed $s$-set under
independent uniform permutations. If fewer than $s$ leave, specify
$s$ exceptional domain incidences in at most $(24e)^s$ ways.
All $23s$ others map inside with probability at most $(s/v)^{23s}$
by sampling without replacement. Multiply by $(ev/s)^s$ choices
of set. The resulting sum is below one even when doubled.
A loop uses its two incidences but needs no transport.

\section{Randomized rounding and exact completion}
\subsection{Sparse objectives and both signs}\label{app:sparse-objective-rounding}
For a fixed fractional matching with $O(n)$ vertices, bounded edge size and maximum pair weight $o(1)$ we use Lemma~\ref{roundboth}. Its deterministic case sets every availability probability to one. For independent availability use one independent block per vertex with probability bounded below and fractional load no greater than that probability. In either case polynomially many nonnegative scores with bound $B\le n^{1-a}$ for fixed $a>0$ and weighted totals $O(n)$ have simultaneous absolute errors at most $\varepsilon n$ for any fixed $\varepsilon>0$. In particular use score one on a perfect fractional matching to miss at most $r\varepsilon n$ vertices for uniform edge size $r$.

The proof there trims using the incident \emph{score} mass at each vertex and controls both the selected and surviving totals. Applying it after the dependent assignments in Section~\ref{round} requires first freezing the realized instance. The earlier trimming at that stage is justified for bounded scores only. We do not multiply its $o(n)$ loss by a growing $B$.

\subsection{Rounding hub contacts with marks and dependent numerical colors}\label{app:joint-contact-rounding}
\paragraph{Local Sections 1--3.}
Apply Lemma~\ref{joint} and its slot-pair argument in Section~\ref{round}.
Indeed each internal edge has a unique two-coordinate support.
A mobile vertex has at most one fixed neighbor, so a proportional
pair occurs only at that contact. Bundle the label and length for
the finite list there and retain separate slots for diffuse contacts.
The aggregate overlap loss suffices since the scores are integrated.
\subsubsection*{$4.$ A local color construction for the bundles}
For a label in folded order, \emph{free} means unused by earlier trials, \emph{clear} means also not next to an earlier short. Use bounded participation throughout, allowing constants depending on the fixed hub list. Two rounds employ the same rule. For each candidate of target probability $t$ toss an independent coin of bias $4t$. Retain a success only if its earlier tests pass and no conflicting coin succeeds. If the test probability is at least $.39$ and the conflicting target sum at most $.006$, retention has probability at least $4t(.39)(1-.024)>t$. Thin independently to exactly $t$.

\textbf{Shorts.} A candidate specifies an interior label $z$, type and possibly a length. Require its folded triple clear and the length free, with the extra flag exclusions of A.1. The preliminary probability is at least $.4$ by Section~\ref{round}. Total targets $X_z,Y_d$ per label and length are at most $.001$ each. Conflicts occur within distance two or at the same length, so the bound follows from five labels and one length. Each retained short forces receivers on both flanks.

\textbf{Marks.} A potential pair spans three consecutive folded positions. Require all three clear (probability at least $.4$) and none a retained short or forced receiver (loss at most $.009$). Use equal targets within each cell with total at most $.001$ per triple position. Conflicting triples intersect, so their target sum is at most $.003$. The resulting eligible triples are disjoint, including across cells. Count both ends in the reservation probability $M_z$ even when unused by the injection. The intervening position stays ordinary because the earlier tests exclude fixed shorts, boundary contacts and flags, the short round has finished, and subsequent shorts require flags.

\textbf{Allocation.} Write $A_z,B_z$ for free and clear probabilities before these rounds. The forced receiver probability $C_z=X_{z-1}+X_{z+1}$ also includes the two adjacent flag probabilities when flags are used (Section~\ref{interfaces}). With total receiver demand $R_z\ge C_z$, ordinary demand $O_z$ and special demand $S_z$, require
\[
 X_z+M_z+R_z+O_z\le\min(B_z,A_z-S_z).
\]
Short, mark and forced events are disjoint and clear. On remaining clear positions allocate $R_z-C_z$ and $O_z$ by categorical thinning, then $S_z$ on remaining free positions. Likewise divide unused length probability after subtracting $Y_d$. At jumps enforce the actual $C_z$ before adding slack. A neighboring short of probability $t$ implies the receiver event, so has conditional probability $t/R_z$ there. For other row requests overlapping this test use the integrated pair-loss estimate of Section~\ref{interfaces}.

\subsection{Completing paths between prescribed pairs of endpoints}\label{app:bare-path-completion}
A hole has seven edges and both endpoints already placed. Even when there are few distinct leaf parents, we can finish these holes with the pairing chosen after the pools are drawn. Appendix~\ref{app:stationary-chain} supplies the required marginals.
\subsubsection*{$1.$ Statement}
Use the integer interval $I=[0,\allowbreak n-1],\allowbreak $ its central subinterval $C=[.45n,\allowbreak .55n]\cap I$ and the length interval $J=[1,\allowbreak \mathrm{floor}(.8n)].$ A translation of both label sets has no effect. Fix $0<q<10{^{-4}}$ and write $r=qn,\allowbreak $ a real parameter.

Let $X_1,\ldots,X_6$ be uniform on the set $\Omega$ of tuples in $I^6$ with successive distances at most $.8n$ (allow repetitions). Attach independent uniform $X_0,X_7\in C$. Independently at each label $x$ choose endpoint, interior or neither with the first two probabilities below. Independently include each length $j\in J$ with the third:
\[
 u(x)=2r\,\mathbf1_C(x)/|C|,\quad p(x)=r\sum_{i=1}^6\Pr(X_i=x),\quad
 d(j)=r\sum_{i=0}^6\Pr(|X_i-X_{i+1}|=j).
\]
Call the pools $E,P,D$, respectively. These probabilities are feasible and bounded below on the stated supports by a positive constant depending on $q.$ Indeed $|\Omega |\ge (.6n-2){^{6}}$ by using $[.2n,\allowbreak .8n]$ in every position. Each single-label or single-distance condition has at most $2n{^{5}}$ choices at fixed endpoints, so all upper bounds fit. For the lower bounds, prescribe one interior label and take the others near the middle, or prescribe the third distance between interior labels, varying the smaller label in $[.02n,\allowbreak .12n]$ and taking all other free labels near the middle.

\textbf{Completion theorem.} For some $\rho(q)>0$ the following holds with high probability after \emph{any} edits of at most $\rho n$ objects per pool within its support keeping $E,P$ disjoint. Pair $E$ arbitrarily into a set $A$. If
\[
 |P|=6|A|,\qquad |D|=7|A|,\qquad\sum_{j\in D}j\equiv\sum_{a\in E}a\pmod2,\tag{1}
\]
seven-edge paths joining these pairs can use every interior label and length exactly once. The pairs can be prescribed by an adversary after seeing and editing the pools.

A row is one pair, six interior labels in a specified order and their seven successive edge lengths including the two ends. Fix either orientation of each pair. The row uses distinct labels and distinct positive lengths. We regard labels and lengths as different objects even at equal numerical values. A tiling means a partition into rows. Degrees of freedom below are counted with respect to $n.$ All constants may depend on $q.$ We prove the estimates with a fixed sufficiently small edit allowance and use a smaller one in $(1).$

\subsubsection*{$2.$ A positive fractional starting point for arbitrary pairing}
For a legal row with interior labels $x_i$ and lengths $j_i$ use the original probabilities even after edits:
\[
 w=\left(|\Omega|\prod_{i=1}^6p(x_i)\prod_{i=0}^6d(j_i)\right)^{-1}
 =\Theta_q(n^{-6}).\tag{2}
\]
Fix distinct endpoints in $C$. Sum over the six coordinates, or pin one label or one signed increment at a specified position and sum over five. Temporarily omit indicators and divisors of all forced tests, including the pin. An end pin forces its adjacent test (first label or end length). In $b=5,6$ free dimensions the expectation on collision-free tuples equals their count divided by $|\Omega|$. Each free test is a nonconstant affine form up to sign, so one trial changes this by $O(n^{b-7})$. Bounded differences gives simultaneous errors $o(n^{b-6})$ over polynomially many choices. Any $\varepsilon n$ edits per pool add $O(\varepsilon n^{b-6})$. This uniformity permits the subsequent choice of pairs.

For clarity, the collision exclusions remove $O(n{^{5}})$ tuples when unpinned and $O(n{^{4}})$ for a pin, with the following exceptions. Consecutive signed differences with the endpoints fixed have just one linear dependence, their total. Thus a signed edge pin gives no identity between two other lengths or between the pin and another length. A label pin splits the path into two paths with fixed endpoints. Two lengths could agree identically on a part of length two only if its end labels coincide, impossible for an actual label pin disjoint from $E.$ On a part of length one the length is a forced test. Label coincidences at an edge pin can only be forced at the end edge, either zero distance or the forced label equal to the far endpoint. We exclude zero from $J.$ For arbitrary pairing the latter exception can occur for \textbf{many pairs} with $|a-b|=j.$ However the forced label would be an endpoint, unavailable in $P,\allowbreak $ so all their contributions in the formula with the restored $P$ indicator vanish automatically. This is why the endpoint labels must stay outside $P.$

The unpinned load is therefore $1+O(\varepsilon)+o(1)$. For a numerical pin away from the ends, the uncolored counts do not depend on either endpoint because distances from $C$ are automatically below the cutoff for large $n$. Summing over $|A|=r+O(\varepsilon n)+o(n)$ pairs and dividing by the pin probability recovers its defining marginal contribution to that accuracy.

\paragraph{One kernel for both ends.}
Let $m_x=\Pr(X_1=x)=\Pr(X_6=x)$ by reversal. Before the pin divisor, the two end contributions are sums over $a\in C,x\in I$, $j=|a-x|>0$, with common factor $\mathbf1_E(a)m_x$. For a fixed label $x$ multiply by $\mathbf1_D(j)/d(j)$ and sum over $a$. For a fixed length $j$ multiply by $\mathbf1_P(x)/p(x)$ and sum over $a,x$ at that distance. Each endpoint occurs once, so its partner has disappeared. Before edits both expectations replace $\mathbf1_E$ by $u$ and the other multiplier by one, since $x\ne a$. This gives exactly the two end terms in the marginal up to $O(1/n)$ from omitted zero distances for a label pin. One trial changes boundedly many terms of size $O(1/n)$ (at most two neighbors per fixed distance). Hence both sums have simultaneous errors $o(1)+O(\varepsilon)$ after edits. Restoring the bounded pin divisor gives total load $1+O(\varepsilon)+o(1)$.

These estimates prove the load assertion. The same count gives $O(1/n)$ total weight on any pair of distinct objects. With one pair object specified this follows from a single pin. For two numerical objects the only dependent pins are a first or last interior label together with its adjacent end length. Their values determine the relevant endpoint up to two choices, hence at most two pairs. All other pin combinations cost two dimensions per endpoint pair. Equivalently, two distinct legal objects occur together in $O(n{^{5}})$ rows, and one in $O(n{^{6}})$ rows.

For later use the number of legal rows through each object is $\Omega {_{q}}(n{^{6}}).$ There are $\Omega {_{q}}(n{^{6}})$ rows for each endpoint pair with any feasible prescribed number of odd lengths. To see the second assertion, choose the parities of the six interior labels to realize a prescribed sequence of parity changes ending on the correct side. Use the middle interval $[.3n,\allowbreak .7n]$ and the same unpinned estimate with parity restrictions. For a fixed number of odd lengths any such sequence suffices.

\subsubsection*{$3.$ Switches inside paths}
We use five classes, endpoint pairs by parity of the sum, all interior labels as one class, and lengths by parity. A switch between different objects $s,\allowbreak t$ of one class consists of internal objects $K$ disjoint from them such that $K$ with $s$ and $K$ with $t$ both tile. The constructions can avoid any sufficiently small constant fraction of forbidden objects. They also work if terminals are stipulated objects set aside from the available lists. All label terminals are distinct from A endpoints.

The following elementary list convention is used throughout. For a fixed number of free integer coordinates in intervals of length proportional to $n,\allowbreak $ suppose $\sim n{^{b}}$ up to constant factors of the choices meet the indicated strict inequalities and required parities. Every requested free numerical object below is a nonconstant affine form, possibly with an absolute value or division by two on a parity progression. A prescribed value then costs $O(n{^{b-1}})$ choices. Equality to a forbidden terminal or between distinct forms up to sign has the same cost whenever the equation is nonidentical. On excluding these coincidences, independent sampling leaves $\Omega {_{q}}(n{^{b}})$ choices simultaneously in all the bounded lists of parameters by bounded differences and the point bound. Arbitrary edits and additional forbidden objects cost $O{_{q}}(\varepsilon $ $n{^{b}})$ if at most $\varepsilon n$ are changed. This argument is also used conditional on \textbf{fixed values} of certain labels or lengths, meaning the corresponding forced tests are omitted and the assertion is proved simultaneously for every such prescription. No independence with a pairing is needed. When choosing an arbitrary free endpoint pair, apply the assertion for every $a,\allowbreak b$ first and then count the available pairs.

\textbf{Interior labels.} For $s,\allowbreak t$ choose $u$ in $P\cap C,\allowbreak $ distinct from both. For the half from $s$ to $u$ use two neighbors $z,\allowbreak w$ in $P$ with $w=s+u-z,\allowbreak $ $(s+u)/2+.04n$ $<$ $z$ $<$ $(s+u)/2+.09n.$ Then $z,\allowbreak s,\allowbreak w$ can be replaced by $z,\allowbreak u,\allowbreak w,\allowbreak $ interchanging the two lengths. Both neighbors lie in I and the lengths lie in $J$ after excluding coincidences. Require $|s-z|$ and $|s-w|$ in $D.$ Use an independent z' and $w{}^{\prime}=t+u-z{}^{\prime}$ for the other half. The list in $u,\allowbreak z,\allowbreak z{}^{\prime}$ has $\Omega {_{q}}(n{^{3}})$ choices. Indeed the free label forms are $u,\allowbreak z,\allowbreak s+u-z,\allowbreak z{}^{\prime},\allowbreak t+u-z{}^{\prime},\allowbreak $ and the four length forms up to sign are $z-s,\allowbreak z-u,\allowbreak z{}^{\prime}-t,\allowbreak z{}^{\prime}-u.$ They have no unintended identical tests. A terminal equal to $u$ and all other coincidences are excluded. This also handles opposite extremes of $I.$

Complete each half on a fresh endpoint pair with $z,\allowbreak s,\allowbreak w$ or its alternative in positions $2,\allowbreak 3,\allowbreak 4$ of the six interior slots. Fill the three remaining positions in $[.3n,\allowbreak .7n]$ on each half, so all new distances are allowed in size. Each half has $\Omega {_{q}}(n{^{4}})$ such completions including the pair choice, even after avoiding the other half. When the neighbors of one free slot are both fixed, their distinct labels ensure that equality of its two distances excludes only one value. Use $s$ in the first half and $u$ in the other, or $u$ in the first and $t$ in the other. The pivot $u$ is internal to the resulting switch. Its two possible tilings differ by exactly $s$ versus $t.$

\textbf{Lengths.} For $s,\allowbreak t$ of the same parity choose a pivot $v$ of that parity in $[.2n,\allowbreak .4n]$ in $D.$ For a half from $s$ to $v$ take

{\par\smallskip\noindent\leftskip=1em plus 1fil\rightskip=1em plus 1fil\parfillskip=0pt\small $p$ $\mathrm{in}$ $[.02n,\allowbreak .12n],\allowbreak $ $z=p+s,\allowbreak $ $z{}^{\prime}=p+v,\allowbreak $ $w=p+(s+v)/2.$\par\smallskip}
Use $p,\allowbreak z,\allowbreak w$ or $p,\allowbreak z{}^{\prime},\allowbreak w$ in positions $2,\allowbreak 3,\allowbreak 4.$ The changed distance is $s$ versus $v.$ The distance to $w$ stays $|s-v|/2.$ All four labels must be in $P$ and the latter length must be in $D.$ Use the same rule with $t$ and $v$ for the other half. There are $\Omega {_{q}}(n)$ choices of $v$ meeting its own test and both half-distance tests, by excluding $v=s,\allowbreak t,\allowbreak $ $v=(s+t)/2$ and the bounded number of other equalities among $v,\allowbreak s,\allowbreak t,\allowbreak |s-v|/2,\allowbreak |t-v|/2.$ These three free tests have bounded multiplicities. At fixed such $v$ use the list rule with $p$ for each half. The labels are distinct, since $s,\allowbreak v$ are distinct and positive. The largest label is at most $.92n.$ Each half has $\Omega {_{q}}(n{^{5}})$ completions, counting $p,\allowbreak $ the pair and three additional labels as before. For a half, use the interior-label switch for the unused one of $z,\allowbreak z{}^{\prime},\allowbreak $ so that both tilings now use both labels. Combine the two halves through $v$ just as above. All internal objects can be fresh, choosing the two base rows before allocating their label switches.

\textbf{Endpoint pairs.} For two pairs $a,\allowbreak b$ and $c,\allowbreak d$ of equal sum parity take the same six interior labels in $[.3n,\allowbreak .7n].$ Require the four end lengths for both pairs, and the five common interior lengths. They can all be made distinct, with $\Omega {_{q}}(n{^{6}})$ choices after the tests. The first and last labels can have parities chosen so the two end-length parity multisets are the same. In fact if both endpoint parities flip, take different parities for the original two end lengths. If neither flips there is no restriction. Use two fresh length switches to absorb the two lengths in the unused version, pairing equal parities. This gives the required switch.

\subsubsection*{$4.$ Diffuse correction of the row weights}
An integral switch alone would not ensure that fractional adjustments are small on \textbf{each} row. We supply the counts. Suppose an error vector on the objects has norm at most $\delta $ in the maximum norm, and its three part totals have ratio $1,\allowbreak 6,\allowbreak 7,\allowbreak $ allowing zero or negative totals. Suppose for now both pair parity classes have size at least $\kappa n,\allowbreak $ for fixed $\kappa >0.$ The case with just one nonempty class of size at least $\kappa n$ is included by using only that class.

Correct the class totals using uniform laws on types indexed by (pair parity, number of odd lengths). For row count $l$, odd pairs $a$ and odd lengths $d$, put $v=(d-a)/2$. The coefficients on $(0,0),(0,2),(1,1)$ are
\[
 (l-a-v,\ v,\ a).
\]
With just pair parity $i$, use $(l-v,v)$ on $(i,i),(i,i+2)$ since $a=il$. These formulas work over the reals for load errors and over the integers for inventories satisfying (1). Each coefficient is $O(n\delta)$ here. Each type has $\Omega_{q,\kappa}(n^7)$ rows by local Section 2, so the change per row is $O_{q,\kappa}(\delta/n^6)$ and at any object $O_{q,\kappa}(\delta)$. The remaining errors sum to zero within every class. In the rest of the correction, constants in a norm or row bound are allowed to increase by a fixed factor at each of the following three operations.

$1.$ For each endpoint-pair class send its residual at each object uniformly to all objects of that class by signed differences of rows. For pairs $a,\allowbreak b$ and $c,\allowbreak d$ use the same six interiors with the parity choice of \S{}3. Average over $\Omega {_{q}}(n{^{6}})$ choices. A fixed row indicates one pair, leaving $O(n)$ choices for the other, paid by the class divisor. The resulting row bound is $O(\delta /n{^{6}}).$ No $P$ error is created and each $D$ class total is preserved. The $D$ norm stays $O(\delta )$ by the one-object count of \S{}2.

$2.$ Within each length class likewise send each residual uniformly to that class. For each ordered $s,\allowbreak t$ average the two length differences through $v$ in \S{}3 \textbf{before} installing the label switches. Choose $v$ uniformly from its $\Omega {_{q}}(n)$ choices and complete the two halves separately and uniformly on their $\Omega {_{q}}(n{^{5}})$ lists. In a particular row the three labels in slots $2,\allowbreak 3,\allowbreak 4$ determine the two lengths being exchanged in that half. Indeed if they are $p,\allowbreak z,\allowbreak w$ then the other label is $2w-z.$ Thus they also determine the pivot up to a bounded choice of which half and which state. The remaining terminal has $O(n)$ possibilities, paid by the class divisor. This again costs $O(\delta /n{^{6}})$ per row. Only a within-P error remains, of norm $O(\delta ).$

$3.$ For the $P$ class use the two interior-label differences through $u$ in \S{}3. For fixed terminals, averaging the uniform triple $u,\allowbreak z,\allowbreak z{}^{\prime}$ over the legal list gives point masses $O(1/n{^{2}})$ on each (pivot, first neighbor) of a half, since only $O(n)$ choices of the other neighbor parameter are possible. Given these data the row has $\Omega {_{q}}(n{^{4}})$ completions. A specified row determines the changed slot and its alternative as the sum of its neighbors minus that slot, hence determines its pivot and one terminal up to bounded multiplicity. The other terminal is again paid by the class divisor. This gives the same row bound and no change to other parts.

The directions of all differences are chosen so the net change at an object with residual $h$ is $h$ minus its class average, which is $h.$ Terms with identical source and destination are zero. This proves the claimed correction. Take the edit bound small enough depending on $q,\allowbreak \kappa ,\allowbreak $ and apply to one minus the loads in \S{}2. The signed changes fit under the positive floor in $(2),\allowbreak $ and we get an exact fractional matching with pair weights $O(1/n).$

For the choice of constants when a pair class is rare, first fix a sufficient error allowance for the case of one class of size $\ge qn/2.$ Choose $\kappa >0$ so small that fewer than $\kappa n$ pairs can be disposed of greedily together with their rows within a quarter of that allowance. This uses the uniform through-pair counts of \S{}2. Then take the original edit tolerance small enough for both this procedure and the case where both classes have size at least $\kappa n.$ Removing a whole legal row preserves $(1).$ All remaining classes now have linear supply with a fixed lower bound, and the fractional conclusion tolerates a further sufficiently small linear deletion, provided it respects the three part counts. We never re-pair the remaining endpoints.

\subsubsection*{$5.$ Integral absorption}
\paragraph{A common reserve graph.}\label{reservegraph}
We use the idea of a robust bipartite graph due to Montgomery
\cite{mont}, following its use for graceful completion in
\cite[Section 7]{dumas}. We include the required expansion bound.
For disjoint right classes $R,Q$, $|R|\ge2|Q|$, with deletion budget $b\le |Q|/2$, put $t=|R|+|Q|-b$. For large $t$ a graph with $t$ left vertices, maximum degree 120 and at most $100t$ edges admits a perfect matching after any $b$ deletions in $Q$. Sample from the left into $R$ and from the entire right into the left. In each direction use 40 independent uniform injections into two copies of the target, projecting back. The source fits, and each round contributes at most two incoming edges per vertex. For $i$ fixed sources containment in $i$ specified targets among $v$ has probability at most $(i/v)^i$ by sampling without replacement. Thus the probability that some set of size $2\le i\le\lceil t/2\rceil$ fails to expand to at least its size in its sampling direction is at most
\[
 2\sum_{i=2}^{\lceil t/2\rceil}
 \left[(2et/i)^2(3i/(2t))^{40}\right]^i=o(1).
\]
Split at $\sqrt t$: below it the bracket tends uniformly to zero, above it the bracket is below $1/2$ for large $t$. Singletons always expand. After deletion a deficient left set of size $s>\lceil t/2\rceil$ would leave at least $t-s+1$ right vertices with neighbors confined to $t-s$ left vertices, also impossible. Hall's theorem finishes the proof. The ceiling matters for odd $t$.

Use only the nonempty classes after the preliminary disposal in \S{}4. In each class mark disjoint sets $Q,\allowbreak R$ by independently giving its objects these statuses with probabilities $\alpha ,\allowbreak 3\alpha .$ For $\alpha $ sufficiently small the total marked size is within the switch and edit tolerances below, with high probability. Every object has $\Omega (n)$ pairwise disjoint lists of companions making a row, by the through-object and pair bounds in \S{}2 and greedy packing. Every type in \S{}4 also has $\Omega (n)$ disjoint rows. Fix such lists before marking. By concentration we can keep linearly many choices wholly in $Q$ for each test, with only the object being completed allowed outside $Q.$ Also $|R|\ge 2|Q|$ in every class. Set a budget vector $B$ of $L$ copies of every type in \S{}4, with $L$ a sufficiently small positive fraction of $n$ rounded down. Take all surviving lists larger than $1000L$ and every class $Q$ larger than twice its budget.

Use the bipartite graph separately per class with that budget. At each left vertex take thirteen new objects completing its class to a row \textbf{by classes}. Each class occurs in a listed type. At each edge take a fresh legal private row in this type, and switch each of its fourteen objects to the corresponding one among the thirteen left objects and the right vertex. The internal objects of all switches are fresh. This is possible by \S{}3 since the number of used objects is bounded by an absolute constant times $\alpha n,\allowbreak $ using the graph edge count and the fixed switch sizes. The union of the private row and the internal switch sets tiles alone by using the private objects in their switches. It also tiles with the fourteen outside objects by using those in the switches and taking the private row separately. The same argument works for any fixed row size: give each left vertex one fewer companions than the row size and use one switch per slot. Each edge gadget then has precisely the two tilings needed by the robust matching.

Thus the whole reserve tiles after any deletion in $Q$ of class vector $B.$ It has the part counts and parity in $(1),\allowbreak $ since $B$ itself has them. Its removal uses at most the further edit allowance of \S{}4, taking $\alpha $ small enough, and it keeps a fixed fraction of every class. Apply the perfect fractional matching to its complement and then Appendix~\ref{app:sparse-objective-rounding} with deterministic availability and objective one. We can leave fewer than any fixed small positive fraction of $n$ uncovered. The uncovered objects obey $(1).$ Complete each of them disjointly with objects in $Q$ using the lists above. The class vector B' used from $Q$ has the correct part ratio and even sum of odd endpoint-pair count and odd-length count, by subtraction.

Apply the same coefficient formulas of local Section 4 to $B'$. Each integer coefficient has absolute value below $L/2$ for sufficiently small unmatched tolerance. Supplement with disjoint $Q$ rows to raise all coefficients to $L$. This deletes precisely $B$, so the reserve tiles.
\subsubsection*{$6.$ What the completion requires}
Each path contributes its endpoint sum modulo two. Section~\ref{interfaces} derives (1) from the full quotient parity. Translating to the completion interval leaves this sum unchanged modulo two. The theorem needs the central endpoint set and controlled edits of all pools in addition to the counts.

\section{Packet transfer and the terminal paths}
\subsection{Automatic midpoint attachments with simultaneous size transfers}\label{app:automatic-midpoint-ports}
We use one construction for both degree regimes. The isolation of
short positions means a return never needs to pass through an
intermediate short packet. The state is always two modulo four,
so the two explicit even-state lists in local Section 4 suffice.
All references to even and odd orders use the endpoint construction
of Appendix~\ref{app:alpha-tail-merge}.

\subsubsection*{$1.$ Lifting criterion}
Work on the inner quotient of Lemma~\ref{join}. Locally $Q$ counts its ranks, $g$ starts at zero and $n=QD+2e$. Use inner coordinates after subtracting $\ell$ and local ranks after subtracting $N$. The ordinary port formula below then agrees with $P(g)$ of Section~\ref{app:cut-tip-splice} before the shift. The missing lengths then follow from the graceful \emph{full} quotient. Depth is $\min(2g,2Q-1-2g)$. Use $8\mid W$, $W\ge20000$, $D=2W+1$, $R=W/2$, $18\le e\le W/1000$, $e\equiv2\bmod4$.

Short packets are isolated in depth, away from both ends. They are singletons of arbitrary degree or paths of order $2w+1$, $12\le w\le W/64$, $w\equiv4\bmod8$. Positive widths occur in equal pairs joined end to end in tree order, with outside links only at the two outer ends. Their depths need not be near each other. A short chain interior needs $O(1+\mathrm{length}/W)$ packets: take maximal pairs, one smaller pair if possible, then singletons (pair costs start at 50 and increase by 32).

Ordinary groups are paths of at least two packets joined end to end, with external links at the outer ends. Section 2 gives base order $D$ per ordinary packet, plus $2e$ at depth zero and $W-w\pm4$ per neighboring positive short, or $W$ per neighboring singleton. Write $S_i^0$ for the group sum. Locally put
\[
 H_i=(S_i-S_i^0)/2,\qquad M=4(e+12)+8,\qquad K=\lfloor W/100\rfloor .
\]
On ordinary consecutive depths orient each boundary from later group to earlier. Section~\ref{interfaces} supplies two edge-disjoint spanning trees and an integral flow of net inflows $H_i$ and magnitudes at most $K-8M$ (use the larger $M_0$ of A.3 throughout for a shift).

To force all magnitudes into $[M,K]$, select edges outside the first tree below $3M$ in magnitude. Complete to even degrees along that tree from leaves inward, then add $6M$ around oriented Euler circuits. Outside that tree every magnitude is now at least $3M$. Select its edges still below $M$, complete along the second tree and add $2M$ similarly. The second operation costs at most $2M$ on the already safe edges, and total cost is at most $8M$. This also works for loops. The remaining sections realize this flow without changing any group attachment.

\subsubsection*{$2.$ Balancing all the ports}
A port is an endpoint label used for a link. Use \textbf{increasing} coordinates relative to the midpoint, so at $v$ a coordinate $p$ denotes the actual label $Dg(v)+e+R+p.$ Give every group and each short pair external coordinates $0,\allowbreak 0.$ A singleton has just $0.$ For a group of $k$ packets, use successive internal link coordinates

{\par\smallskip\noindent\leftskip=1em plus 1fil\rightskip=1em plus 1fil\parfillskip=0pt\small $h,\allowbreak -h,\allowbreak h,\allowbreak -h,\allowbreak \ldots ,\allowbreak $ $(-1){^{k-2}}h,\allowbreak $ $h=4$ $\mathrm{or}$ $-4.$\par\smallskip}
For a short pair use $h$ on its one internal link. Choose one sign independently per group or pair initially. Thus each ordinary or positive short packet has distinct endpoints $p,\allowbreak p{}^{\prime}$ and $|p|,\allowbreak |p{}^{\prime}|\le 4.$ Every ordinary inner link joins equal coordinates, so has exactly $D$ times its old length. At depth $j$ call $(-1){^{j}}(p+p{}^{\prime})$ the change. Every group or pair gives exactly two nonzero changes with a prescribed relation between their signs. No other change occurs.

We can make every partial sum of the changes lie in $[-4,\allowbreak 12].$ Divide them by four and pair consecutive nonzero occurrences in depth order. Ask that each new pair cancel. Together with the prescribed relations this gives disjoint alternating cycles, allowing parallel edges. In a consistent cycle impose everything. In each inconsistent one omit one cancellation, satisfying the other conditions. Each such cycle has just one omitted pair, giving $+2$ or $-2$ at will by a common flip. In increasing order of the omitted pairs choose $+2,\allowbreak -2$ alternately starting positive. Complete pair sums are now $0$ or $2$ cumulatively, proving the bound including intermediate positions.

Start at state $s{_{0}}=e.$ At each position $j$ let $s{_{j+1}}$ $=$ $s{_{j}}$ $+$ $(-1){^{j}}$ $(p+p{}^{\prime}).$ Thus every state is $2$ modulo $4$ and lies in $[e-4,\allowbreak e+12].$ In particular every state is at least $14.$ For a short position with incoming and outgoing states $s,\allowbreak t$ put $l=(W-w+t-s)/2,\allowbreak $ $r=W-w-l.$ Use increments $2l$ to the packet on its left and $2r$ to the one on its right. This explains the choice of signs for the size test.

\subsubsection*{$3.$ Folded inventory}
Take the alternating band grid with its outermost widths increased by $e.$ Fold from the two ends of the interval of $n$ labels, and count local indices towards the center. At each depth the majority band $V$ has $W+1$ positions and the minority band $U$ has $W,\allowbreak $ increasing both widths by $e$ at zero. The bands exchange roles at every depth. A cross edge has length $n-1$ minus its global folded sum. Use sums $0,\allowbreak \ldots ,\allowbreak 2W-1$ locally, with $2e$ additional sums at zero. Here the local origin for global sums is $jD+2e$ at depth $j>0.$ This leaves precisely $D,\allowbreak 2D,\allowbreak \ldots ,\allowbreak (Q-1)D$ as differences for links. Only a final path at the center uses lengths directly instead of cross sums.

Ordinary endpoint indices in $V$ are $R+(-1){^{j}}$ $p$ and $R+(-1){^{j}}$ p', adding $e$ to both at zero. Thus their sum is $W+t-s$ except at zero where it is $(W+e)+t.$ At zero this is exactly the rule for the enlarged width with \textbf{local incoming state zero}. At the final depth the outgoing state is retained and realized by \S{}6. All these pairs lie within $.44$ to $.56$ of the local width and are distinct.

The remainder of the proof gives the required starts on the two sides of each ordinary packet. They are joined by the four-block identity in Appendix~\ref{app:isolated}. We give the quantitative checks below. Each return into a neighbor consists of even many edges. It uses two shared end positions, each with a single incidence from each side. The two arms receiving it become a path, and the donor's retained path is disjoint from the return.

\subsubsection*{$4.$ Starts and isolated short packets}
A low start of width a in an ordinary packet uses the initial nominal $U$ indices $0,\allowbreak \ldots ,\allowbreak a-1$ and $V$ indices $0,\allowbreak \ldots ,\allowbreak a,\allowbreak $ with one extra position when there is a return. It supplies sums $0,\allowbreak \ldots ,\allowbreak 2a-1$ and, after reception or donation, has $V$ ends at $a-P,\allowbreak a-Q{}^{\prime}$ where

{\par\smallskip\noindent\leftskip=1em plus 1fil\rightskip=1em plus 1fil\parfillskip=0pt\small $P+Q{}^{\prime}=a+s,\allowbreak $ $0\le P,\allowbreak Q{}^{\prime}\le a,\allowbreak $ $P-Q{}^{\prime}$ $\mathrm{nonzero}$ $\mathrm{modulo}$ three. $(2)$\par\smallskip}
Use the reflected version at the right side, with $U{_{i}}$ sent to $U{_{W-1-i}},\allowbreak $ $V{_{i}}$ to $V{_{W-i}},\allowbreak $ using the local enlarged width if appropriate. In the following lists concatenate the specified blocks in the order given. At a local inactive end of state zero take $a=1$ and $V{_{0}},\allowbreak U{_{0}},\allowbreak V{_{1}}.$

For reception use the following $O$ start at $a=s+1.$ Here are the needed \textbf{even} state versions. In $O$ both lists start on the original $U.$ The first is $(0,\allowbreak 1).$ The second begins with

{\par\smallskip\noindent\leftskip=1em plus 1fil\rightskip=1em plus 1fil\parfillskip=0pt\small $s,\allowbreak s+1,\allowbreak s+1,\allowbreak s-1,\allowbreak s-3,\allowbreak s-2,\allowbreak s-1,\allowbreak s,\allowbreak s-2,\allowbreak $\par\smallskip}
continues with $(i,\allowbreak i-1,\allowbreak i+1,\allowbreak i)$ for $i=s-4,\allowbreak s-6,\allowbreak \ldots ,\allowbreak 2$ and finishes with $0.$ The $U,\allowbreak V$ sets are both $[0,\allowbreak s+1].$ The first path gives sum $1.$ The beginning of the second gives $2s-5$ through $2s+2,\allowbreak $ and each block including its incoming edge gives $2i-1$ through $2i+2.$ The final edge gives $2.$ Thus the original sums are $1,\allowbreak \ldots ,\allowbreak 2s+2.$ Subtract one from the $U$ indices as in the receiving rule. The receiving arms meet $U{_{-1}}$ and $U{_{s-1}},\allowbreak $ and the $V$ ends have offsets $s,\allowbreak s+1.$

For later use the $H$ start with $d=s+2,\allowbreak z=2$ consists of two lists starting on $U.$ The first begins $1-s,\allowbreak s,\allowbreak s+1,\allowbreak s+1,\allowbreak s+2,\allowbreak $ then $(i,\allowbreak i+1,\allowbreak i+1,\allowbreak i+2)$ for $i=s-2,\allowbreak s-4,\allowbreak \ldots ,\allowbreak 2,\allowbreak $ finishing with $0.$ The second is $(1,\allowbreak 1,\allowbreak 2).$ The vertex sets are $\{1-s\}\cup [1,\allowbreak d]$ on $U$ and $[0,\allowbreak d-1]$ on $V.$ The first part gives $1$ and $2s+1$ through $2s+3.$ Each block gives $2i+1$ through $2i+4,\allowbreak $ the last edge gives $4$ and the second path gives $2,\allowbreak 3.$ The free ends are $U{_{2}}$ and $V{_{0}}$ as required.

For each short packet use the local coordinates of Appendix~\ref{app:isolated}, namely majority on $[0,\allowbreak W],\allowbreak $ minority on $[1,\allowbreak W],\allowbreak $ with local sums $1,\allowbreak \ldots ,\allowbreak 2W.$ This is just an origin shift in the minority. We have $W-5w-4+s+t$ $\equiv $ $0$ (mod $8).$ Indeed at a singleton $t=s$ and otherwise $w\equiv 4$ modulo $8,\allowbreak $ $t-s=\pm 4.$ Take $a=(W-5w-4+s+t)/8$ and $b=a+w$ for that turn. Its return calculation in Appendix~\ref{app:isolated} is unchanged. For clarity, $a\ge .11W,\allowbreak $ $w\le a/4$ and both states are at most $.0016W.$ In each use of $H$ the targets are $b+1-s$ and either $2a-s$ or $\mathrm{ceil}(a/2)-s,\allowbreak $ substituting $t$ on the other side. They and their absolute difference exceed the new starting index $s+2$ (respectively $t+2).$ The growth rule applies. In the positive case the three supplementary growth steps have widths $w-1,\allowbreak $ $\mathrm{floor}(a/2)-2,\allowbreak $ a with entries $2,\allowbreak w,\allowbreak w+\mathrm{floor}(a/2)-2,\allowbreak $ so $12\le w\le a/4$ suffices.

The middle path on the majority interval $[l,\allowbreak l+w]$ now has ends $R$ and $R+t-s,\allowbreak $ in the order required by \S{}2. For positive $w$ their displacement from the local midpoint is two each, so the odd path order applies. A singleton has just $R.$ The two returns contain $2l$ and $2r$ edges and go to the two neighbors exactly as in the turn proof. Isolation lets every short packet use this construction. Its neighboring packets can simultaneously receive or donate on their other sides.

\subsubsection*{$5.$ Donating any required amount at an even state}
Here the state is $s=2m$ with $m$ odd, $s\ge 14.$ For any magnitude $f$ in $[M,\allowbreak K]$ we have $f\ge 4s+8.$ The required path from $V{_{-s}}$ to $V{_{0}}$ must have $2f$ edges. Put

{\par\smallskip\noindent\leftskip=1em plus 1fil\rightskip=1em plus 1fil\parfillskip=0pt\small $d=f+1,\allowbreak $ $p=f$ $\mathrm{mod}$ $2,\allowbreak $ $i=(f-2-2s-p)/2,\allowbreak $ $j=i+s+2.$\par\smallskip}
First fill $V$ on $\{-s\}\cup [0,\allowbreak d-1]$ and $U$ on $[0,\allowbreak d-1]$ with sums $0,\allowbreak \ldots ,\allowbreak 2d-2.$ We construct the return and one spare edge. Take $V{_{-s}}$ $U{_{s+1}},\allowbreak $ $V{_{0}}$ $U{_{0}}$ $V{_{d-1}}.$ Their sums are $1,\allowbreak 0,\allowbreak d-1.$ On the equal bands $[1,\allowbreak i]$ take the even path from $U{_{s+1}}$ to $V{_{i-s}}$ using $2,\allowbreak \ldots ,\allowbreak 2i.$ This fits since $i\ge s+1.$ On the equal bands $[j,\allowbreak d-1]$ take the increasing alternating path from $U{_{j}}$ to $V{_{d-1}},\allowbreak $ using $2j,\allowbreak \ldots ,\allowbreak 2d-2.$

For the intervening part subtract $i+1$ from both coordinates. Its required sums are $-1$ through $2s+1$ except $2s+p,\allowbreak $ corresponding to the already used $d-1.$ Join $V{_{-s-1}}$ to $U{_{s+1}},\allowbreak $ and keep the spare edge $U{_{m+p}}$ $V{_{m}}.$ The following lists begin on $V.$ Let $Z$ denote the list $0,\allowbreak 0,\allowbreak 1,\allowbreak 1,\allowbreak \ldots ,\allowbreak m-1,\allowbreak m-1.$

\noindent\hangindent=1.3em\makebox[1.3em][l]{\(\bullet\)}For $p=0$ begin with $(-s-1,\allowbreak s,\allowbreak s-1),\allowbreak $ then $Z.$ For $k=m+2,\allowbreak m+4,\allowbreak \ldots ,\allowbreak s-1$ append $(k,\allowbreak k-2+[k=m+2],\allowbreak k-1,\allowbreak k+1).$ Finish with $s+1.$

\noindent\hangindent=1.3em\makebox[1.3em][l]{\(\bullet\)}For $p=1$ begin with $(-s-1,\allowbreak s,\allowbreak s-2,\allowbreak s-1,\allowbreak s),\allowbreak $ then $Z$ and $m.$ For $k=m+2,\allowbreak m+4,\allowbreak \ldots ,\allowbreak s-3$ append $(k,\allowbreak k+1,\allowbreak k-1,\allowbreak k).$ Finish with $(s-1,\allowbreak s+1).$

The list on $V$ uses $\{-s-1\}\cup [0,\allowbreak s]$ except $m,\allowbreak $ and on $U$ uses $[0,\allowbreak s+1]$ except $m+p.$ This follows by separating the alternating entries in each displayed block. For $p=0$ the prefix through $Z$ gives $-1,\allowbreak 2s-1,\allowbreak s-1$ and $[0,\allowbreak s-2].$ The spare gives $s.$ Each four-entry block including its incoming edge gives $[2k-3,\allowbreak 2k],\allowbreak $ and the last edge gives $2s+1.$ For $p=1$ the prefix through $m$ gives $-1,\allowbreak $ $2s-2,\allowbreak 2s-3,\allowbreak 2s-1$ and $[0,\allowbreak s].$ The spare gives $s+1.$ Each four-entry block gives $[2k-2,\allowbreak 2k+1]$ and the last two edges give $2s-4,\allowbreak 2s.$ This checks both parities. The endpoints of this path translate back to $V{_{i-s}},\allowbreak U{_{j}},\allowbreak $ so the return is connected. All but the spare of the $2d-1$ edges belong to it.

Write $u=i+1+m+p,\allowbreak $ $v=i+1+m$ for the translated spare $U{_{u}}$ $V{_{v}}.$ Choose $h$ from $2d+1,\allowbreak 2d+2$ to make $h+1+u-v$ nonzero modulo three and put $a=d+h.$ Extend at $U{_{u}}$ by sum $2d-1$ into $V$ on $[d,\allowbreak a],\allowbreak $ $U$ on $[d,\allowbreak a-1].$ Use the odd path order with local entry $d-1-u,\allowbreak $ below $h/2.$ The new end is $V{_{h+1+u}}.$ The remaining sums are exactly $2d$ through $2a-1.$ Since $u+v=d-1-s,\allowbreak $ the retained $V$ ends $v,\allowbreak h+1+u$ satisfy $(2).$ The width is at most $3d+2.$

At a boundary where the preceding packet receives, the two shared indices in its minority are $W-s,\allowbreak W.$ In the next majority coordinates these are $-s,\allowbreak 0.$ Reflection gives the agreement in the opposite direction. Thus the direction is unconstrained.

\subsubsection*{$6.$ The final state and assembly}
At the last depth the two folded bands end next to each other. We need a high start of state $t$ without a further packet. Take $c=t/2,\allowbreak $ choose $b$ from $3c+1,\allowbreak 3c+2$ with $b-t$ not divisible by three, and set $L=b-c.$ Use the central $2b+1$ labels, indexed $0,\allowbreak \ldots ,\allowbreak 2b$ in increasing order from the majority end towards the minority end (reverse the physical order if needed). The majority $V{_{W-j}}$ has central index $b-j.$ On $[0,\allowbreak L-1]$ and $[2b-L+1,\allowbreak 2b]$ take the even order with first index $t<L$ on the low side. It ends on the high side at $2b-L+1+t$ and uses lengths $2c+2,\allowbreak \ldots ,\allowbreak 2b.$ Join to $L+t$ by length $2c+1.$ As $t=2c$ this is the high end of $[L,\allowbreak L+2c].$ Traverse this interval in alternating extremes order down to its midpoint $b$ using lengths $1,\allowbreak \ldots ,\allowbreak 2c.$

The resulting ends have central indices $t,\allowbreak b,\allowbreak $ giving high offsets $t,\allowbreak b$ with sum $b+t$ and difference nonzero modulo three. This is exactly the required high start. Its lengths correspond to the last $2b$ local sums. No assumption of alternation between the two bands is needed within this start.

Use the four-block rule cited in \S{}3 to join the two starts of every ordinary packet, including the final one. To verify the bounds let $w{_{0}}$ be the local width $(W$ or $W+e).$ The two start widths are at most $.031w{_{0}}$ by \S{}\S{}4--6. After subtracting the low width a the two desired indices $L{}^{\prime}<J{}^{\prime}$ are in $[.46w{_{0}},\allowbreak .51w{_{0}}],\allowbreak $ by their actual formulas in \S{}3. The four offsets are in $[0,\allowbreak .031w{_{0}}].$ With the notation of the cited rule choose the orders to make $J{}^{\prime}-P+Q{}^{\prime}+H$ divisible by three and take

{\par\smallskip\noindent\leftskip=1em plus 1fil\rightskip=1em plus 1fil\parfillskip=0pt\small $B=L{}^{\prime},\allowbreak $ $A=B-(J{}^{\prime}-P+Q{}^{\prime}+H)/3,\allowbreak $ $F{}^{\prime}=2B-A+P-H.$\par\smallskip}
Then $.26w{_{0}}<A<.37w{_{0}}$ and $.59w{_{0}}<F{}^{\prime}<.72w{_{0}}.$ In particular $A>P,\allowbreak $ $F{}^{\prime}>J{}^{\prime}$ and $w{_{0}}-a-b-1-F{}^{\prime}>2H.$ These are the required entry and exit tests. The bounds also allow a zero offset at the first start.

All arm joins are accounted for once. The ordinary orders have exactly the increments from \S{}2 and the signed transfers on $F,\allowbreak $ so the group totals are the prescribed $S{_{i}}.$ Every label belongs to one path, and the links of lengths $D,\allowbreak 2D,\allowbreak \ldots ,\allowbreak (Q-1)D$ finish the construction.

\subsection{Two identities for isolated packets}\label{app:isolated}
Use the notation of Appendix~\ref{app:automatic-midpoint-ports}.

\paragraph{Joining two starts.}
Let the packet width be $W$ (including the initial enlargement
if applicable). Remove starts of widths $a,b$ and subtract $a$
from both indices. Put $c=W-a-b$. The unused bands are $U[0,c-1]$
and $V[1,c-1]$, with sums $0,\ldots,2c-1$ still required.
The exposed pairs on $V$ are $-P,-Q'$ and $c+G,c+H$. The desired
ends $L<J$ obey
\[
 L+J=c+G+H-P-Q'.
\]
Indeed the low offsets add to $a+s$, the high offsets to $b+t$,
and the unshifted ends add to $W+t-s$. Each pair differs modulo
three. Swapping the two pairs independently gives all residues for
$J-P+Q'+H$. Make this divisible by three and set
\[
 B=L,\quad A=B-(J-P+Q'+H)/3,\quad F=2B-A+P-H.
\]
Use the bounds of local Section 6 there. For each of the first
three intervals $[i,j)$ cut by $0,A,B,F,c$, enter from $V_v$
by sum $2k$ and take an even order on $U[i,j-1],V[i+1,j]$.
Its entry and exit are $U_{2k-v}$ and $V_{i+j-2k+v}$.
The three substitutions are
\[
\begin{array}{c|c|c|c}
v &[i,j)&k&\text{exit index}\\\hline
-P &[0,A)&0&A-P\\
-Q' &[B,F)&A&J\\
c+G &[A,B)&F&L
\end{array}
\]
The displayed exits lie in their bands, which also verifies the
entries by reflection. Join $V_{A-P}$ to $V_{c+H}$ through the
remaining odd block $U[F,c-1],V[F+1,c-1]$. Its $U$ ends
$F+H,c-1-H$ are distinct and complementary since $c-1-F>2H$.
The two links supply $2B,2c-1$. The internal sums of each even
block run from $2i+1$ to $2j-1$, and the odd block supplies
$2F+1,\ldots,2c-2$. Thus the join uses exactly the missing
sums and connects the two starts into one path.

\paragraph{Turning at an isolated short packet.}
Use $U[0,W], V[1,W]$ here. The left arms reach $U_{-s},U_0$,
the right arms $U_W,U_{W+t}$. With $a,b$ from local Section 4 put
\[
 l=2a+2b+2-s,\qquad r=2a+2b+2-t.
\]
Then $l+r+w=W$. The left return uses $U_{-s},U[0,l-1]$ and
$V[1,l]$ with $l-a$ replaced by $l+b+1$, and has sums $1$ to
$2l$. Reflect the same construction at $(r,t)$ by $i\mapsto W-i$
on $U$ and $j\mapsto W+1-j$ on $V$. Its sums are $2l+2w+1$
to $2W$. The two exceptional $V$ indices exchange exactly since
$b=a+w$. This leaves $U[l,l+w],V[l+1,l+w]$ for the middle
odd order with sums $2l+1$ to $2l+2w$. Its ends have sum
$2l+w=W+t-s$. The singleton case needs no middle edges.

\paragraph{Growing the H start.}
If the next free indices are $A,B$, extend an end $U_x$ by the
edge to $V_{B+A-1-x}$, then the even order of width $h$ on
the new bands. This moves the end to $U_{x+h}$ and adds the
next $2h$ sums provided $0\le A-1-x<h$. The symmetric rule holds
at $V$. In the H start of local Section 4 grow $U_2,V_0$ to
$U_z,V_{d-s-z}$, smaller target first. The smaller target and
the separation both exceed $s+2$, so both tests hold. The widths
increase by $d-s-2$ in total. Reflecting the result by $i\mapsto d-i$
on $U$ and $j\mapsto d-1-j$ on $V$ gives sums $0,\ldots,2d-2$
and ends $U_{d-1+s},U_{d-1}$ on separate paths with other ends
$U_{d-z},V_{s+z-1}$. These are the reflected H paths used below.

\paragraph{The return path.}
Write $n$ for $l$ or $r,\allowbreak $ and $s$ for the corresponding state, so $n=2a+2b+2-s.$ The parameter bounds give $a\ge 235$ and $0\le w\le a/4.$ Reflect by $U{_{i}}\mapsto U{_{n-1-i}},\allowbreak $ $V{_{j}}\mapsto V{_{n-j}}.$ The equivalent target is a single path with

{\par\smallskip\noindent\leftskip=1em plus 1fil\rightskip=1em plus 1fil\parfillskip=0pt\small $U$ $\mathrm{on}$ $[0,\allowbreak n-1]$ $\mathrm{and}$ $\mathrm{at}$ $n-1+s,\allowbreak $\par\smallskip}
{\par\smallskip\noindent\leftskip=1em plus 1fil\rightskip=1em plus 1fil\parfillskip=0pt\small $V$ $\mathrm{on}$ $[0,\allowbreak n-1]$ $\mathrm{with}$ $a$ $\mathrm{replaced}$ $\mathrm{by}$ $-b-1,\allowbreak $\par\smallskip}
{\par\smallskip\noindent\leftskip=1em plus 1fil\rightskip=1em plus 1fil\parfillskip=0pt\small $\mathrm{ends}$ $U{_{n-1}},\allowbreak U{_{n-1+s}},\allowbreak $ $\mathrm{sums}$ $-1,\allowbreak \ldots ,\allowbreak 2n-2.$\par\smallskip}
Start with $U{_{0}},\allowbreak V{_{0}},\allowbreak U{_{1}},\allowbreak V{_{1}},\allowbreak \ldots ,\allowbreak U{_{a}}$ using sums $0,\allowbreak \ldots ,\allowbreak 2a-1.$ Also take $U{_{b}},\allowbreak $ $V{_{-b-1}},\allowbreak $ $U{_{2a+b+1}}$ of sums $-1$ and $2a.$ When $a=b$ these paths meet at $U{_{a}}.$

In the rest of the construction call coordinates after subtracting $a+1$ from both bands \textbf{high coordinates}. Put $d=n-a-1.$ The high target has $U$ on $[0,\allowbreak d-1]$ and at $d-1+s,\allowbreak $ $V$ on $[0,\allowbreak d-1].$ The special three-vertex path ends at high $U{_{a+b}}.$

If $a=b$ add the edge $U{_{0}}$ $V{_{2a+1}}$ in original coordinates, sum $2a+1.$ Use reflected $H$ from the preceding construction at $d$ and $z=b+1-s.$ Its two distinguished $U$ ends are the required final ends. The other ends are high $U{_{d-z}}=U{_{a+b}}$ and $V{_{s+z-1}}=V{_{b}}.$ These are precisely the two pending positions of the path already built. Thus joining gives one path. The high sums are $0,\allowbreak \ldots ,\allowbreak 2d-2$ as required.

If $b>a$ add edges $U{_{a}}$ $V{_{a+1}}$ and $U{_{0}}$ $V{_{2a+2}}$ in original coordinates, of sums $2a+1$ and $2a+2.$ The first low path now joins high $V{_{0}}$ and $V{_{a+1}},\allowbreak $ the special one high $U{_{w-1}}$ and $U{_{a+b}}.$ We need high sums $1,\allowbreak \ldots ,\allowbreak 2d-2.$

Take $g=b+\mathrm{floor}(a/2),\allowbreak $ $h=g-1-b.$ In high coordinates on the equal bands $[0,\allowbreak g-1]$ make paths joining $V{_{0}},\allowbreak V{_{a+1}}$ separately to $U{_{w-1}},\allowbreak U{_{h}}$ in some order. Start with $U{_{0}},\allowbreak V{_{1}}$ and $U{_{1}},\allowbreak V{_{2}},\allowbreak U{_{2}},\allowbreak V{_{0}}.$ They use sums $1,\allowbreak \ldots ,\allowbreak 4.$ Grow $U{_{0}}$ to $w-1,\allowbreak $ then $U{_{1}}$ to $h,\allowbreak $ then $V{_{1}}$ to $a+1.$ The widths are $w-1,\allowbreak h-1,\allowbreak a$ and the required entries are $2,\allowbreak w,\allowbreak w+h-1$ respectively. Each is legal by $12\le w\le a/4.$ This uses exactly the two bands and sums $1,\allowbreak \ldots ,\allowbreak 2g-2.$ Add the edge $U{_{h}}$ $V{_{g+b}}$ of sum $2g-1.$ Finally take reflected $H$ at $d-g,\allowbreak $ $z=b+1-s,\allowbreak $ translated by $g$ on both sides. Its sums are $2g,\allowbreak \ldots ,\allowbreak 2d-2.$ Its two final ends are as required, and the two other ends are $U{_{a+b}},\allowbreak V{_{g+b}}.$ The low path with $V$ ends connects the two grown paths. From their two $U$ ends one reaches the special three-vertex path and the other the edge of sum $2g-1.$ Hence the final two arms are joined with no cycle.

\section{Bounded skeletons}\label{fixedcase}
\begin{lemma}
Only finitely many nongraceful trees have a given skeleton.
\end{lemma}
\begin{proof}
Suppose otherwise. Divide the chain lengths by the total edge count $N$ and pass to limits. The $k\ge1$ lengths $L_i$ with positive limits have bounded ratio $R$ and all other edges number $n=o(N)$. Fix an odd multiple $D=5p>400kR$ of five and put $a=(D-1)/2$. Constants may depend on $D$ and the skeleton.

\paragraph{Starting tree.}
Shorten chains $2,\ldots,k$ to $b_i\in[2D,2D+3]$ congruent to $L_i$ modulo four and remove the first chain except its endpoints. Each resulting side splits into boundedly many paths and singletons, so Appendix~\ref{app:alpha-tail-merge} gives a seed at its exposed endpoint of order $O(n+1)$. Adjust one tail by an odd extension of $4s+1$ vertices for current seed order $s$ if needed so that the two tail lengths plus one have parity $L_1$. Orient both tips low, at ranks $x,y$ with cuts $c,d$. Append even paths of half-widths $d+x+1,c+y+1$ respectively and invert both bands of each seed. Both tips now have rank $z=c+d$. Extend the second by $2q$, $q>z$, invert it and complement. Its high tip has offset $z$ from the cut, so insert the first seed into it at the cut, joining the tips. Starting at $q=z+1$ increase $q$ until the resulting first chain has length $b_1\ge2D$ congruent to $L_1$ modulo four. This gives a graceful start of order $O(n+1)$ with all temporary vertices on that chain.

\paragraph{A local path operation.}
Write $U_i,V_i$ for ranks $i,N-i$ respectively. A cross edge spends index sum $i+j$ and supplies length $N-i-j$. Local grids may translate both indices and multiply them by the same positive stride. For $0\le x<y$, $H\ge100(y+10)$, $w=2H$, join $U_{w+x}$ to $U_{w+y}$ using both bands on $[0,w)$, sums $[0,2w)$ and one same-side difference $y-x$ in grid units. Optionally absorb a previously built path between indices $-1,-2$ on opposite sides, spending also sum $-1$. Put $\delta=2$ in that case, zero otherwise.

Choose $1\le t\le y-x$ and $.79H\le A\le.81H$ with $A+y+t$ even. Use cuts
\[
 (s_0,\ldots,s_4)=(0,A,B,C,w),\quad B=H+x-\delta/2+t,\quad C=(A+2H+y+t)/2.
\]
From the first endpoint use steps $(3,4),(0,1),(2,2)$, from the second $(1,3)$. A step $(i,j)$ from $U_h$ enters block $[s_i,s_{i+1})$ at $V_{2s_j-1-h}$. The even endpoint order of Appendix~\ref{app:alpha-tail-merge} uses all internal sums from $2s_i$ through $2s_{i+1}-2$ and exits on side $U$ at $h+s_i+s_{i+1}-2s_j$, decreased by $\delta$ on block zero. The outputs are
\[
 C+x,\quad e=C+x-A-\delta,\quad H+y-\delta/2;\qquad H+x-\delta/2.
\]
The last outputs straddle $B$ and their join restores the difference. All outputs lie in their blocks by $1.395H\le C\le1.415H$, $H-1\le B\le1.01H$ and $1\le t\le y-x$. Entry to block zero has index $f=2A-1-C-x$, with $e+f=A-1-\delta$, $f>2$ and $e>f+2$. The four joining sums supply precisely the omitted odd sums.

For $\delta=2$ start block zero with alternating indices $0,1,-1,-2,1,2,2,0$, choosing the initial side to fit the given path between negative indices. The six new sums are $-1,\ldots,4$. At width $b$ extend an end of index $z$ by $c>b-1-z$ positions per side using sum $2b-1$ and the ordinary order starting at local index $b-1-z$ in the added block. Its new end is $z+c$ on the same side. From width three extend the $V$ end by $f$, then the $U$ end by $e$, reaching width $A$.

\paragraph{Preparing one edge per layer.}
In an $M'$-edge graceful tree choose an edge $x<y$ of difference at least $D$. Set $H=1000(M'+D+10)$, translate all old ranks by $2H$ and replace this edge by the ordinary operation with final maximum $N'=M'+4H$. Its joining edge into block zero has ranks $C+x,N'-2A+1+C+x$. To make both congruent to $\rho$ modulo any specified odd $l\le D$, take $2A\equiv N'+1$ and $A+2H+y+t\equiv2(\rho-x)$ modulo $l$. Choose $1\le t\le l$ and then $A$ of the required parity in its interval. Subsequent translations are known in advance. Plan $a+1$ such preparations in order with parameters $H_j$, $0\le j\le a$. Their sizes are independent of edge choices. Each chain contains at least $a+1$ eligible original edges since at most $D-1$ differences are smaller than $D$.

\paragraph{Returning paths.}
Let $M=O(n+1)$ be the resulting edge count and $W=(N-M)/2$, an even integer. Translate this tree by $W$. We must use the two bands on $[0,W)$ and sums $[0,2W)$, giving exactly the lengths above $M$. A rung at $i$ joins $U_i,V_i$ and counts as one unit of two vertices. At a cut $F$ with $b$ open paths, indices below $F$ have been used and the only missing sums below $2F$ are
$2F-1,2F-3,\ldots,2F-(2b-1)$. Path $r$, $1\le r\le b$, ends on opposite sides at $F-r,F-(2b+1-r)$. To advance an end, join it to the opposite side of its new rung and leave the other side free.

Start at $(0,0)$. To increase from $b-1$ to $b$ add $2b$ rungs, advancing each end by $2b-1$ and joining the first and last new rungs to make path one, in either orientation. Joining sums relative to $2F$ run through the odd numbers from $3-2b$ to $2b-1$. Old path $r$ becomes $r+1$. Thus at $F=a(a+1)$ path $r$ has $2r$ units.

At stride $l=2b+1$ make $w$ steps of width $l$. At step origin $G$ advance all ends by $l$, using rungs $G+1,\ldots,G+l-1$ and joining sums $2G+l-2u$ for $1\le u<l$. Together with the reserved index $G$ and sums $2G,2G+l$ this preserves the cut rule. All reserved indices and sums of the layer are used together by the local operation.

To take path one into the next layer set $l=2b-1$, $G=F+l-1$. Advance all other ends by $l$ onto rungs $F,\ldots,G-1$. Joining sums relative to $2F$ are the odd numbers from $-l$ to $l-4$ (empty for $l=1$). The missing sums are now the $b-1$ holes at $G$ and $2G-l$. Path one ends at $G-l,G-2l$, exactly the optional input at this stride.

Use layers $j=0,\ldots,a$ of strides $l_j=D-2j$, widths $w_j$ in steps, the first ordinary and each subsequent one taking a path. Thus
\[
 W=2a^2+\sum_j l_jw_j,\qquad P_j=\sum_{i>j}(l_i-1+l_iw_i).
\]
The constant is the initial cut plus all interlayer advances. Choose $w_j=200(P_j+M+D+10)$ backwards for $j>0$, allowing an extra even amount through $2D-2$ at $j=a$. Compute earlier widths using the maximum extra, then fix the extra so $w_0$ is even integral, possible since $l_a=1$. Then $w_0\sim W/D$ and other widths are $O(n+1)$. At layer origin $G_j=W-P_j-l_jw_j$ prescribe prepared endpoints $u<v$ congruent to $-P_j$ modulo $l_j$ before translation. Use $x=(P_j+u)/l_j,y=(P_j+v)/l_j$ in the operation, valid by the width bounds. Delete the prepared edge. Its translated ends are exactly the two inputs and its length is restored. The last stride is one and no holes remain. Units added at each prepared edge are
\[
 R_0=w_0,\qquad R_j=4j-2+2\sum_{i<j}w_i+w_j\quad(j>0),
\]
counting the original $2j$ units, two per intervening advance and two per earlier step.

\paragraph{Exact allocation.}
In layer zero the moving strands occupy residues $1,\ldots,D-1$ paired by negation. For $1\le s\le(p-1)/2$ use residues $s+ip$, $0\le i<5$, from five distinct paths, disjoint between groups. In three consecutive steps index their rungs locally by $0,\ldots,14$ in units of $p$. Replace the five strands by these alternating lists with initial sides as indicated, choosing the original path orientations accordingly:
\[
\begin{array}{c|rrrrrrrr}
 U&0&0&2&5&3&6&10&10\\
 V&1&5&13&11\\
 V&2&8&11&12\\
 V&3&1&4&7&7&6&9&13\\
 U&4&8&9&12&14&14
\end{array}
\]
Each side uses every index once, with sums the evens $0$ to $28$ and odds $5$ to $23$. Endpoints are unchanged. The unit changes are $(1,-1,-1,1,0)$. Giving the first path to a receiver and the other four to a donor transfers one unit, repeatable on disjoint triples of steps.

Write $T_i=L_i/2$, $T=\sum T_i$. Assign layer zero to chain one. Round $(D\sum_{h\le i}T_h/T-1)/2$ to the nearest integer $q_i$, $q_0=0$, so $q_k=a$. Give chain $i$ exactly $q_i-q_{i-1}$ returns. Each gets at least $D/(2kR)-2>190$. Reserve six groups in each direction across each consecutive boundary, possible since $(p-1)/2\ge12(k-1)$ and at most 120 paths per chain are involved. Complete the counts arbitrarily. This determines where to make the preparations.

In units the deficit of chain $i$ is $(L_i-b_i)/2-\sum_{j\text{ assigned to }i}(2H_j+R_j)$. These integers sum to zero. Since $T=Dw_0+O(n+1)$, the first $i$ deficits sum to
\[
 (D\sum_{h\le i}T_h/T-1-2q_i)w_0+O(n+1).
\]
The coefficient has modulus at most one and $n+1=o(w_0)$, so the absolute error is eventually at most $3w_0/2$. Thus six groups suffice to transfer this signed amount from chain $i+1$ to $i$, since their capacity is $6\lfloor w_0/3\rfloor$. Taking successive differences restores every length. This contradicts failure.
\end{proof}

\section{Rounding with many weighted objectives}\label{manyobj}\label{dense}
\begin{lemma}[Two-sided weighted rounding]\label{roundboth}
Consider $O(n)$ tokens, each available with probability bounded
below by a positive constant. Its availability is a function of
boundedly many independent blocks, each influencing boundedly many
tokens. Tokens in one edge use disjoint block sets. This includes
deterministic availability. Let edges be nonempty with size bounded
by a fixed $r$, total weight at a token at most its availability
probability, and maximum pair weight $o(1)$. Allow polynomially many nonnegative objectives $c(e)$ on edges of nonnegative weight $w(e)$, each with
\[
 c(e)\le B\le n^{1-a},\qquad \sum_e w(e)c(e)=O(n)
\]
for fixed $a>0$. For every fixed $\varepsilon>0$ a matching of available edges simultaneously approximates every original weighted total within absolute error $\varepsilon n$ with probability tending to one.
\end{lemma}
\begin{proof}
A martingale with increments bounded by $O(B)$ and total conditional variance $O(nB)$ has tails $2\exp(-\Omega(n/B))$ at any fixed positive multiple of $n$. Apply $e^x\le1+x+x^2$ to the scaled centered increments with parameter $\pm c_0/B$, for small fixed $c_0$, and iterate. This works also after stopping. For independent bits of probabilities $p_i$ with change bounds $d_i=O(B)$ and $\sum p_i d_i=O(n)$, the variance sum is at most $\sum p_i d_i^2$. The same estimate applies to nonnegative adaptive charges bounded by $O(B)$ with predictable total $O(n)$. We may take simultaneous errors $o(n)$ by decreasing fixed error tolerances slowly.

Restrict to available edges and divide by their availability probabilities. In subsequent rounds pad to unit loads with dummy singletons of objective zero. Give each edge an independent Poisson count of mean $tw(e)$ for small fixed $t$. A positive count activates an edge. Keep isolated active real edges of count one and delete all touched vertices. Multiply surviving real weights by $\exp(t(|e|-1))$ before trimming. Discard dummy edges. Expected untrimmed objective equals the original at availability and is at least $e^{-t}$ times the preceding objective in a round. Pair weights stay $o(1)$ over any fixed number of rounds.

For a trial let $S$ be the bounded set of tokens it can affect.
Charge a color block probability one, and an activation indicator its
success probability, so that each token sees total charge $O(1)$. Conditional on survival at $v$ the untrimmed load $L_v$ has expectation at most $1+o(1)$. For availability, omit the token's own blocks entirely from
the conditional calculation, since no other token in an incident
edge uses them. All remaining blocks are still independent and
the expectation is its original load divided by availability.
In a round the weight incident to $j$ vertices lies between $j-\binom j2\max_{x\ne y} w(x,y)$ and $j$, with $w(x,y)$ the pair weight. Conditional load changes from a remaining trial are bounded by a constant times $\sum_{x\in S}w(v,x)$, with maximum $o(1)$ and probability-weighted sum $O(1)$. Hence the conditional variance is $o(1)$. Put $L_v=0$ on dead tokens. Conditional on survival, Cauchy--Schwarz bounds expected excess by the positive excess of the mean plus the standard deviation. Thus $\mathbf E(L_v-1)_+=o(1)$ uniformly.

Set $h_v=\sum_{e\ni v}w(e)c(e)$. Then $\max h_v=O(B)$ and $\sum h_v=O(n)$. Untrimmed totals concentrate by change bounds $O(\sum_{x\in S} h_x)$. Scale each surviving positive weight by $\prod_{v\in e}\min(1,1/L_v)$. The loss is at most a constant times $\sum_v h_v(L_v-1)_+$, of expectation $o(n)$. Its change bounds are constant multiples of
\[
 \sum_{x\in S}\left(h_x+\sum_{v\ne x} w(v,x)h_v\right).
\]
These have maximum $O(B)$ and probability-weighted sum $O(n)$ by $\sum_{v\ne x} w(v,x)\le r$. Thus even the weighted trimming losses are simultaneously $o(n)$.

For the initial blocks the same concentration argument uses
the full squared change bound per block. Write $U_e$ for the mass meeting $e$ including dummies. The selection probability and expected untrimmed surviving weight are exactly
\[
 tw(e)e^{-tU_e},\qquad w(e)e^{t(|e|-1-U_e)}.
\]
Indeed the former requires one count on $e$ and zero elsewhere among its neighbors, the latter zero throughout. Since $1\le U_e\le |e|$ and $U_e\ge |e|-o(1)$, these factors relative to $w(e)$ lie in $[te^{-rt},te^{-t}]$ and $[e^{-t},e^{-t+o(1)}]$ respectively.

For gain concentration expose counts truncated at two in order. The conditional variance is bounded by the squared range times the probability of a nonzero count, at most $tw(e)$ times the squared range (compare to the zero outcome). Let $b_e$ be the sum of objectives of earlier active edges still isolated among those exposed and meeting $e$. These form a matching. The conditional expectation change between any two outcomes is at most
$c(e)+b_e+t\sum_{x\in e}h_x=O(B)$,
including the possible loss of future isolated edges. Stop after the running sum of objectives of active edges first exceeds a large constant times $n$, an event of negligible probability by the independent-bit estimate. Up to this stop $\sum_e w(e)b_e=O(n)$ pathwise since each earlier active edge meets total weight at most $r$. Thus the conditional variance sum is $O(nB)$, giving simultaneous concentration. For fixed $R$, iterate the survival bounds and sum gains. Up to additive $o(n)$ each total lies between its original value times
\[
 te^{-rt}\frac{1-e^{-Rt}}{1-e^{-t}}
 \quad\text{and its original value times}\quad
 \frac{t}{e^t-1}\le1.
\]
Choose $t$ small then $R$ large. This also applies conditionally to objectives frozen before the independent counts are drawn.
\end{proof}

\section{Exact completion with one leaf per parent}\label{completion}
We now prove two asymptotic results. Throughout Sections~\ref{completion}--\ref{parents} put $m=n-1$ for trees of order $n$. We use the rounding fact of Section~\ref{dense}. The method of fractional matching with a reserve of switches follows Dumas \cite[Section 7]{dumas}. We give details because the residual objects here are single leaves.

\begin{lemma}\label{rows}
Fix small $q>0$ and $K$. For sufficiently small fixed $\tau>0$ there is $\rho>0$ as follows. Fix $0<\xi<\rho$, $J=\ce{\xi m}$. Color labels $0,\ldots,m$ independently $A_0,P_0$ or ordinary with probabilities $q,q,1-2q$. Mark lengths $1\le d\le m-J$ as $D_0$ with probabilities
\[
 \pi_d=q(1+\tau(1-2d/n)+E_d),\qquad |E_d|\le K\tau^2.
\]
Use independent marks, or forbid a mark at $A_0$ and use conditional probability $\pi_d/(1-q)$ elsewhere, independently at different integers. Label depth is $\min(x,m-x)$ and length depth is $m-d$.

With probability tending to one the following holds for all edited sets $A,P,D$ of equal size, with disjoint positive label sets, the same length cutoff and even combined sum. Allow symmetric differences at depths at most $s$ of at most $5\rho s$ per part for $J\le s\le m$. Then the three sets partition into rows $(a,y,|a-y|)$ in the indicated order.
\end{lemma}

\paragraph{Why the parity condition is the same in I and O.}
Let $g$ label the already placed tree, and let $A$ list the parent ranks of pending leaves with repetition. Subtract the used labels and lengths from the two equal complete sums. Since $|x-y|\equiv x+y\pmod2$, we get
\[
 \sum A+\sum P+\sum D\equiv
 \sum_{v\ {\rm placed}}(1+\deg_T v)g(v)\pmod2.
\]
Here $T$ is the final tree: the parent list restores precisely the missing incidences. Unplaced leaves have odd degree. Thus it suffices to make the sum on even-degree vertices even.

\paragraph{Lists and switches.}
Call every label and every length at most $.9m$ ordinary. There is no cutoff on labels. For a fixed label take partners in $[.4m,.6m]$. For ordinary length $s$ use $a\in[.02m,.06m]$, $y=a+s$. For longer $s=m-h$ use $a\in[h/3,2h/3]$, $y=a+s$. These lists have $\Omega_q(n)$ choices, or $\Omega_q(h)$ in the last case. The four ordinary parity types $000,110,101,011$ have $\Omega_q(n^2)$ rows each by taking both labels in the middle half and specifying parities.

Between two different same-parity terminals $s,t$ in one label part take a middle pivot $u$ in that class. Require $(s+u)/2,(t+u)/2$ in the other part and both half-distances in $D$. These five objects tile with either terminal, by pairing the pivot with the unused midpoint. For same-parity ordinary lengths take $a$ as above with both $a+s,a+t$ available. Add a label switch between the latter two. One leaf serves the chosen length and the other completes the switch.

All one-variable tests have bounded coordinate multiplicities. Exclude coincidences within a part and label-length coincidences in dependent tests. For positive terminals the latter cost boundedly many trials, since a midpoint and a half-distance can agree identically only for opposite terminals. For the length switch choose the pivot after fixing $a$. Bounded differences and a polynomial union bound give the claims simultaneously, also testing terminals without requiring their colors. The long lists use only labels of depth at most $h$. Thus the claims tolerate four times the edit allowance and sufficiently small further forbidden fractions on the indicated scales.

\paragraph{Fractional solution.}
Use mass $\tau$ of two independent uniform points of $[0,1]$ and mass $1-\tau$ of this subprobability. Take Lebesgue input $v$ on $[r(1+10\tau^3),1-10\tau^3]$, $r=J/n$, and distances $v(1+e_i)/2$ from opposite ends with fair orientation and independent uniform $e_i\in[-\tau^3,\tau^3]$. Round down on the $n$-grid, discarding zero differences and lengths above the cutoff. Write $p_{ay}$ for the masses. Give each present row weight
\[
 \frac{nq p_{ay}}{q^2\pi_d(1+C\tau^2)}.
\]
For fixed noises each normalized depth and the length deficit fraction in the second law is $v$ times a factor $1+O(\tau^3)$. Thus scaled label marginals are at most $1+O(\tau^3)$ and the length envelope is $(1-\tau)(1+O(\tau^3))+2\tau(1-d/n)$. It is two-sided outside strips of widths $O(\tau^3 r)$ at $r$ and $O(\tau^3)$ at 1. Errors are uniformly $o(1)$ for fixed parameters by diagonal Riemann sums, since integration in $v$ gives continuous joint density by dominated convergence. The cut mass is $O(r+\tau^3)$.

Test every object's load ignoring its own color. Other probabilities cancel except for boundedly many rows per object where tested integers coincide, costing $O_{q,\xi,\tau}(1/n)$ even for the dependent colors. For large $C=C(K,q)$ the expected loads are at most $1-3\tau^2$. Pair multiplicities are at most two and weights $O_{q,\xi,\tau}(1/n)$, so simultaneous errors are below $\tau^2$ by bounded differences. Edits cost $O_q(\rho)$ for the independent part. In the noisy part fixing depth $h$ forces $h\gtrsim J$ and all other depths $O(h)$. Integrating two conditional densities $O_\tau(n/h)$ over a range $O_\tau(h/n)$ gives row weights $O_{q,\tau}(1/h)$. Only $O(\rho h)$ edits matter. Choose $\rho\ll\tau^4$ small enough independently of $\xi$. The nonnegative deficits sum to $O_{K,q}(\tau^2 n)$ by the marginal estimates, and at long lengths are $O_{K,q}(\tau^2)$ except for $J\le h\le J+O(\tau^3 J)+O(1)$.

Spread each deficit uniformly over its list. This fixes long lengths exactly and gives ordinary objects unintended loads $O_{K,q}(\tau^2)$. Indeed a label of depth $x$ occurs in long lists only for $3x/2\le h\le3x$, with bounded harmonic sum and contribution $O(\tau^3)+o(1)$ from the exceptional strip. Restore total row mass by subtracting a multiple of the uniform ordinary row law. The remaining signed errors have zero part totals and norm $O_{K,q}(\tau^2)$.

To remove errors of norm $\epsilon$ use differences of the four uniform parity laws to correct odd totals. The three differences from $000$ have determinant of absolute value two, so coefficients are $O(n\epsilon)$. Within each length parity class send each error uniformly to the class by averaging differences of rows at $a,a+s$ and $a,a+t$ over the available $a$. This only changes leaf errors within a parity class. For either label class do the same via the pivot above, using differences of rows at the same midpoint. Each correction costs $O_q(\epsilon/n)$ per row. Indeed a row fixes one length terminal or both ends of a midpoint half by reflection, leaving at most $n$ other terminal choices canceled by the class divisor, then a factor $O_q(1/n)$ from the free choice. Object errors stay $O_q(\epsilon)$ at each step. The initial floor $c_q\tau/n$ on ordinary rows dominates all corrections. This proves fractional perfection with pair weights $O_{q,\xi,\tau}(1/n)$.

\paragraph{Integral reserve.}
After edits independently mark ordinary objects $Q,R$ with probabilities $\gamma,3\gamma$ for sufficiently small $\gamma$ after $\xi$. Each list contains linearly many disjoint completions and each type linearly many disjoint rows by greedy selection. Simultaneously linearly many survive in $Q$ by concentration. Take $l$ a sufficiently small positive fraction of $n$, rounded down, so each surviving list exceeds $100l$ and in each part and parity class $|R|\ge2|Q|\ge8l$.

Use the reserve of Appendix~\ref{reservegraph} with row size three in each class and deletion budget $2l$ (each class occurs twice among the four types). Thus each left vertex gets two companions and each incident edge a fresh row and three switches. A switch can consume either its private entry or its corresponding outside terminal. All internal objects are disjoint by the list bounds since $O(\gamma n)<\rho J$ for sufficiently small $\gamma$. After deleting $2l$ objects of each class in $Q$ the reserve tiles. The deleted class vector itself represents $l$ rows of every type, so the entire reserve is balanced and even.

On its complement use the fractional solution and Section~\ref{dense} with unit objective to leave an arbitrarily small balanced even remainder. Complete each leftover separately in $Q$. The consumed counts in $Q$ are balanced and even. For row count $b$ and odd totals $i,j,k$, the coefficients on $110,101,011$ are $(i+j-k)/2,(i+k-j)/2,(j+k-i)/2$, with the fourth making the sum $b$. These integers have absolute values below $l/2$ for small enough rounding loss. Add whole fresh $Q$ rows to bring each coefficient to $l$, then tile the reserve. This proves Lemma~\ref{rows}.\hfill$\square$

\section{Linearly many leaf parents}\label{parents}
\begin{theorem}\label{parenttheorem}
For every $\epsilon>0$, all sufficiently large trees of order $n$ with at least $\epsilon n$ distinct leaf parents are graceful.
\end{theorem}

Pass to subsequences of putative exceptions throughout. Remove $o(n)$ hubs so that the original degrees elsewhere are uniformly integrable, meaning that the degree sum above $D$, divided by $n$, has limsup tending to zero as $D\to\infty$. Indeed take limits of the proportions of each fixed degree, whose degree-weighted sum is at most two, and truncate at a slowly growing degree through which the weighted errors tend to zero. Consequently sufficiently small fractions there have arbitrarily small degree sum relative to $n$, also after any fixed number of neighborhood steps avoiding hubs.

There are two cases.
\begin{enumerate}
\item Some union $U$ of components after removal has $o(n)$ boundary edges and contains a linear number of original leaves.
\item A linear number of disjoint copies of a fixed rooted tree $R$ of order $r\ge2$ attach by one edge each from their roots to $o(n)$ sites.
\end{enumerate}
Indeed if components of size above $C$ contain at least $\epsilon n/3$ leaves for arbitrarily large fixed $C$ along subsequences, let $C$ increase slowly. Contraction bounds the boundary by $n/C$ plus the hub count. Otherwise choose one leaf per parent. Ignore those with hub parent and bounded components meeting hubs twice or more, at most the hub count of such components by contraction. Pigeonhole the remaining rooted shapes. We call the two cases the forest and copy cases.

\subsection{Common setup}
We describe the choices in some detail to ensure that no accuracy requirement depends on a later rounding threshold. Use small fixed $q$ and delete one leaf from each of $p=\fl{qn}$ distinct parents. Call them distinguished. We shall place nearly all the resulting core by rounding bounded placements. Use the colors of Lemma~\ref{rows}. A distinguished label requests $A_0$, other labels avoid $A_0,P_0$, and lengths avoid $D_0$. An index per component or copy ensures at most one placement. Fixed assignments precede the colors.

In the copy case either one site supplies linearly many copies, or the largest supply is $o(n)$. In the latter situation discard as suppliers the slowly growing number of highest-degree sites needed to leave maximum supplying degree $o(n)$, losing $o(n)$ copies. Also discard supplies below a sufficiently slowly growing threshold, still retaining $\eta n$ copies for some fixed $\eta>0$. Discarded copies remain in the tree. Use three disjoint families of $p,\fl{\sigma n},\fl{bn}$ copies for distinguished parents, biased placements and end placements respectively. The deleted leaf is a deepest leaf. Its parent is the copy root exactly for a star rooted at its center, including $r=2$. Write $\chi=1$ then and zero otherwise. Use dependent colors exactly when $\chi=1$ with a single supplier.

The forest case uses separated bounded pieces for end placements, specified below. First fix the shapes, available densities and local degree bounds, then $\sigma$ small relative to these, then $q$ sufficiently small, then $\tau$ sufficiently small in Lemma~\ref{rows}. Choose $\zeta\ll\rho$, $b\ll\zeta$ also sufficiently small for the greedy lists below. Choose an integer $l$ with $1/l\ll b,\zeta$, then $\xi$ so small that
\[
 T_i=2^{i+1}J\quad(0\le i<l),\qquad T_{\max}/n\ll b.
\]
Use equal weights on the levels. Choose $\alpha\ll\rho\xi,\zeta\xi,b$ and $h_0\asymp\alpha n$, then $\delta\ll q^2\alpha,\zeta\xi$. A noise width $\omega\ll\delta,\alpha,\xi$ and further losses can be made arbitrarily small. All comparisons are successive choices of fixed constants. Implicit loss constants before the separator choice depend only on the fixed shapes, local bounds and earlier parameters.

\paragraph{Separator.}
Include the hubs in the forest case or suppliers in the copy case. Mark the roots of successive deepest remaining subtrees of size at least $L$ and detach them, with $L$ sufficiently large. Close under adjoining vertices with two neighbors inside. This at most doubles the size by acyclicity. The resulting $S$ has arbitrarily small size relative to $n$, outside components have order at most $L$ and each outside vertex has at most one contact with $S$. No supplied copy need be touched by rooting outside them. If even-degree vertices number $o(n)$, include them before closure (then no repeated supplied shape contains one). Otherwise keep one bounded-degree even vertex outside $S$ for parity, omitting its entire component from rounding. This is possible by degree sum. Always use original degrees.

Order separator vertices by decreasing contact count and pass to coordinatewise limits of counts divided by $n$. Keep a fixed prefix of positive limits as large. Beyond a sufficiently long prefix omit from rounding components meeting further positive-limit ranks through a slowly growing cutoff. Their total size is arbitrarily small compared with $\delta n$ by summability and fixed $L$. Beyond the cutoff maximum contact count is $o(n)$. Dispersed suppliers may be exempted since their degrees are already uniformly sublinear. Omit components meeting two large sites, only boundedly many by contraction.

Assign small even labels to $S$, first closing the large list and any specified zero within $S$. This bounded set has bounded labels. Omit mobile components meeting its nonlarge members, at cost $o(n)$ after the preceding exclusions. Choose block width $B$ very large after these labels, and use labels above $3B$ plus their maximum for the remainder. Use fixed spacing $G$ (at least 32) on a grid of even multiples, taking the grid step itself even. In the forest case start beyond the bounded initial path described below. Grow a closed set by adjoining one new vertex and closing again. A new closure vertex has at most one neighbor in the old closed set and one in the growing connected addition by acyclicity. Thus previous labels, repeated lengths and at most one midpoint forbid $O(j)$ choices at step $j$. Labels can be kept below $O(G|S|)+O_B(1)$, arbitrarily small compared with $\omega n$ by taking $L$ large after $G$ and before $B$. In the copy case give zero to a supplier, process dispersed suppliers first after the bounded closure and omit other bounded-closure suppliers from supply. Their sorted remaining labels $a_1=0,a_2,\ldots$ satisfy $a_j\le C_B j$ since closure after $j$ additions has size $O(j+1)$. In particular supply labels are $o(n)$. Allocate the boundary family proportionally at dispersed sites, rounding with remainders so their minimum allocation diverges. The zero supplier in this case can serve only the fixed beginning, with unused copies omitted from rounding at cost $o(n)$.

\paragraph{Bulk laws.}
Write $h=m-d$. At level $T=T_i$ give a component fair opposite ends on its bipartition. For an unbiased grid take common integer depth $z$ from $T$ to $\fl{n/2}-2w$ with mass $2/n$ each and independent offsets uniform in $[0,w-1]$, $w$ even and $w\sim\omega n$. Each label and each contact length $x-a$ has mass at most $1/n$. So does an internal length $m-2z-X-Y$ by offset parity. For $h,d\ge8T$ the length bounds are equalities except for contacts within $4w+\max a+2$ of the middle. All depths and deficits are at least $T$.

We use two versions of one change of variables. Put $H_b=(t\mapsto t+b(t^2-t))^{-1}$ on $[0,1]$ for $|b|\le1/4$, and $h_1(t)=2t-1$.

\begin{lemma}[Opposite tilts]\label{tilts}
For uniform $u$ on $[0,1]$, $H_b(u)$ has density $1+bh_1$. The density of $|H_b(u)-H_c(1-u)|$ on $(0,1)$ is $1+O(b^2+c^2)$ in $C^1[0,1]$ using one-sided limits, and exactly one if $c=-b$. The density of $(H_b(u)+H_c(u))/2$ is $1+(b+c)h_1/2+O(b^2+c^2)$.
\end{lemma}
\begin{proof}
The first claim follows from the distribution function. The signed difference increases from $-1$ to $1$ with derivative at least $8/5$. Its inverse derivative and the corresponding one for the average have bounded derivatives through order two in the parameters, also after one spatial derivative, by implicit differentiation on compact intervals. Since $H_{-b}(u)=1-H_b(1-u)$, simultaneous negation reflects the signed law. Folding therefore kills both linear terms, and for $c=-b$ we fold $2H_b(u)-1$ directly. For the average differentiate at zero using $\partial_bH_b(u)|_0=u(1-u)$ and invert the derivative.
\end{proof}

In each of the $s=\fl{\sigma n}$ bias copies take a common uniform input $u$, complemented on one bipartition class. Apply $H_b$ at the root and $H_{-b}$ at one child, with $b=nq\tau/s$, leaving other coordinates unchanged. The label densities sum to $r$. The ideal contact length (supplier at zero) contributes $1+bh_1$, and every internal length contributes $1+O(b^2)$ by Lemma~\ref{tilts}, including in a star. Restrict the input to $[3T/(2n),1-3T/(2n)]$, add independent uniform noises on $[-\omega,\omega]$ to the coordinates and round down on the $n$-grid.

For the forest use normalized depths (twice distance from the chosen end), with common input on $[3T/n,1-10\omega]$ and depths $H_{-c_v}(u)+e_v$ with the same independent noises. Coefficients sum to zero and vanish at contacts. Thus labels again balance, and the ideal deficit density on $vw$ is $1+(c_v+c_w)(1-2t)/2+O(c_v^2+c_w^2)$ by the average formula. Coefficients are specified below.

Let $F(t)$ be the sum of ideal deficit densities minus their uniform baselines divided by $n$, including the bias copies' contacts. In both cases
\[
 F(t)=q\tau(1-2t)+O_{q,\sigma,R}(\tau^2),\qquad
 \pi_d=q-F(1-d/n)\quad(h\ge J).
\]
Use the exact function and set $\pi_d=0$ below $J$. No truncation is renormalized. Aggregate label and length upper bounds are the respective counts divided by $n$, plus $F(1-d/n)$ for lengths and errors $O(\omega)+o(1)$. Indeed noise averages uniformly Lipschitz densities (for internal copy lengths average the signed density before folding). Supplier shifts are $o(n)$ and forest contact shifts below $\omega n$. Clipping only lowers loads. Grid estimates follow by summing along diagonals as in Lemma~\ref{rows}, with fixed noise width. For $h,d\ge8T$ the length bounds are two-sided except within $O(\omega n+\max a+1)$ of the middle for forest contacts. In fact the inverse maps have slopes between $4/5$ and $4/3$, so discarded endpoint inputs affect only the outer $8T$ strips, and discarded central forest inputs affect short internal lengths or middle contacts. All label depths and deficits remain at least $T$. Integrated loss at short lengths is $O(T+\omega n)$.

\subsection{Copy placements at the ends}
Use the ordinary grid for whole remaining components including the first family after deletion, and the indicated bias laws for the second family. Top up the distinguished parent's marginal to $1/n$ at each label with parent-only placements, including its contact $x-a$ if $\chi=1$. Thus it requests one index shared with its full placement. Total additional mass per copy is $O(T/n+\omega)$.

Use third-family copies to cover $0\le h<h_0=\fl{\alpha n}$ successively by roots at right depth $h-a$ at supplier $a$, exhausting sites in increasing label order. At a switch $a\to a'$ insert $a'-a$ intervening deficits (truncate at the end) using one child each of distinct earlier roots at depths $x$, placing it at $h-x$. The contact depths therefore remain consecutive. At switch $j$ the total gap count is at most $C_B(j+1)$ whereas completed contacts are at least $j$ times a diverging quantity. Thus $h-o(h)$ candidates exist against at most $h/32+1$ separator labels and $o(h)$ earlier children. Total gaps are $o(n)$. Save roots without children in $[h_0/8,h_0/6]$ for repairs. For every $h_0\le h<J$, bounded differences gives $\Omega(qh_0)$ distinct fresh $P_0$ choices $h-x$ simultaneously from these roots, since only $o(n)$ roots are missing and separator spacing leaves a positive fraction.

At level $T$ and $h_0\le h<T$ allocate $c_h=1-\pi_{m-h}-\chi q-\beta$ fresh contacts and $\beta=1/50$ child edges fractionally. Spread the latter uniformly on integers $h/3\le t\le h/2$ with mass at most $7\beta/h$. For $t<h_0$ put the child at $h-t$ on the already placed root of depth $t$, using an index for it. Omit missing or used roots at total cost $o(n)$. For $t\ge h_0$ take this mass from the contacts at $t$, using root depth $t-a$ and child label $h-t+a$. Each $t$ supplies at most $7\beta\sum_{2t\le h\le3t}1/h<4\beta<c_t$. Use remaining contacts alone. Choose the fresh copy uniformly from the same pool of at least $bn/2$ unused copies, so index loads are $O(T_{\max}/(bn))$. The prepared indices have load below $4\beta$.

Right label load is at most $1-\beta$ by translation at each supplier. Low load is at most $14\beta$ by summing $7\beta/h$ over $h/2\le y\le .7h$ separately for prepared and fresh labels $y$. These ordinary labels have depth below $T$. Together with the distinguished contacts the deficit loads are $1-\pi_{m-h}$ up to floors and the stated omissions. The supply for repairs is disjoint from the prepared indices used here.

\subsection{The forest alternative}
We give a direct version for $U$, using the common separator and no adaptive recoloring. In $U$ there are linearly many actual leaf parents and branching vertices by uniform integrability, the boundary bound and the degree sum. Two further supplies will be useful.

First, there are linearly many disjoint copies of a bounded tree $P$ with bipartition sizes $A,B'$ satisfying $(\sqrt A-\sqrt{B'})^2>2$. Cut deepest subtrees of order at least a large fixed $K$ within $U$. Remainders cost $o(n)$ since the forest has $o(n)$ components. Pieces rooted at degree above $D$ have total size bounded by $(K+1)$ times the degree tail, negligible for large fixed $D$. Cuts cost at most $2n/K$ leaf incidences. Thus linearly many bounded pieces have a fixed positive proportion of leaves. Keep the piece or remove the leaves on the side containing more leaves. The signed imbalances differ by a fixed fraction of its size, so one absolute imbalance is at least a fixed fraction. Divide its square by at most twice the original size and take $K$ large. Pigeonhole the shape. With $e=A+B'-1$ take $c\in(0,1)$ close to $\sqrt A/(\sqrt A+\sqrt{B'})$ so
\[
 A/(2ec)+B'/(2e(1-c))=1-g<1.
\]
Choose $q\ll g$.

Second, for every fixed $H$ there are linearly many disjoint bounded paths with $H$ internal branching vertices. Suppress degree-two vertices and delete edges representing more than $M$ edges, at most $n/M$ deletions. If a maximal packing of paths of $H+1$ edges has size $o(n)$, removing them leaves at most $o(n)+n/M$ components of diameter at most $H$. Their fixed-radius neighborhoods from one vertex each cannot cover a linear supply of branching vertices for large $M$, by uniform integrability also on the suppressed forest. Lift the paths. All these supplies can avoid any fixed neighborhood inside $U$ of its boundary.

\paragraph{Starting path.}
Choose small $\kappa$ and then small $\theta$ as below, large fixed $R_0$, then large integer $U_0$. Take a bounded path of $2N$ vertices with $U_0+1$ branching positions $2x$ counted from zero, $x\le N-R_0U_0-2$. This follows by pigeonholing parity on a longer path and leaving a long tail. Label it $0,m,1,m-1,\ldots,N-1,m-N+1$. In decreasing order of $x$ put an off-path neighbor at right depth $2N-1+i-x$ for $0\le i\le U_0$. The depths strictly increase. Deficits through $2N+U_0-1$ are covered. Subtract $N$ from depths and $2N$ from deficits in the end construction. Only $U_0+1$ right positions at shifted depth at least $R_0U_0$ are blocked by this start.

\paragraph{Selections and bulk.}
Choose the separator after these constants, avoiding it in all special selections. Inside $U$ its fixed neighborhoods cost arbitrarily little by uniform integrability. Avoid also the parity component, choosing the parity vertex outside the selected regions when needed. More precisely choose it before the regions and avoid its entire component and fixed neighborhoods thereof within $U$, a loss $o(n)$ for fixed $L$. Choose the starting path with bounded local degrees, keeping its radius-four neighborhood away from the separator and other selections. The bound here may depend on the starting constants. Select $\fl{bn}$ copies of $P$ and $p$ distinguished parents with mutual distances at least five between selected sets, also away from the start and $S$. Their radius-three neighborhoods have bounded degrees fixed before $q,b$. Indeed discarding balls meeting high degrees costs arbitrarily little by the neighborhood estimate, and each selection then excludes boundedly many candidates (increase the initial radius to six and avoid the starting neighborhood). Omitted intermediate-rank components may be avoided in these selections by taking their loss sufficiently small.

Remove from bulk placement the start and selected pieces together with their immediate neighbors. This costs $O_P(bn)+O(1)$ vertices and incident edges with constants allowed to depend on the local bounds. The remaining forest components still have bounded size. On equal linear-sized sets of branching vertices and leaves in the remaining forest away from contacts, distinguished parents and deletions put coefficients $a,-a$ respectively. Choose bounded-degree sites retaining their original degrees, so the sum $D$ of the degree differences is linear. Take $a=2nq\tau/D$. This gives the asserted expansion for $F$, since the biased vertices have bounded degrees. Use the smooth law on the whole bulk with all other coefficients zero.

For every component with distinguished parents, add a single alternative placing just those parents. Its mass is the missing mass of the full law. Conditional on it choose their labels independently from their normalized shortfalls from $1/n$. These are nonnegative since a zero coefficient uses uniform input clipped before adding noise, with opposite ends and no overlap. The missing mass is at least $3T/n$, fixed at each level, so joint point bounds are still $O(1/n^2)$. No edges are required on this alternative. The distance conditions ensure that every remaining vertex has at most one neighbor among fixed parents and separator vertices combined.

\paragraph{All scales at the ends.}
Let $B_0$ be the largest dyadic multiple of $U_0$ at most $\alpha n$, $h_0=2N+B_0$. For each dyadic interval $[S',2S')$ from $U_0$ to $B_0$ allocate $S'$ copies for placement and $S'$ others for isolated repair edges. Use the remaining at least $bn/2$ copies at every main level for shifted intervals $[B_0,J-2N)$ and $[J-2N,T_i-2N)$. Reserve $\ce{\delta n}$ fresh copies separately for main repairs, decreasing the fraction allotted to main levels if necessary.

For interval $[a,b')$ use width $w=\fl{\theta S'}$ or $\fl{\theta B_0}$ on main intervals. For $a\le v$, $v+2w<b'$ place the classes at opposite shifted depths
$\fl{cv}+X,\ v-\fl{cv}+Y$
with independent offsets uniform in $[0,w-1]$ per vertex. Give each orientation and copy mass $1/(2ef)$ per $v$ for $f$ allocated copies. Above the $J$ cut multiply by the minimum $1-\pi_d$ on attainable lengths. Copy loads are at most one. Deficits $v+X+Y$ give load at most the allowed capacity by convolution, attaining it outside $2w+2$ end strips up to $O(w/n)$ by bounded derivatives.

For any shifted depth and either role of slope $s=c,1-c$, if $v_0$ first contributes, all contributing base depths lie in the preceding $w_{v_0}$ positions. Widths are nondecreasing. Hence at most $w_{v_0}/s+2$ indices contribute, each with point weight at most $1/w_{v_0}$ before role factors. Summing small intervals and one main level gives load at most $1-g/2$ on either end. At most four small intervals contribute at any label since each role lies between $sS'-1$ and $(2s+\theta)S'+1$. These depths are below $h_0$. Main piece depths are below $T_i$.

Independently subdivide ordinary label probability at each position, allocating its nominal load plus $r_0$ to each contributing small interval and $r_0$ for repairs below $h_0$, where $q,r_0<g/100$. This leaves slack for main pieces. At small scale $S'$ exclude collisions, spikes and separator hits. Collisions cost $O_{P,\theta}(1)$ by independent offsets. Spikes cost at most $e(U_0+1)$ and occur only for $2S'\ge R_0U_0$. Separator hits cost $O_P(1+S'/G)$ by spacing and starting separator labels beyond the seed. Lengths inside $S$ are short. Take $\kappa\ll r_0^2$, $\theta\ll\kappa,\delta,c,1-c$, then $R_0,G,U_0$ large enough for these and endpoint losses to be below $\kappa S'/3$.

Use Section~\ref{dense} separately at each small scale to miss at most $\kappa S'$ lengths. Here there are $O_P(S')$ tokens, pair weights $O_{P,\theta}(1/S')$ by exposing two offsets or an index and one offset. After a small fixed shrinking, inverse probability restriction fails its load or objective tests with probability $O(\exp(-c_1 S'))$ by bounded differences (load changes $O(1/S')$, objective changes $O(1)$). The uncolored part then gives deterministic existence for sufficiently large $U_0$. For each shifted deficit $h'$ the opposite depths $x,h'-x$ with $.4h'\le x\le .6h'$ leave at least $.1S'$ pairs after exclusions. At least $r_0^2 S'/20$ have both repair colors except with exponentially small probability. Sum all failure probabilities over the dyadic scales and deficits to get less than $1/4$. Repair in increasing scales using fresh isolated edges, since fewer than $4\kappa S'$ labels have been spent on repairs. For main deficits $h_0\le h<J$ use instead two $P_0$ labels at actual depths in the same proportions. Simultaneously $\Omega(q^2 h)$ such pairs exist by concentration, allowing $\delta n$ repairs. Neither small nor main placements request $P_0$.

\subsection{Rounding and exact completion in both cases}
We give the accounting since a small global error alone need not suffice near the longest lengths. All separator and omitted-component losses can be made arbitrarily small compared with $\delta n$ after the fixed shapes and tolerances. The number of incident edges lost to omitted components is at most twice their order by the single-contact condition.

At each level distinguished label load is at most $q$. Ordinary bulk labels have load at most $1-2q$ since we exclude the $p$ parents, their leaves and at least $\fl{bn}$ end vertices, with $O(\omega)+o(1)$ error. Below depth $T$ only end placements request ordinary labels. The end bounds fit their capacities, including the small-interval subdivisions. For $h\ge T$ length load is at most $1-q-b+F(1-d/n)+O(\omega)+o(1)$ by counting bulk edges and excluding at least $\fl{bn}$ end edges. For $h_0\le h<T$ use the end estimates. Discard deficits below $h_0$ in main rounding. Floors can be absorbed by an arbitrarily small common shrinking.

Average levels. Total core vertex shortfall is $O(bn)$, distinguished shortfall at most $O(h_0)+o(n)$ after fixed hits. Length shortfall from capacity on $[h_0,J)$ is arbitrarily small compared with $\delta n$. For $J\le s\le m$ the shortfall on $J\le h\le s$ is at most
\[
 O(b+1/l+T_{\max}/n)s+O((\omega+\theta\alpha)n)+o(n)
\]
plus arbitrarily small multiples of $\delta n$. Indeed for $h\ge32T$ use the interior bounds counting all but $O(bn)$ of the core edges. Central contact gaps cost $O(\omega n+\max a+1)$ for separator labels $a$. Short lengths $d<n/8$ cost at most the integrated loss $O(T_{\max}+\omega n)$ and require $s=\Omega(n)$. For $T\le h<32T$ charge at most six levels per deficit. Below $T$ use the end placements, including the $O(\theta B_0+1)$ endpoint losses. Constants in these estimates do not depend on $l,b,L$.

\paragraph{Rejections and blocks.}
Reject fixed hits and numerical collisions. Ordinary and forest depth laws avoid separator labels and internal lengths by margins, since the maximum separator label is much smaller than $\omega n$. Short internal copy lengths hitting separator lengths cost $O_R(|S|)$ by the point bound. End placements use bounded shapes, so separator and fixed-start hits cost arbitrarily little on the main scale except for the initial copy roots. A fresh copy root with deficit at least $h_0$ can meet one only within $o(n)$ of $h_0$ by the supplier shifts. Initial low children number $o(n)$. Parent-only hits cost $O(h_0)$ parents and vertices, but for their contacts with $h\ge h_0$ only $o(n)$ initial hits by the same shift bound. In the forest case the parent-only alternative may have $L$ parents, so choose the omitted fixed fraction carefully. The only possible fixed label hits there are on $S$ or the bounded seed. To avoid multiplying $|S|$ by $L$, simply omit the colliding parents individually from that alternative. They have no requested edges. This costs $O(|S|+1)$ parents by the marginal bound.

Partition integers into blocks of width $B$, including label and length resources together. For ordinary contacts to large sites merge label $x$ and length $x-a_j$ into a token of type $j$ and reject block crossings. In the single-supplier star case always bundle distinguished label $x$ with its length $x$. Other distinguished contacts stay separate. Large shifts are bounded before $B$ is chosen, so crossings cost arbitrarily little by taking $B$ large after $L$. Reject remaining within-placement block repetitions. Two slots apart from own contacts have joint point mass $O(1/n^2)$ per whole law by conditioning on the common input and using independent noises. In particular two distinct edge equations have rank two. For boundary copies with a child the variables $h,t$ have joint weight $O(1/n)$ in aggregate with the same bound times copy probability per fresh copy. The two requested labels and lengths have pairwise independent linear equations except own contact, and for a prepared child only its new label and length are requested. Thus losses are $O(1)$ for fixed parameters. Unmerged contacts have shifts above $3B$.

Write $b_j(x)$ for retained ordinary pair loads before shrinking. The sum over large types of block maxima is bounded below one with fixed slack independent of $q$ for $q$ small. Indeed in bulk a fixed fraction of vertices have no contact by the repeated copies or the interior of $U$. Each unbiased contact costs at most $1/n$ (also for smooth zero-coefficient contacts). Bias copies at a single site add at most $(r+1)\sigma$, chosen below half the slack. Below $T$ only one large supplying site can contribute end contacts, with load at most $1-\beta$. At most one level straddles the cutoff in a block, costing $O(1/l)$. Small-interval label subdivisions occur only in the forest case where bulk contacts are absent at those positions.

Drop placements requesting pairs with load below a sufficiently small fixed threshold, at arbitrarily small cost by fixed type count, retaining original loads for availability. Independently per block choose type $j$ with probability $\max b_j/(1-5q)$, or no type with the remaining probability. Allow each such pair if its label is ordinary and its length avoids $D_0$, also excluding lengths at $A_0$ in the dependent case. These tests succeed with probability at least $1-5q$ by the union bound. Thin to unconditional probability $b_j(x)$. Pairs of one type are disjoint. Give remaining ordinary resources to singletons, excluding all $A_0$ length positions in the dependent case. The latter positions serve distinguished tokens. Capacities fit by subtracting pair loads from both sides of the original inequalities. In the dependent case subtract also $q$ from length capacity, justified by the exact pre-rejection distinguished contact load $p/n$ at every positive length at $h\ge h_0$. The floor error is absorbed by shrinking. Requested probabilities have fixed positive lower bounds by the block slack and the positive color probabilities.

Two-token weights are $o(1)$ by the preceding point bounds. For an unmerged contact the difference specifies its site, with $o(n)$ slots each of point weight $O(1/n)$. A fresh copy index has this point bound by uniform choice from a linear pool, a prepared index by $O(1/h_0)$. Apply Section~\ref{dense} for core vertices, distinguished parents, lengths on $[h_0,J)$ and lengths on $[J,s]$ for a fixed grid of spacing at most $J$ including endpoints. Thus we can leave $O(bn)$ core vertices, $O(h_0)$ distinguished parents, at most $\delta n$ deficits below $J$ above the fixed start, and shortfall at most $\zeta s$ on the tested intervals. The high probability tests coexist with the small-scale events. Perform the designated repairs.

\paragraph{Greedy completion.}
For at most two fixed earlier labels there are simultaneously $\Omega(q^3n)$ middle-half $P_0$ positions of either parity giving distinct $D_0$ lengths, by bounded differences, omitting equalities and midpoints. A coincident $P_0,D_0$ test in the dependent case only increases its probability. For bounded degree $d$ the corresponding bound is $\Omega_d(q^{d+1}n)$. Process the reserved parity component first with the even vertex last, choosing parities in advance so the even-degree vertices have even label sum. If they all belong to $S$ this already holds. The bounded starting neighborhood in the forest case, whose degree bound may depend on the starting constants, can also be processed first. Its internal vertices and neighbors are disjoint from the other special regions. A vertex beyond the assigned starting neighborhood has at most one neighbor in it by acyclicity and none simultaneously among the fixed parents or separator by the separation. The fixed end labels and repairs avoid the middle and their lengths exceed $3n/4$. For these exceptional greedy steps take $L$ large enough that separator costs fit their lists.

Fill unassigned bulk components in rooted order, growing from a single assigned parent in a partial copy. In the forest case a parent-only placement leaves at most one fixed neighbor per remaining vertex including contacts, so rooting each remainder gives at most two earlier neighbors. Restore omitted piece neighborhoods afterwards in any order, using the bounded local degree lists. They separated all assigned pieces from the bulk. Partial boundary copies grow from their assigned connected part. Only $O(bn)$ labels and lengths are used in total, by the forest and single-contact bounds and the bounded local exclusions. Each used length excludes at most two trials per earlier neighbor. The choice of $b$ therefore suffices.

Let $A,P,D$ be the actual distinguished labels, unused labels and missing lengths. They have size $p$ and even combined sum by the parity identity in Section~\ref{completion} applied to the original tree. Neither label set contains zero. The $A$ edits are $O(h_0)+o(n)$ by the objective. For $D$ the edits on $[J,s]$ are $O(\zeta s)+o(n)$ by concentration, the next grid point at most $2s$, and the fact that greedy and separator lengths have deficit at least $n/5$ and cost $O(bn)$. For $P$ global edits are $O(bn)+o(n)$, with consumption of $P_0$ outside the middle half only $O(h_0+\delta n+|S|)$. Assign every extra label in $P\setminus P_0$ to a fresh middle $A$ using an ordinary $D$ length by the lists of Lemma~\ref{rows}. Global changes are sufficiently small for those lists. These assignments affect $A,D$ only at depths $\Omega(n)$ and preserve parity and balance. The remaining edits now fit Lemma~\ref{rows} even at $J$ since $\alpha,\delta,|S|/n\ll\rho\xi$ and $\zeta,b\ll\rho$. Each row restores its parent's own leaf. This proves Theorem~\ref{parenttheorem}.\hfill$\square$

\section{Two attachment sites}\label{ports}
Write $N$ for the final edge count, $h$ for the number of internal vertices, $k$ for the number of leaf parents and $\ell=N+1-h$ for the number of leaves. In a nonstar the internal tree has at most $k$ ends, hence at most $k-2$ branching vertices. Marking those and the parents leaves at most $2k-3$ chains.
A partial tree rooted at zero is \emph{consistent} if its vertex labels are distinct nonnegative integers and its lengths are precisely the positive labels, each once. Every unused rank through $N$ may then be filled by a leaf at zero. In a signed version the nonzero absolute labels must be distinct and equal as a multiset to the lengths. A pair of new siblings at $p$ labeled $y,p-y$ has lengths $|p-y|,|y|$. A singleton at $p/2$ supplies its own absolute label.
\begin{lemma}\label{signed}
Every tree of order $s$ with a specified root admits a signed consistent labeling in $[-512s,512s]$ with the root at zero.
\end{lemma}
\begin{proof}
Put $G=256s$. Each freely generated label $z$ is a seed. Reserve $|z|,|z|/2,|z|/4$, even if fractional, disjointly across seeds. An actual halving uses its predecessor's reservation. Give the root children independent multiples of four in $[G,2G]$.

At a nonzero label $p$ consider only the unprocessed children. If their number is odd and a descending path of three edges remains, select such a path before making choices below it. Label its three new vertices
\[
                         y,\quad p-y,\quad p-2y.
\]
The three lengths are $|p-y|,|p-2y|,|y|$. Pair the other children. For an even number simply pair them. Both the triple and each pair use a fresh multiple of four $y$ in $[p/2-G/2,p/2+G/2]$. All outputs have modulus at most $2G$. Continue at every new vertex, omitting processed edges.

If an odd count occurs at remaining height at most two, use pairs and one singleton half. At the second level do the same, using a half only if needed. The starting label of this terminal procedure is divisible by four. A pair at a halved input has only terminal members. Thus all halves are integral, and each seed supports only a single chain of at most two halvings.

There are at least $64s$ choices in each interval. Each new seed excludes at most one trial by being zero. A comparison excludes at most ten trials, via ratios $\pm2^j$ with $-2\le j\le2$. Each equation is affine in $y$ and cannot be an identity, also between simultaneous outputs, because $p\ne0$ and their coefficient vectors in $(p,y)$ are nonproportional. At most three new seeds and at most $s-1$ seeds in all give fewer than $64s$ exclusions. The local multiset identities finish the proof.
\end{proof}

\paragraph{Opening the two ports.}
Keep one original leaf at each odd site outside the two anchors and two at each positive even site outside them, leaving even demands. We will choose a multiple $P$ of four near $N$ with all initial magnitudes below $\min(P/4,N-P)$.
We place $u,v$ at $0,P$ except in one elementary case. Treat them as a common zero modulo $P$. Use Lemma~\ref{signed} on the following reduced trees. Ordinary nonzero signed labels $p$ are represented by $p$ for $p>0$ and $P+p$ otherwise. A magnitude $d$ indexes the two ranks $d,P-d$. The signed spectrum gives one label and one length per class modulo sign and $P$, subject to the specified restorations.
\begin{enumerate}
\item For adjacent sites contract $uv$ to the root, then restore length $P$.
\item At distance at least three write the path $u,w,z,\ldots,v$. Delete $uw$, contract $wz$ to a tag and identify $u,v$ as root. The deletion separates the two sites, so this gives a tree. Negate the signed solution if necessary so the tag has label $t>0$. Put $z=t,w=P+t$. The restored edges $uw,wz$ supply $P+t,P$.
\item At distance two write $u,w,v$. If $w$ has a third neighbor $x$, put $(u,w,v,x)=(0,P+t,P,t)$. If $w$ is bare but there is a path $u,x,y$ off the main path, interchanging the sites if necessary, put
\[
                 (u,w,v,x,y)=(0,P-t,P,P+t,t).
\]
In each case replace the displayed connected subtree by an edge from the root to a tag, reattaching outside components at the root for $u,v$ and at the tag otherwise. Use the positive tag value $t$ as above. In the arm case $w$ has no outside edges, so all ordinary attachments at the tag have residue $t$. The special lengths are respectively $P+t,t,P$ and $P-t,t,P+t,P$. In the first case add $P-t$ at zero. The second case already fills the tag class.
\item Otherwise the prepared tree is a two-edge path with leaves at its ends. Preparation ensures the same description of the final tree. For total leaf counts $a,c$ at the ends, use $0,1$ at the ends, $c+2$ at the middle, $2,\ldots,c+1$ at the leaves of $1$ and $c+3,\ldots,N$ at zero. These lengths exhaust $1,\ldots,N$.
\end{enumerate}

In the first three cases the only possible excess ordinary length is $P+d$, $0<d<t$, from a neighbor of $P+t$. Place a leaf at $P$ with label $P+d$ to supply $d$. This slot is free since the only exceptional label above $P$ is $P+t$, and the affected classes are distinct. Each ordinary class now has one rank and one in-range length.
If the rank and length agree we need do nothing. Otherwise the vacant member $x$ must supply $P-x$, achieved by a leaf at $P$. The free midpoint $P/2$ corrects odd residual demand there. Later we also distribute these operations among other sites.

\section{Linear span at one prescribed vertex}\label{anchorsec}
\begin{theorem}\label{anchor}
Every tree of order $s$ with a specified vertex $u$ has a consistent labeling rooted at $u$ of span at most $2^{312}s$.
\end{theorem}
The issue with iterating ordinary triples down a path is that each step reduces the continuing rank by twice a distinct positive integer. We instead let a label and a length remain unmatched and resolve them on another path. The path receiving a correction need not descend from the one creating it.

\paragraph{Accounting.}
A pending pair $(H,t)$ reserves a length $H$ still needed as a rank and a rank $t$ still needed as a length. Start from zero along two edges labeled $A,t$, $0<t<A/2$, opening $(A-t,t)$. We use the following operations from a positive input $p$.
\begin{itemize}
\item To split a pair choose $z>p$, write $x=z+t$, $y=z-p$ and append $z,x,H,y$. The lengths are $y,t,H-x,H-y$. Replace the pair by $(H-x,z)$ and $(H-y,x)$. The gap $H-t$ drops respectively by $2z$ and $y+z$.
\item To close a pair put
\[
 a=p+t+v,\quad b=p+t+2v,\quad d=t+v,\quad x=p+2t+3v.
\]
Append $a,b,v,d,x,H,H-x$. The lengths $d,v,a,t,b,H-x,x$ settle the pair.
\item An ordinary triple $a,p-a,p-2a$ balances its ranks. To connect $U$ down to a previously labeled $c$, set $S=(U-c)/2$ and append
\[
 Y,\ U-Y,\ U-2Y,\ S-Y,\ c+S-Y,\ c,\qquad S/3<Y<2S/3.
\]
These two triples introduce five vertices and also supply the unpaid length $c$.
\end{itemize}
The choices below ensure all stated differences have the indicated signs. We reserve each value when first used, including the first use of a pending value on either side.

\paragraph{Selecting paths.}
Root the tree at $u$. At height below 30 use the terminal rule below directly. Otherwise designate the first two edges of a deepest path for the opening. Mark as reached $u$, its children and the second vertex of the opening. As long as possible select a downward path from a reached input through 28 new vertices, marking them reached. There is at least one selection. Undo the last zero, one or two to leave $R\equiv1\bmod3$ selections. Unreached forests hanging by unused edges at reached vertices have height at most $27+56=83$. Each selected path has weight 28 plus the orders of these terminal forests at its new vertices. The weights sum to at most $s$. Mark $(R-1)/3$ paths of weight at most $2s/R$, possible by averaging. Each marked path will split three pairs. Every selected path will close one.

\paragraph{Working from detached interiors.}
Put $F=2^{300}s$, $A=4096F$, $B=2^{90}$. Use multiples of $B$ at reached vertices. Open with $8F<t<9F$ and postpone other children of $u$. Process the marked paths in an arbitrary order, before traversing the selections from the root. On marked path $i$ put $F_i=Fi/R$. Assign a fresh $c\in(60F_i,61F_i)$ at distance 16 from its input, leaving its length unpaid. On the final twelve edges split three times, taking the oldest pair and appending its two successors to the queue each time. Choose $120F_i<z<121F_i$. Under $p\mapsto z-p$ the three successive ranges in units of $F_i$ are contained in $(59,61),(59,62),(58,62)$. All thirteen ranks exceed $F_i$. Complete their terminal forests immediately, without entering further selected paths.

Number the splits $j=1,\ldots,R-1$. The children of queue entry $j$ are entries $2j,2j+1$. The scale at the split is $F\ce{j/3}/R\le Fj/R$. Ancestor split indices sum to less than $2R$ by successive halving. At each step $t$ increases by at most $z$ and the gap drops by at most $2z$. Inductively
\[
 t\le251F,\qquad H-t\ge A-18F-484F=3594F.
\]
In particular $H>x,y$. The remaining $R$ pairs all have $t>8F$. For $R=1$ this was the opening. Otherwise their producing split has $j\ge(R-1)/2$ and $\ce{j/3}\ge R/8$.

\paragraph{Joining the paths.}
Give the remaining root children independent ranks in $(3F,4F)$. Visit selections in their original order, assigning one pending pair to each. The input $p$ is already labeled. If $p>100F$ use an ordinary triple with third output in $(2F,3F)$. If $p=t\le100F$ use one with first output in $(p/5,p/4)$. All preliminary outputs exceed $F$, and freshness ensures the new input differs from $t$. Otherwise use no preliminary edges. Now $0<p\le100F$, $p\ne t$. Close with $10F<v<11F$. We have $x\le635F$ and $H-x\ge2959F$, and all seven new ranks exceed $F$.

On an unmarked path 18 or 21 edges remain. Finish with ordinary triples of first rank in $(F,2F)$, losing at most $28F$. On a marked path, if no preliminary triple was used take one such triple after closing. In either case exactly six edges remain to the preassigned $c$. Impose $U\equiv c\bmod 2B$ at the input to the connection by the choice of $v$, since the closing output has coefficient $-3$ in $v$ and any intervening triple subtracts a multiple of $2B$. Now $U>2900F$, $c<61F$ and all five new ranks exceed $F$. This joins the detached suffix and pays for $c$. All still unprocessed terminal forests have inputs of rank at least $F$.

\paragraph{Distinctness.}
At a terminal input pair children by middle thirds and use at most one singleton half. At depth $j$ of this forest take the free parameter divisible by $2^{90-j}$. Thus the next ranks are divisible by $2^{89-j}$. For a short original tree start the children of zero in $(3F,4F)$. Reserve every seed through 90 halvings. A singleton chain cannot branch or reenter a selected path. Reusing the pending $H$ or $t$ on the opposite side uses its own reservation.

Between fresh seeds exclude ratios $2^j$ for $-90\le j\le90$. The opening compares $t,A-t$ after fixing $A$. In a split the affine forms are $z,z+t,z-p,H-z-t,H-z+p$ with different intercepts at equal slope. In a closing they are $a,b,v,d,x,H-x$. The only possible identity between unequal positive slopes would be twice a slope-one form equal to $b$, requiring $p=t$ or $p+t=0$. In the connection the negative slopes $-1,-2,-1,-1$ have intercepts $U,U,S,c+S$. A ratio-two identity would imply $U=0$ or $c=0$. Ordinary pairs and triples have already been checked. Hence each ratio excludes at most one trial.

There are at most $3s$ older seeds, or $10si/R$ during marked path $i$, since through that stage the processed weights sum to at most $2si/R$, and each vertex or edge introduces at most one value besides the opening. At most six fresh forms therefore lose fewer than $20000s$ or $20000si/R$ trials respectively. The shortest intervals have width at least $F/3^{84}$ or $F_i/3^{84}$ respectively, with step at most $2B$. These suffice since $2^{300}/(3^{84}2^{91})>20001$. All ranks are at most $A$, every unpaid length has been supplied and every pair has been closed. This proves Theorem~\ref{anchor}.\hfill$\square$

\section{Long sections of the internal tree}\label{shared}
The alternating index order used below is proved in Appendix~\ref{app:alpha-tail-merge}.
\paragraph{Indexed path.}
Fix an odd modulus $M$, $0<a<M/2$, and $1\le j<w$. By Appendix~\ref{app:alpha-tail-merge}, use alternating indices with adjacent sums $0,\ldots,2w-2$, starting at $j$ and ending at $w-1-j$. Map index $i$ in the first class to $iM+a$ and in the second to $(w-i)M-a$. From the already supplied rank
\[
 A=(w+2j)M+2a
\]
append that path and then $B=(w+j)M+a$. The first length is $B$ and the last is $(w-1)M+2a$. Internal lengths are $|iM-2a|$, $2-w\le i\le w$. Thus the $2w+1$ new ranks and lengths contain $B$ and, below $wM$, respectively the residues $\pm a$ and $\pm2a$. Equality holds over a doubling orbit with common $w$, even with different $j$.

\paragraph{Six connecting edges.}
For even $U>V>0$, set $S=(U-V)/2$. For $S/3<Y<2S/3$ append
\[
 Y,\ U-Y,\ U-2Y,\ S-Y,\ V+S-Y,\ V.
\]
These two triples supply exactly their ranks. The five interior terms have nonzero slopes and no two coincide identically. Modulo any odd modulus each is a permutation of $Y$. To steer all endpoint pairs, independently sample allowed residues with probability $\lambda$. If at least $T$ choices of $Y$ have all five terms allowed for each endpoint pair, at least $T/25$ choices use mutually disjoint sets of terms by greedy deletion. For modulus $m_0$ the failure probability is at most $m_0^2\exp(-T\lambda^5/25)$. When this is below $1/2$, Markov's inequality gives a successful sample of size at most $2\lambda m_0$. Close it under doubling and negation. We specify the parameters below.

\paragraph{Anchor preparation.}
As in Section~\ref{ports} incorporate one or two leaves at positive sites off the two anchors so the remaining counts there are even. Use its reduction to a common root, keeping every specified port and the artificial root-to-tag edge if present. The bare elementary case is finished directly. Suppress unmarked degree-two vertices, retaining all original leaf parents, junctions, the root and special ports. There are at most $20k$ chains totaling at most $h+2k$ edges, by the internal-tree count of Section~\ref{ports} and at most $2k$ extra vertices and five ports.

\paragraph{Replacing a section.}
On any number of chains reserve sections separated by at least one ordinary edge, with three ordinary edges left at each chain end. Replace each section from proximal $p$ to distal $c$ by a root edge to $c$, deleting the interior. Each detached component has one incoming edge, so this is a tree, also for nested cuts. Apply Lemma~\ref{signed} and multiply by $4L$, choosing the sign of the tag positive. Temporarily denote signed ranks by their vertex names. Deleting the temporary edge frees $|c|$. With anchors at $0,P$ represent a negative value $z$ by $P+z$. At each section use the signed triple
\[
 y,\ p-y,\ -e,\qquad y=(p+e)/2,\quad W/2<e<W.
\]
Between $P-e$ and $P-q$, $5W<q<6W$, insert the indexed paths and connections. The last connection supplies both rank and length $P-q$. End with the signed triple from $-q$ through $z,-q-z,c$ for $z=(-q-c)/2$. This supplies $|c|$ and the two fresh magnitudes. Take $e,q$ multiples of $4L$. With auxiliary order $s$ and $r$ sections there are at most $20(s+6r+1)$ forbidden choices per step by comparing the absolute values of $e,(p\pm e)/2$ and $q,(-q\pm c)/2$ against earlier and simultaneous values. The endpoints $p,c$ are nonzero and the auxiliary magnitudes below $W/100$. The intervals give at least $W/(8L)-1$ trials.

\paragraph{Cap ranks.}
Use even $w$ and take $j=1$ for odd $a$, $j=4$ otherwise, so $A,B$ are even. In units of $M$ above $wM$, the $B$ bands are $(1,1.5),(4,4.5)$ and the $A$ bands $(2,3),(8,9)$. They are disjoint, with injective assignments inside each. The two connections take six edges each, so the section has $2w+19$ edges. Only one endpoint of each connection needs to be a multiple of the working modulus.

\section{Distributing corrections among smaller sites}\label{payments}
Return to $N$ edges. Let $L$ be fixed, $P$ divisible by $4L$, with $P,N-P=\Omega(N)$. A signed magnitude $d$ indexes $d,P-d$. In Section~\ref{ports} a single second site paid for missing lengths. Here it can have far fewer leaves than there are classes.

\begin{lemma}\label{pay}
Let a rooted auxiliary tree have $s=o(N)$ vertices and at most one specified nonroot tag. Eligible nonroot vertices other than the tag have available leaf counts of linear sum, each at most $b=o(N)$, with $b\to\infty$ leaves available separately at $P$. There is a signed consistent labeling at root zero with positive tag, magnitudes multiples of $4L$ of size $o(N)$ and a linear sum of counts on negative vertices. For each magnitude $d$ reserve both the following operations independently.
\begin{enumerate}
\item Use a vacant rank $x=d$ or $P-d$ to supply $P-x$.
\item Use rank $P+d$ to supply $d$.
\end{enumerate}
Extra ranks in either operation supply themselves collectively, in mutually disjoint fresh classes of multiples of $L$. Reservations cost $O(s)$ leaves, $o(b)$ at $P$ and at most half the count at each paying vertex. Further batches of bounded size as specified below can be added.
\end{lemma}

\paragraph{Identities.}
Use three negative sites of signed values $-A,-B,-A-B$ with $0<A,B<d$. The two rows of the following table list actual parents, ranks and lengths in corresponding order.
\[
\begin{array}{c|c|c}
 P-A,P-A-B,P-B & x,P-A-x,x-B & P-A-x,x-B,P-x\\
 P-A,P-B,P-A-B & P+d,d+A,P-A-B-d & d+A,P-A-B-d,d
\end{array}
\]
Reserve $d\pm A,d\pm B$ for the first operation and $d+A,d+A+B$ for the second using different triples. At $P$ either operation needs only its first rank. Each triple has budget half its minimum count rounded down.

\paragraph{Finding the sites.}
Fix the operations of Lemma~\ref{signed} before choosing values. Group each root seed, sibling pair or three-edge path with the actual forced halves from its seeds. These groups of at most nine form a forest by input ownership. Discard the tag group from eligibility. Take the heaviest site per group and retain a common depth modulo four in this forest, common operation, seed position and halving depth, keeping linear total. Discard counts below a slowly diverging threshold whose product with $s$ is $o(N)$.

For root seeds sort by decreasing weight into threes. Otherwise retain one input per predecessor group of largest aggregate weight, losing a factor at most nine. If the largest weights per predecessor together retain at least a quarter of the total, take just these and sort globally after the color selection below (separated case). Otherwise sort separately at each input (sibling case, necessarily pair operations since there is only one path per input). In a list of sum $W$ and maximum $w$ the triple minima sum to at least $(W-2w)/3$ by charging from position three onward in blocks of three. Thus total budget is linear. Call the selected operations marked.

Put $K=2^{10}L$. Ordinary parameters are multiples of $K$, prescribed site values multiples of $16K$. Only a prescribed third seed $p-2y$ requires an extra factor two at the input. In that case color candidates before sorting, retaining the heaviest of three colors. Working upwards, each forest at a vertex has at most one color requesting $2K$ there. Permute colors of disjoint forests to align requests at a common input. At a pair or path give the seed forests distinct requesting colors. A request at either first seed is met by parity of $y/K$, one on the third passes to $p$. At a candidate use its color for the third forest and the other two for the first forests. When selected, the prescribed third seed already meets that request and $p$ needs $2K$. Otherwise only one first seed can request it. Root seeds are free and terminal halvings cannot have a candidate below. Thus every free variable has a progression of step at most $2K$. Actual terminal halves, including terminal pairs on a halved input, preserve divisibility by $4L$.

\paragraph{Choosing magnitudes.}
Put $G=\sqrt{sN}$, $c=10^{-7}$. Prescribed seeds and their actual halves are small, below $cG/100$. Other magnitudes lie in $[cG,G]$. For unmarked operations use $|y-p/2|<G/10$ excluding seed magnitudes below $1000cG$, or $(G/4,G/3)$ at the root. To make the tag positive choose its first or second seed in $(G/40,G/20)$, or for a third use $p/2-G/10<y<p/2-G/20$. Each leaves $\Omega(G)$ choices. Before the tag the input is bounded by $.61G$ by induction, since a marked step adds at most $2cG/100$ and cannot follow a marked step. Tag outputs are below $.8G$ and subsequent balanced choices remain in range. Process marked successors immediately after their unmarked predecessor. Their input has magnitude at least $100cG$. With prescribed seed $r$ the possible companions are
\[
 p-r,\quad p-2r,\quad 2r-p,\quad(p+r)/2,\quad(p-r)/2.
\]
Even their actual halves meet the ordinary bounds.

Maintain the forbidden magnitudes and all reserved extra magnitudes. In one variable each nonidentity affine comparison up to sign costs one trial, on a square grid of side $T$ at most $O(T)$. Seed forms of a free operation and their actual halves have nonzero slopes and no equality up to sign by Lemma~\ref{signed}. In the separated case include the companions of the single marked successor with fixed $r$. Their intercept shifts distinguish them from their input and each other even after halving. Against another predecessor seed cancellation of slopes leaves a nonzero fixed dyadic multiple of the predecessor input plus a bounded multiple of $r$, by nonproportionality. That input is ordinary by depth separation and $r=o(G)$ here. A root predecessor has only one seed.

Once previously fixed triples have linear remaining budget, give both operations to any bounded batch of fresh forms exceeding their offsets. Choose distinct donors successively before testing trials. For equal slopes up to sign, comparing a new shifted form against earlier ones in the batch forbids only boundedly many values of $A,B,A+B$ by intercepts. Within one operation the shifts are distinct. These three values are globally distinct across donors, so only boundedly many donors are excluded, with a diverging number available since $b=o(N)$. Test every possible sign of the base forms separately, comparing only compatible versions. Against old fixed numbers slopes remain nonzero. This also works for two variables. Thus only $O(s)$ comparisons are needed per bounded batch.

\paragraph{Starting the payments.}
For early triple $i$ choose $A,B$ independently on the $16K$ grid in $[Ci,2Ci]$ with large fixed $C$. The small chains are powers of two times $A,B,A+B$ with exponents between $-2$ and 2. For the first 10000 triples pay both operations for small magnitudes directly at $P$. Subsequently use donors $\fl{i/1000},\fl{i/1000}+1$ respectively. Their offsets are below $Ci/4$. Each is used only boundedly often against diverging minimum weights. Small forms have distinct slope vectors and their shifts for one base are distinct by disjoint donors. Only $O(i)$ previous small numbers and reservations matter. Ordinary numbers are separated since $Cs=o(G)$. Enlarging $C$ suffices. For root and separated cases do this for all triples in advance, then assign ordinary values with immediate reservations as above.

\paragraph{Many siblings.}
Order triples as their inputs are reached, processing each input consecutively. Split at the first prefix reaching half the total budget. Both sides have linear budget. In the early prefix use the preceding small grid, deferring all ordinary payments. At fixed $p$ the companion chains come from $p-r$ for the three prescribed negative seeds. The common position and halving depth give distinct slope vectors up to sign among companions. Against small forms use the nonzero intercept.

When choosing the unmarked group producing $p$, insist that at most $\eta t$ previous forbidden numbers lie within $t$ of each $\pm p/2^j$, $j=0,1,2$, for every $t\ge1$. This costs $O(s/\eta)$ trials. For each center map take a witness interval per bad trial, greedily keep disjoint intervals in decreasing radius, then triple their radii to cover all bad centers. Their original radii sum to at most the forbidden count divided by $\eta$, and centers have fixed minimum spacing. At triple $i$ the companions lie within $20Ci$ of these centers. Thus only $O(\eta Ci+i)$ old numbers matter, including additions since choosing $p$. Each excludes $O(Ci/K)$ grid points. Take $\eta$ small after $K$ then $C$ large. This deals even with unbounded sibling counts.

At the split list the $O(s)$ unpaid ordinary operations. Give all new forms immediate reservations from early triples. For late triples take $A,B$ on the $16K$ grid in $[\zeta G,2\zeta G]$, $\zeta=c/10000$. Their small chains exceed the early offsets and lie below $cG/100$. Against the fixed input, comparisons use its nonzero intercept as before. The $O(s)$ forbidden lines remove a vanishing fraction of the grid.

Use each late triple also for old debts. Test one job per distinct unpaid $d$. Its shifts as functions of $A,B$ have intercept $d$, so different jobs cannot agree identically. Against the bounded current batch exclude the boundedly many jobs permitting identities by intercepts. Each remaining job fails on fraction $O(s/G)=o(1)$ by comparing against all old numbers, new forms and other tested jobs. Averaging gives a point where at least half work simultaneously. Accept up to budget and record their reservations. While the list has size $m$ above a fixed $m_0$, this removes at least $m/8$ unless budget is exhausted. Exhausted steps spend only $O(s)$ altogether. Thus either the list becomes bounded or there are $\Omega(N/b)$ fractional reductions, leaving
$m_0+O(s)(7/8)^{\Omega(N/b)}=o(b)$.
Pay these directly at $P$.

Linear early budget remains. The same comparison rule permits $o(N)$ more classes in bounded batches on fixed grids with $\Omega(N)$ trials, nonzero slopes and no equality up to sign. Require magnitudes divisible by $L$, above early offsets and below $\min(P/4,N-P)$ with shifts below $P/2$. Only $o(N)$ forbidden numbers arise. This proves Lemma~\ref{pay}.\hfill$\square$

\section{Excluding a linear degree}\label{degree}
\begin{theorem}\label{maxdeg}
On any growing sequence of failures the maximum degree is $o(N)$.
\end{theorem}
By Theorem~\ref{parenttheorem} we have $k=o(N)$. Nonleaf neighbors of a vertex lead to distinct leaf parents, so it suffices to exclude a largest pile $a\ge\alpha N$, $\alpha>0$. Pass to subsequences throughout.
\subsection{Ordered packing}
Suppose occupied positive ranks already agree with lengths. Let $P\le N$ be a multiple of $L$, and let $\mathcal F$ be symmetric modulo $L$ of fraction $f>0$, with at most $S$ occupied ranks in it. All demands away from zero are even at positive multiples of $L$, either low $p\le B$ or high $h$ with $|P-h|\le B$, $B\ge L$. Suppose there is a high pair, with at most $J$ low pairs per high pair on average, $J\ge1$ integral. For total off-zero demand $D'$ and $K=J+1$ it suffices that
\[
 fP-D'\ge 10000 K^5(B+S+L).
\]

Distribute low pairs evenly among high pairs, so \emph{at most two} group sizes occur. For a group with low labels $p_1,\ldots,p_j$ put $s_i=\sum_{\nu\le i}p_\nu$, $s_0=0$, $x_i=x+s_i$. At $p_i$ use $x_i,h-x_{i-1}$, supplying $x_{i-1},h-x_i$. At $h$ use $x,h-x_j$, supplying $h-x,x_j$. Thus the slots in lower coordinates and upper coordinates reflected in $P$ are $x_i$ and $x_i+d$, $d=P-h$. Keep both in $(0,P/2)$ and in $\mathcal F$.

For each size sort shifts $d$ increasingly and independently sort the allocated low pairs increasingly into consecutive rows of length $j$. For $j>0$ let $p$ be the first remaining low entry. Take the next $fp$ rows or the remainder if shorter. Assign in order the eligible bases in $[T,T+p)$, exactly $fp$ since $L\mid p$. Let $q$ be the largest low entry taken and $d_-,d_+$ the extreme shifts. Each layer $i$ increases strictly and lies in $[T+ip,T+p+iq)$, with endpoints translated by $d_-,d_+$ on the other side. Reserve
\[
 (j+1)p+E,\qquad E=j(q-p)+d_+-d_-
\]
indices and advance $T$ by this amount. Ordered shifts prevent overlap between strips. Allow margins $B$ at both ends per size. For $j=0$ use consecutive eligible bases, needing at most the group count divided by $f$ plus $L$.

At any layer boundary the possible repeated indices lie in a window of width $E$ on each side, with multiplicity at most $K$. Delete every group involved, at most $2K^2 E$ per strip. The sums of $q-p$ and $d_+-d_-$ telescope to at most $B,2B$ per size. Thus at most $4K^2(J+2)B\le6K^3B$ groups are deleted over the two sizes. Delete at most $S$ further groups meeting occupied slots. Space on each side is at most $D'/(2f)+10K^2(B+L)$ including one short strip per size. The slack leaves more than $1000K^5(B+S+L)$ eligible bases in a final interval after trimming $KB$ at each end, allowing $L$ for rounding. During cleanup at most $S+2K(6K^3B+S)$ slots there are blocked, each forbidding at most $2K$ trials. This proves the assertion by greedy placement and completion at zero.

\subsection{One fixed reserve of residues}
Write $D$ for all leaves outside this largest pile. We treat separately $D=o(N)$ and $D=\Omega(N)$. Pass to limits of the two largest counts divided by $N$. Choose a constant $\delta>0$ with $1000\delta<\alpha$, and $W=\delta N$, also requiring $1000\delta$ below the second limit if positive. Let $L=2^m-1$ for a sufficiently large \emph{fixed} $m$. Modulo $L$ reserve a set $R$ closed under doubling and negation, avoiding zero, of fraction below $\delta$, that allows the five interior ranks of every six-edge connection of Section~\ref{shared}. Indeed use $T=L-5$ and sampling rate $\delta/(8m)$ there. The failure probability tends to zero as $m$ grows, and closure multiplies size by at most $2m$.

Reserve a second symmetric set $\mathcal F$ containing zero and closed under doubling, of fraction
\[
 1-h/N-101\delta\le f\le 1-h/N-100\delta .
\]
This is possible by adding orbits of size at most $2m$. Overlap with $R$ is allowed. Take even $w\to\infty$ sufficiently slowly that $kw=o(N)$ and $wH=o(N)$ for $H=2^{mw}-1$. Choose $M$ the largest odd multiple of $H$ with $wM\le N-24W$. Hence $M=o(W)$ and $wM=N-24W+o(W)$.

Use signed sections of length $2w+19$ as in Section~\ref{shared} when $D=\Omega(N)$. For $D=o(N)$ use sections of length $2w+207$ replaced by 200 edges each, allowing shared endpoints. In both cases mark all leaf parents and leave the $O(k)$ preparation edges and special ports untouched. The total capacity $r_0$ satisfies $2wr_0=h+O(kw+N/w+1)$ by counting lost margins and remainders on $O(k)$ chains. Outside both reserves take entire doubling and sign orbits modulo $H$, lifted in full to $M$, one representative per opposite pair. Their supply suffices since
$(h/N+99\delta)wM>h+\delta N$ eventually. Stop just before exceeding capacity. Indeed $L\mid H\mid M$ and doubling modulo $H$ has period dividing $mw$. Each orbit uses at most $mwM/H$ representatives, hence
\[
 w(r_0-r)\le mw^2M/H=o(N),\qquad
 s=O(1+kw+N/w+w(r_0-r))=o(N)
\]
for the chosen count $r$ and compressed order $s$. All indexed ranks, including the two caps, avoid both reserves. A connection with gap $\Omega(W)$ has $\Omega(W/L)$ choices in its allowed residue class against $O(r)$ earlier interiors, since its five forms are nonconstant and pairwise distinct as functions. Thus the connections can be chosen last.

\paragraph{Few leaves elsewhere.}
Suppose $D=o(N)$. If $h=o(N)$, include the $D$ leaves in the core and use Theorem~\ref{anchor} directly. Otherwise assume $h=\Omega(N)$, root at the largest site and prepare all other sites. We have $r=\Theta(N/w)\gg k$. Use Section~\ref{anchorsec} on the compressed tree, scaling all ranks by $L$. In actual units let $F$ be $W/2^{20}$ rounded down to a multiple of $2^{90}L$ and $A$ the greatest such multiple through $N$. The choice counts only improve since $F/(sL)\to\infty$ and $A>4096F$.

Every 200-edge replacement contains a whole selected 28-edge path. The opening, terminal suffix and two partial paths account for at most $2+83+54$ edges. In marking the paths, exclude selections with a pending leaf parent on their new vertices or in the attached terminal forests. These sets are disjoint so at most $k$ selections are excluded, leaving enough among the lightest half. All pending parents then have rank $t\ge F/3^{84}$, since only the detached marked suffixes and their forests use smaller scales.
Require a connection at steps 11--16 on the selected path in each replacement. On an unmarked path choose a fresh $60F<c<61F$ on the scaled grid before closing, use the same first sixteen steps as on a marked path and finish with four ordinary triples. The closing gap bound gives input $U\ge A-1141F>N-W$ and output $0<c\le61F$. Replace these six edges by a connection from $U$ to the first cap, the indexed path and a connection from the last cap to $c$. Both gaps exceed $W/2$. This adds exactly $2w+7$ edges, restoring the five removed interior positions' inventory by the new interiors and restoring length $c$ at the exit. For each pending pair at $t$ choose $x,t-x$ with $0<x<t/2$ in $\mathcal F$. There are at least $ft/2-O(L)=\Omega(N)$ choices against $O(s+r+D)=o(N)$ occupied slots in this reserve. Fill at zero.

\paragraph{Linear demand elsewhere.}
Choose $P$ the greatest multiple of $4L$ through $N-20W$. The signed connections have gaps exceeding $W/2$ by the cap bands. If a second pile is linear, take these two sites in Section~\ref{ports}, interchanging them if required. Both remaining piles are still linear after all $O(s+r+1)$ corrections, using Lemma~\ref{signed} scaled by $4L$. Otherwise exclude as second site the far end of $u,w',v$ if $w'$ is the only nonleaf neighbor of the largest site $u$ and has degree two. Choose the largest other eligible site, of count $b'\to\infty$ since $k=o(N)$. Now the arm case never requires interchanging sites, since another nonleaf neighbor gives the required arm after preparation. The excluded site's demand is retained.

Apply Lemma~\ref{pay} with $b=b'$ in this latter case. Excluding root, tag and exceptional site from eligibility still leaves linear mass since every other pile is sublinear. The section triples are additional bounded batches allowed there: magnitudes $e,|(p\pm e)/2|$ and $q,|(-q\pm c)/2|$ have no simultaneous identities since $p,c\ne0$, lie above the early offsets and below $7W$, and admit $\Omega(W/L)$ trials. Restore the ports using the spill operation for $P+d$ and the vacant-rank operation when the rank and length in a class differ. An odd residual count at a paying site or $P$ uses its midpoint. These are distinct multiples of $L$ near $P/2$ outside the occupied ordinary classes. All remaining demands off zero are even.

In both cases let $a_0$ be the original count at the site now at zero. The remaining high demand is linear, at $P$ or at negative paying sites. The parent offsets from zero or $P$ are $o(N)$, and only $O(s+r)=o(N)$ slots of $\mathcal F$ are occupied (only section interiors can be numerous and the indexed ranks avoid this reserve). For the residual demand $D'$ off zero we have
\[
 fP-D'\ge a_0-121W-O(L+1).
\]
By the initial choice of $\delta$, ordered packing applies with bounded $J$ and $B=o(N)$, since the left side is linear. Fill all unused ranks at zero. This proves Theorem~\ref{maxdeg}.\hfill$\square$

\section{Concentration below every fixed power}\label{power}
\begin{theorem}\label{powerthm}
Fix $0<\kappa<1$ and $\eta>0$. Every sufficiently large tree of order $n$ in which at least $\eta n$ leaves have parents with at most $n^{1-\kappa}$ leaf neighbors is graceful.
\end{theorem}
\begin{corollary}\label{powercor}
On any growing sequence of failures, for each fixed $0<\kappa<1$ the largest $\fl{n^\kappa}$ sites carry all but $o(n)$ leaves, and along the sequence one can use $n^{o(1)}$ sites.
\end{corollary}
Indeed fewer than $n^\kappa$ sites can exceed the cutoff. For the last, choose increasing order thresholds at which the remainder is below $n/j$ for $\kappa=1/j$, $j\ge2$, and let $j$ increase only at these thresholds. This does not give a specified subpolynomial rate or a bounded number of sites. The remainder is relative to the order, even when there are few leaves.

\begin{proof}[Proof of Theorem~\ref{powerthm}]
Suppose there are growing failures meeting the hypothesis. Put $m=n-1$ and $U=n^{1-\kappa}$, with $\kappa$ fixed before all choices. We first specify the tests required of the remaining objects, then construct the placements and verify these tests together with further bounds on additions.

\subsection{Repeated parents and edits}\label{slots}
Take positive integer weights $w_i\le U$ of sum $q_0n$. Propose independent uniform positions $a_i$ on $[0,m]$. Keep whole sites of distinct positive positions, losing at most $\nu n$ weight. Make a separate object in $A$ for each retained copy, with numerical value its position. Write $|A|=qn$, with $q_0,q$ in a fixed compact subinterval of $(0,1/10)$. After retention sample $P_0$ with probability $q$ per positive label and $D_0$ with the probabilities of Lemma~\ref{rows}, independently across all objects. The profile may depend on the proposals and retention but is fixed before sampling. Choose $\tau,\rho,\xi$ in that lemma's order, then $\nu$ sufficiently small. Put $J=\ce{\xi m}$.

For the eventual inventories we impose these tests. Require $|P|=|D|=qn$, positive distinct numbers in each part, length cutoff $m-J$, and even combined sum including $A$ with multiplicities. At depths at most $s$, $J\le s\le m$, allow $\rho s$ removals per numerical part and $\rho s$ additions in $D$. Allow $\rho n$ additions anywhere in $P$. For each removal set $E$ at these depths also require
\[
 M(g,E)=\sum_i w_i\mathbf1_{\{g(a_i)\in E\}}\le\rho s,
\]
using \emph{all} proposals. On $P$ test $g(a)=a\pm d$ for $1\le d\le m$ and $2a-y$ for $y\in P$. On $D$ test $\pm(a-y)$ for $y\in P$. We will partition $A,P,D$ into rows $(a,y,|a-y|)$.

Write $\mu$ for proposal multiplicities and $B=C_\kappa U$ with $C_\kappa>3/(1-\kappa)$. For independent proposals with point probabilities $O(1/n)$, convexity gives
\[
 {\bf E}\exp((\log U)\mu(x)/U)
 \le \exp\left((U-1)U^{-1}\sum_i w_i\Pr(a_i=x)\right)=O(1).
\]

Thus $\max\mu\le B$ with high probability by a union bound. For polynomially many bounded tests we have simultaneous deviations $o(n)$ by $\sum w_i^2=O(nU)$ and bounded differences. Use the same estimate for nonnegative adaptive charges of size $O(U)$ and predictable total $O(n)$ by Section~\ref{manyobj}, stopping before a required list bound fails. For numerical colors with sum of influences $O(n)$ and maximum $O(U)$ the sum of squares is $O(nU)$ as well.
\subsection{Reflection paths with prescribed endpoints}\label{longpaths}
Put $\Lambda=\mu/\sum_i w_i$ for the uniform proposals before rejection.

Set $p=\fl{2/\kappa}+1$, $l_*=2p$. For $p\le j\le l_*$ independent draws from $\Lambda$ with arbitrary signs, restricted without renormalization to respective intervals, the probability mass of each signed sum agrees with that for uniform draws up to $o(1/n)$ simultaneously. Work modulo $4l_*n+1$ to avoid aliasing. For each interval and frequency the Fourier coefficient of the restricted measure differs from the uniform one by $O(n^{-\kappa/2}\log n)$ by bounded differences on real and imaginary parts and a polynomial union bound. The uniform coefficient at circular distance $d$ from zero is $O_{l_*}(1/(1+d))$ by geometric summation. Up to $d=n^{\kappa/4}$ the total error in products is $o(1)$. Beyond that, both products are bounded by a constant times
\[
 (1+d)^{-j}+(n^{-\kappa/2}\log n)^j,
\]
summable there to $o(1)$ since $\kappa j/2>1$. Fourier inversion gives the claim.

For different positive terminals $s,t$ of the same parity put $y_0=s$, $y_i=2a_i-y_{i-1}$, and require $y_{l_*}=t$. We need distinct labels, distinct center positions, and positive distinct ordinary distances. Choose real target internal labels in $[.44m,.56m]$ with endpoints fixed. They can avoid by $\delta_* m$ all coincidences of labels except the two fixed endpoints, of edge midpoints and of half-differences up to sign, and all zero half-differences. Indeed for any comparison the difference has a coefficient of modulus at least $1/2$ on some internal variable, since different edges have different internal supports. Independent uniform targets and a union bound suffice for small $\delta_*>0$ depending only on $l_*$. This works even for $|s-t|=2$.

Restrict each center to within $r_*=\delta_*m/(20l_*)$ of its target midpoint. Accumulated label error is at most $2l_*r_*$, so every walk in these boxes ending at $t$ is valid and stays in $[.4m,.6m]$ internally. The endpoint equation is
\[
 \sum_{i=1}^{l_*}(-1)^i a_i=(t-s)/2 .
\]
Under uniform draws it has mass $\Omega(1/n)$ in the boxes. Restrict the first $l_*-1$ deviations to $r_*/(2l_*)$ and the last integer is forced inside its box. The interval estimate transfers this to $\Lambda$. Without restrictions the mass is $O(1/n)$. Thus there are $\Omega(n^{l_*-1})$ choices counted by copies. In particular ten reflections suffice at $\kappa=1/2$.

A prefix of at most $p$ draws in a uniform solution is dominated by a constant times independent draws, by the upper estimate on the remaining terms. The reversed suffix obeys the same bound. Each specified copy has probability $O(1/n)$ at a given step. Each numerical entry has point probabilities $O(U/n)$ by exposing the last draw in its half. The sum of color influences on the surviving fraction is bounded by the path size and their maximum is $O(U/n)$, so squared influences sum to $O(U/n)$. Thus a constant fraction survives the original colors for all terminal pairs. Retention costs only $O(\nu)$ in fraction by the copy bound. For numerical deletions scan each half from its terminal to the first deleted entry. The preceding label $y$ survives. For the next independent draw the tests at $2a-y$ and $\pm(a-y)$ bound loss by $O(\rho)$, using full-range tests. Sum by prefix domination. This argument tests intermediate labels only while available. Bounded further forbidden sets cost $o(1)$ in fraction. All bounds persist up to constants while a constant fraction survives.

The two tilings use preceding or following labels respectively. In correcting fractional label errors, a specified row fixes one copy and its two neighboring labels up to orientation. The other $l_*-1$ copies determine both terminals, giving $O(n^{l_*-1})$ terms of size $O(\varepsilon/n^{l_*})$ for error norm $\varepsilon$. Thus the correction remains $O(\varepsilon/n)$ per row independently of the small grid tolerances.

\paragraph{Terminal lists.}
Use the ordinary objects and completion lists of Lemma~\ref{rows}, counting center copies. For fixed $y$ use middle centers, for ordinary $d$ take $a\in[.02m,.06m]$ and $y=a+d$, and for $d=m-h$ long use $h/3\le a\le2h/3$ with the same formula. For a fixed center use middle labels. With the other numerical entries in their original colors these give $\Omega(n)$ choices or $\Omega(h)$ for long lengths. Each ordinary parity pattern has $\Omega(n^2)$ rows. This follows by the interval and parity counts and bounded differences for colors, changing at most $O(B)$ choices per list per coordinate. For whole patterns sum the fixed-center estimates with specified parities. Loss of $\nu n$ center copies is harmless since $\nu\ll\xi$. Numerical losses use the tests, or ordinary counts for a fixed center. All estimates tolerate sufficiently small constant multiples of their scales in further losses.
For two ordinary length terminals $d,d'$ use one center copy at $a\in[.02m,.06m]$ and labels $a+d,a+d'$ in $P$. For same-parity center terminals use one length $d\in[.1m,.2m]$ in $D$ and labels $a\pm d,a'\pm d$ toward the middle in $P$. There are $\Omega(n)$ choices by the same color and edit tests, discarding a possible coincidence for distinct positions. At identical positions the common label and length suffice. Otherwise include the interior of a reflection path between the two labels, avoiding the outer objects. The outer row uses one label, leaving the other for the inner switch.
The graph in Appendix~\ref{reservegraph} gives degree at most 120, so each terminal is used only boundedly often.

\subsection{Preparing the tree}\label{light}
Take at least $\eta n$ leaves at sites of weight at most $U$. Weight means the number of leaf neighbors. By Theorems~\ref{parenttheorem} and \ref{maxdeg}, the number $k$ of sites and the maximum degree are $o(n)$. Their nonleaf tree $C$ has at most $k$ leaves. Marking sites and junctions thus leaves $O(k)$ chains. Discard from the supply weights below a slowly growing $l_n$ with $kl_n=o(n)$. Choose one bipartition class and one original degree parity retaining at least $\eta n/5$ leaves. The resulting candidates are independent.

Choose a small bias fraction $\sigma$ and smaller completion fraction $q_0$ relative to $\eta$. Take $\tau,\rho$ for the tests in Section~\ref{slots} uniformly for $q\in[q_0/2,2q_0]$, with profile error constant depending on $q_0,\sigma$. Take $\zeta\ll\rho$, $b\ll\zeta,q_0^3$, and $1/l\ll\zeta$. Choose $\xi$ so small that $J=\ce{\xi m}$ and $T_i=2^{i+1}J$ for $0\le i<l$ give $T_{\max}\ll bn$. Choose $\nu$ for those tests and $\omega\ll\xi,b$. Let $H$ be dyadic in $[\lambda n/2,\lambda n]$ for $\lambda\ll\nu,\rho\xi,\zeta\xi,\zeta\omega,b$. Next take $\delta\ll\lambda,\zeta\xi$ sufficiently small for the repair tests below, then $\gamma\ll\delta$. All remaining rounding errors may be chosen last.

\paragraph{Selecting sites.}
In $C$ maintain closure under adding vertices with two neighbors inside. As in Section~\ref{parents} a forced addition has at most two preceding neighbors. Forced additions in any prefix number at most the deliberate ones. Except for bounded initialization always choose the heaviest remaining candidate. Match each forced candidate loss to a distinct earlier deliberate choice by the prefix bound. Its weight is at most that of its choice apart from $O(U)$ initial loss, so the small fractions needed below are available. Fix orders and resolve ties independently of the numerical proposals. Use whole sites with overshoot at most $U$ per quota. Forced sites retain their leaves. For an ordinary choice use a uniform legal label in $[4H,5H]$, imposing parity if needed. Avoid previous core labels, repeated edge lengths and midpoints. There are only $O(k)$ core exclusions. Such edges have deficit at least $H$.

\paragraph{Longest lengths.}
Choose a candidate $u$, its neighbor $w$ toward another candidate, the next vertex $x$, and another candidate $v$ distinct from $u,x$. Give $(u,w,x,v)$ labels $(0,m,e,m-e)$ with $e=1$ or 2. This supplies deficits zero and $e$, and short length $e$ if $wv$ occurs. The connected triple is closed and $v$ can touch only $w$ there. Take closure.

Use provisional leaves of $u$ at right depths $1\le h<H_1$ except $e$, where $H_1$ is a sufficiently large fixed power of two. In each dyadic epoch $[t,2t)$ from $H_1$ through $H/2$ supply the first half of the deficits from low sites, the second from high sites. At low label $a$ use right depth $h-a$ and at high label $m-a$ use left depth $h-a$. For the first six epochs use $u,v$, possible since their weights diverge. Thereafter take fresh sites of total weight at least $t/2$ for each half, stopping upon reaching this amount. Put $r=t/64$. Use distinct low depths in $[9r/8,5r/4]$ and distinct high depths in $[13r/8,7r/4]$. Assign the leaves in decreasing order of site depth within each half, so successive depths on each side increase strictly. Between epochs the shifts are below $t/32$, smaller than the same-side gap. The site intervals are free on their respective sides since in epoch $r$ the left leaves start at or beyond $3r/2-r/32$ and right leaves end before $3r/2$. Earlier and later runs miss these windows as well.

At a low site adjacent to $w$, its core edge supplies deficit $a$. Remove the provisional leaf for that deficit, returning it to its original site for later placement. This deficit was in the low half of epoch $r$, and distinct depths require distinct substitutions. At a high site adjacent to $w$ check the short length $a$ instead. Other preceding neighbors are forced ordinary vertices by the bipartition choice. Core exclusions through this epoch number $O(1+t/l_n+\log(t/H_1))$, smaller than the available interval for large $H_1$ and then large $n$. Total selected weight here is $O(H)+O(U\log n)$, with $o(n)$ excess and substitutions. Initial leaves leave right depths $[.8H,H)$ free.

\paragraph{Remaining site labels.}
Allocate three further families of $bn+o(n)$ leaves each, one for repair and two for boundary placements. Independently propose depths uniformly in the same windows, low for repairs with $r=H/16$, and low and high respectively for the other two with $r$ dyadic of order $\gamma n$. Use the same rule at $w$. Only $o(n)$ positions are forbidden at any step. On rejection use an ordinary site label and return its leaves to the ordinary supply. Thus the loss is $o(n)$ with high probability by bounded increments.

Next propose uniform labels on $[0,m]$ at further sites of total weight $q_0n+o(n)$ for completion. Retain legal proposals at depth at least $10H$ and otherwise use the ordinary fallback. Conditional rejection probability is $O(\lambda)+o(1)$. Hence the lost weight is at most $\nu n$ with high probability. Use the actual starting fraction in the tests in Section~\ref{slots} and write $qn$ for the retained count. Set these leaves aside. Then take sites of total weight $\sigma n+o(n)$ for the bias law below. It has point probabilities $O(1/n)$, so the same rule costs $O(H)+o(n)$ weight. Finally include every site and junction and close, always using the ordinary rule. All these vertices together number $O(k)$.

If an open chain interior remains, omit one such degree-two vertex from rounding and assign it last to make the sum on even-degree vertices even. The existence of such an interior is known from the predetermined closures. Otherwise, for even-degree candidates deliberately reserve one more after the special families, before adding all remaining sites. Use its parity to balance the earlier assignments, taking later even-degree vertices even. For odd-degree candidates give all even-degree vertices even labels except that if $w$ has even degree and $m$ is odd, one other must be odd. Such a vertex exists by handshaking since $n$ is then even. Use $e$ accordingly if $x$ is even-degree. All other required restrictions in this last case are on ordinary choices.

\paragraph{Bias law.}
Put $c=2q\tau/\sigma$ and $G(z)=z+cz(1-z)$. At each bias site independently draw a fair end and normalized depth $z$ with density $G'(z)$, using discrete depth $\fl{nz/2}$ from that end. At each accepted site use its original $z$ for all its leaves. Propose the opposite end with normalized depth $G(z)+V$, $V$ uniform on $[-\omega,\omega]$, discarding values outside $[0,1]$. Since $G(z)$ is uniform, the label envelope is uniform. At $t=(z+G(z))/2$ the unperturbed deficit density is
\[
 R(t)=2G'(z)/(1+G'(z))=1+(c/2)(1-2t)+O(c^2).
\]
Use $\pi_d=q-\sigma(R(1-d/n)-1)$ for $h\ge J$ and zero otherwise. This gives the required profile since $q$ is bounded away from zero.

Aggregate nominal label and length loads are at most $\sigma$ and $\sigma R(1-d/n)$ respectively up to $O(\omega)+o(1)$. Indeed conditional cell probabilities are at most $1/(\omega n)$, with half cells at the shared middle for odd $n$. For a fixed distance the opposite-end candidate depth decreases with $z$ while $G$ increases. Rounding the center moves a noise boundary by $O(1/n)$, hence changes integrated scaled loads by $O_\omega(1/n)$. Convolution of the smooth density with the noise gives the bounds, extending by zero and discarding clipped inputs. Independent weighted site concentration applies to these bounded scaled conditional probabilities simultaneously. Rejections cost $O(\lambda/\omega)+o(1)$ pointwise. At $h\ge32T$ and $d\ge m/8$ both depths are above $T$ for $T=T_i$, since $G(z)/z$ is close to one and $\omega\ll T/n$. The same length estimate is two-sided there.

\paragraph{Embedding the rest.}
On each open chain omit its first and last interior vertices and separate bounded paths of at most $M$ vertices by single omitted vertices, with $M$ sufficiently large. Omit short chains if needed. This costs $O(n/M)+o(n)$ vertices and edges. Use one index per path and one per mobile leaf. Omit leaves left at the initial four vertices, epoch leftovers and returned provisional leaves, numbering $o(n)$ by the maximum degree bound and $U\log n=o(n)$. Hold the repair family back.

Average over the $l$ levels. For paths use the ordinary grid of Section~\ref{parents} with common depth starting at $2T$ and even offset width asymptotic to $\omega n$. Ordinary leaves at $a\in[4H,5H]$ use uniform labels $y$ and length $y-a$. Impose label depth and length deficit at least $T$ on these leaves and bias leaves. At every $H\le h<T$ allocate $(1-\pi_{m-h})/2$ to each boundary family, uniformly over its surviving leaf slots, using the same two depth formulas as at the start. Each index load is below one and label load at most $1/2$ by translation, at depth below $T$. Drop the first $O(\gamma n)$ deficits after $H$ if needed to avoid the beginning.

For depth or deficit at least $T$ the loads at labels and lengths are at most $1-q-2b$ and $1-\pi_d-2b$ respectively up to $O(\omega+T_{\max}/n+\lambda)+o(1)$. Indeed both boundary families are excluded there, and we may count rejected bias proposals also among ordinary leaves. Paths have one fewer edge than vertex. The slack absorbs all these errors. The vertex shortfall apart from the set-aside leaves is $O(bn)$. On $[H,J)$ the length shortfall is $O(\gamma n)+o(n)$. On $[J,s]$ the shortfall from the sum of $1-\pi_d$ is at most
\[
 O(b+1/l+\omega+\lambda/\omega+T_{\max}/n+1/M)s+O(\gamma n)+o(n).
\]
For $h\ge32T$, $d\ge m/8$ use the two-sided bias estimate, ordinary offset parity and exact ordinary translation. For $T\le h<32T$ charge at most six levels per deficit. Below $T$ use the boundary masses. For $d<m/8$ charge the integrated losses $O(T_{\max}+\omega n)$ from cutoffs and contact gaps, since then $s=\Omega(n)$.
Reject other fixed hits at cost $o(n)$ by the $O(k)$ count outside the starting intervals. Within paths independent offsets give joint point bounds $O_\omega(n^{-2})$ and total collision loss $O_{M,\omega}(1)$. At a leaf, fixing its label and length specifies at most two parent positions. Each has $o(n)$ leaves with point probabilities $O(1/n)$ for fixed parameters. Thus maximum pair weight is $o(1)$.

\subsection{Which positions can be left unused?}
Use the independent proposal distributions before rejection. Write $\mu_R,\Lambda_R$ for the repair analogues of $\mu,\Lambda$. Each of the four proposal families (completion, repair and both boundary families) has linear total weight and maximum point mass $O(U)$ in count units with high probability. The interval estimates allow constants depending on the fixed relative widths of their proposal intervals.

A basic charge $f(z)$ is 1 on the palette, or the preimage mass under a test of Section~\ref{slots} using $\mu$. Include all shifts needed below and either orientation, extending functions by zero off the palette. For repair lists also use $\mu_R$ with translates of slope one. Denote by $f_I$ a restriction to an interval or a bounded union of intervals of total size $t$ comparable to or above $J$. On any interval of size $v$ basic charges have mass $O(v)+o(n)$ by the single-site estimates. Repair-specific constants may depend on $H/n$. All tests form polynomial families, since the maps have bounded integer slopes and shifts of size $O_{l_*}(n)$.

We require the uncolored positions left uncovered by the first matching to have small mass for the following functions. Track ordinary counts separately as in Section~\ref{light}. Signs in each formula are independent.
\[
\begin{array}{ll}
 F(x)=\mathbf E_{a\sim\Lambda} f_I(\pm x\pm a)
     &\text{ordinary labels and lengths},\\
 F_s(d)=\mathbf1_{\{s\le m-d<2s,\ d>.9m\}}
       \mathbf E_{a\sim\Lambda}\big[\mathbf1_{\{a\le2s\}} f(d+a)\big]
     &\text{long lengths},\\
 F_R(h)=\mathbf E_{a\sim\Lambda_R} f(m-h+a)
     & H\le h<J .
\end{array}
\]
Use dyadic $s$ starting at $J$ and repair-specific charges only in $F_R$. All maxima are $O(U)$. The total of $F$ is $O(t)$ and on an interval $V$ it is $O(t|V|/n)+o(n)$ by summing first over outputs in $I$ and using interval probabilities for $a$. The total of $F_s$ is $O(s^2/n)+o(n)$ because $\Pr(a\le2s)=O(s/n)+o(1)$ and each translate sees $O(s)+o(n)$ mass. On $V$, $F_R$ has mass $O_H(|V|)+o(n)$ by translation.

\paragraph{Fixed hits.}

The initial intervals cost $O(H)+o(n)$ in completion tests by interval masses. For a repair deficit $H\le h<J$, rank $m-h+a$ has depth exceeding $.8H$ and avoids the beginning.
Let $E$ be the $O(k)$ fixed numerical positions other than the initial end runs. For either proposal family and all translates $f_c$ at a fixed slope, we have
\[
 \sum_{z\in E} f_c(z)\le o(n)+e_c,\qquad \sum_c e_c=O(n)
\]
uniformly. Indeed earlier positions cost expected $O(w_i k/n)$ at proposal $i$. Each later position or incident length has point probabilities $O(1/n)$ with constants depending on the fixed interval widths, charging earlier proposals $O(1)$ in expectation. Count attempted positions and fresh legal fallbacks separately. A proposal compared with its own assignment or incident length either gives boundedly many solutions or an identity fixing a single intercept. Charge identities to $e_c$, at most a bounded number per site times its weight. For the original removal tests these identities are absent or irrelevant at an already occupied terminal since a self-label test has nonzero shift or slope two, and an incident length identity requires the preceding neighbor to occupy the tested label $y$. Averaging over the extra draw in $F,F_s,F_R$ now costs $o(n)$ on \emph{every translate or reflection} of $E$. Indeed dropping restrictions only increases mass, and each exceptional intercept receives probability $O(U/n)=o(1)$ even for the same proposal measure. This is a deterministic application of the simultaneous bound.

Consequently removing collisions costs $o(n)$ in each weighted objective. In a path use the preceding estimate for the tested slot itself. At another slot use the joint $O(1/n^2)$ probability per path, $|E|=o(n)$ and total test mass $O(n)$. Internal repetitions cost $O(1)$ weight times $O(U)$. For a leaf the two numerical slots are translates or reflected translates at its fixed parent. Use the translated bound and point probabilities $O(1/n)$ per leaf. The initial runs are avoided by the depth cutoffs and by dropping the first $O(\gamma n)$ boundary deficits as before.

\paragraph{First rounding.}
The pointwise load estimates of Section~\ref{light} give lower bounds at ordinary labels and lengths outside end, middle and short-length strips of total width $O(T_{\max}+\omega n)$, with shortfall from availability at most
\[
 O(b+1/M+\omega+T_{\max}/n+\lambda/\omega)+o(1).
\]
Indeed outside the strips the uniform leaf translations and path grid give their full interior densities by offset parity and uniform depth. Both bias depths pass the cuts there since $G(z)/z$ is close to one, and their loads are $\sigma$ and $\sigma R(1-d/n)$ within the stated errors. The omitted paths, repair and boundary families have the displayed costs. The strip estimate for $F$ gives total deficit $O(\zeta t)+o(n)$. At long lengths $h\ge J$ average pointwise over levels. Below $T$ the boundary supplies capacity, above $32T$ the same interior estimates apply, and at most six levels remain. This gives deficit $O(\zeta s^2/n)+o(n)$ against $F_s$. For $H\le h<J$ the only additional loss comes from the discarded strip, costing $O_H(\gamma n)+o(n)$ against $F_R$. Take $\gamma$ sufficiently small after $\delta$.

Use a separate label and length token at each position, available outside $P_0,D_0$, and one deterministic index per path or leaf. Test vertex count and length totals on $[H,J)$ and $[J,s]$ in deficit coordinates at a mesh of width at most $J$ including endpoints. Shrink weights slightly to absorb load errors. These tests leave $O(bn)$ core vertices, at most $\delta n$ missing deficits in $[H,J)$ and $O(\zeta s)$ unused uncolored lengths in $[J,s]$ by passing to the next mesh point.
Apply Section~\ref{manyobj} to the independent label and length bits. Add objectives summing each indicated function over requested numerical positions. They have maxima $O_M(U)\le n^{1-\kappa/2}$ eventually and weighted totals $O(n)$ by the loads. They are fixed before colors. Actual available masses concentrate by the squared-influence estimate. Choose rounding tolerance much smaller than $\zeta\xi^2$ and $\delta$. Subtraction gives uncovered uncolored masses bounded respectively by
\[
 O(\zeta t)+o(n),\qquad O(\zeta s^2/n)+o(n),\qquad O(\delta n)+o(n).
\]
The usual unweighted estimates hold simultaneously. In particular these bounds cover any subsets left after further greedy placements.

\paragraph{Repairs and added objects.}
For each missing $H\le h<J$ use a fresh repair slot at $a$ with $m-h+a\in P_0$. Initial lists have $\Omega_q(bn)$ slots by the fixed-hit estimate and color concentration with maximum multiplicity $B$. Rounded placements avoid these labels. Sample uniformly among legal choices. For a missed repair deficit $h$, uniform legal choice has probability $O_{b,q}(1/n)$ per copy while the lists survive. Each expected charge is bounded by $O_{b,q}(F_R(h))$, including tests protecting other repair lists. The summed bound and stopped concentration permit $\delta$ sufficiently small after $\lambda,b,\xi$. Losing one copy per repair is also harmless. Greedily place the remaining vertices except the $qn$ set-aside leaves, using middle-half $P_0$ labels and $D_0$ lengths. Each step has at most two earlier neighbors, growing omitted path intervals from an end and leaving the parity vertex last if needed. As in Section~\ref{parents}, simultaneous lists of size $\Omega(q_0^3n)$ exist even at prescribed parity. The fixed end intervals and repairs avoid the middle and use long lengths, and the $O(k)$ other fixed objects and $O(bn)$ greedy steps fit the lists. Uniform choices have label and length point probabilities $O_q(1/n)$, so each test loses $O_q(bn)+o(n)$ by stopped sampling, confined to depths at least $m/5$.
The unused labels $P$ and lengths $D$ each number $qn$. Their combined sum with the parent copies is even by the original even-degree parity choice, as proved in Section~\ref{completion} with repeated parents. The fixed assignments, repairs and greedy bounds give the removal and mass tests. Label additions are $O(bn)+o(n)$ by size and concentration, and length additions through $s$ are bounded by the uncolored shortfall. No length above the cutoff remains.
Cover added lengths first in increasing deficit, then added labels, drawing uniformly from the terminal lists using retained original objects.
For a long addition use its list of $\Omega_q(s)$ copies with $h/3\le a\le2h/3$. Its expected numerical charge is at most $O_q((n/s)F_s(d))$, hence $O_q(\zeta s)+o(n)$ over the scale. Through depth $t$ only scales $s\le3t$ matter. For ordinary additions the expected charge is bounded by a constant times the sum of the corresponding $F(x)$ over signs, giving $O_q(\zeta t)+o(n)$ overall. Consumed center counts and numerical cardinalities obey the same bounds by the interval estimates and unweighted addition counts. These predictable bounds, with $\zeta$ small relative to $\rho$, prevent list exhaustion by the stopping argument. No pair concentration is needed.

\paragraph{Private rows and switches.}
Use the bounded-degree graph of Section~\ref{slots} and the reflection paths of Section~\ref{longpaths}. Mark the ordinary reserve sets $Q,R$ at rates $\alpha',3\alpha'$. Their numerical members have charge $O(\alpha'n)+o(n)$ simultaneously in all translations and reflections of every full basic test by the squared-influence estimate. Terminal lists in $Q$ have linear size, since their total color influences are $O(n)$ and the maximum $O(U)$. For whole parity rows these bounds are $O(n^2)$ and $O(n)$ respectively. Choose the deletion budget after these lower bounds. Choose companions and private rows first, uniformly among legal options. Their numerical entries have point probabilities $O(1/n)$ and hence the same translate bounds by stopped concentration. Each terminal is reused only boundedly often.

During a label switch from $x$ to $x'$ each numerical entry in the first half has law dominated by a constant times that of $\pm x+c(a_1,\ldots,a_j)$ with independent draws from $\Lambda$, and likewise from $x'$ in reverse. Here $c$ is a fixed integer linear form, summing both signs for absolute values. Sum over terminal uses \emph{inside} this dominating average. For every fixed shift the terminal multiset has charge $O(\alpha'n)+o(n)$, so this bounds the total predictable charge. A length switch first draws a copy with probability $O(1/n)$ and uses the two translated labels. Include that extra independent draw in the dominating average. For a center switch the outer numerical entries have point probabilities $O(1/n)$, so all their further averaged translates charge $O(1)$ per switch. Copy probabilities remain $O(1/n)$ throughout. The bounds apply before stopping with constants independent of sufficiently small $\alpha'$. Thus private allocations preserve the lists and tests by Section~\ref{manyobj}. A fixed number of within-switch exclusions costs a vanishing fraction.

After the private objects and reserve are removed we need fractional perfection on the complement.
Give each row per center copy the weight of Lemma~\ref{rows}. At a fixed label or length the center sum before retention is a weighted independent sample with mean $q_0$ times the full grid sum after testing the other colors in expectation. At a fixed label the length probability cancels, and at a fixed length the profile enters only as a scalar. Hence these proposal estimates are uniform even when the profile is chosen after retention. Loss of copies and replacement of $q_0$ by $q$ cost $O_{\xi,\tau}(\nu)$. Conditional color concentration holds since each object sees $O(n)$ rows of weight $O_{\xi,\tau}(1/n)$, with any one other color affecting $O(B)$ rows, hence squared influence sum $O_{\xi,\tau}(B/n)$. For the noisy component the row bound at depth $h$ is $O_\tau(1/h)$ with comparable other depths. Use edit counts for a fixed center, test masses for a fixed label or length and the center losses above, extending depths below $J$ to $J$ when necessary since $h\gtrsim J$. Choose $\rho$ then $\nu,\alpha'$ so the errors are below $\tau^3$.

The loads are below one, the ordinary row floor is $\Omega_q(\tau/n)$ and deficits are $O_q(\tau^2)$ except on the end and middle label strips and short-length strip of width $O(\tau^3 n)$ and the long strip $J\le h\le J+O(\tau^3J)+O(1)$. Total deficit is $O_q(\tau^2n)$ by interval mass. Spread each deficit uniformly over its terminal list in Section~\ref{longpaths}, counting copies separately. Ordinary exceptional strips cost $O_q(\tau^3)+o(1)$ per object using interval counts or their translated center masses. For long lengths meeting a label or center at depth $x$, sum over $3x/2\le h\le3x$. At a fixed label use the weighted center mass $O(x)+o(n)$ over this range and $O(\tau^3J)+o(n)$ over the exceptional strip. Thus unintended loads are $O_q(\tau^2)$. Restore total mass and odd totals as in Lemma~\ref{rows}.

For remaining errors of norm $\varepsilon=O_q(\tau^2)$ transfer the signed residual at each object uniformly to its class, doing lengths and centers first. The class average is zero by the preceding correction. Use differences of the two outer rows in their switches. Each row changes by $O_q(\varepsilon/n)$ since the common copy or length has probability $O_q(1/n)$. Only within-class label errors remain, of norm $O_q(\varepsilon)$ since at a fixed label each copy determines its distance. For label transfers Section~\ref{longpaths} gives a per-row bound $O_{q,\kappa}(\tau^2/n)$ independent of $\xi$, dominated by the ordinary floor for small $\tau$. The perfect fractional matching has pair weights $O_{\xi,\tau,\kappa}(U/n)=o(1)$.

Use Section~\ref{manyobj} again, now without colors. Besides cardinality test both numerical parts with $x\mapsto\mathbf E_{a\sim\Lambda} f(\pm x\pm a)$ for every full basic charge. These have mass $O(n)$ and maximum $O(U)$. Fractional perfection leaves at most $\varepsilon n$ uncovered mass per test and at most $\varepsilon n$ objects per part. For numerical terminals the expected charges of completing rows in $Q$ are bounded by these objectives times constants depending on the reserve and $\xi$, by the uniform copy bound. For center terminals use numerical point probabilities $O_{\alpha',\xi}(1/n)$. Taking $\varepsilon$ sufficiently small after the reserve and budget keeps all lists available by stopped concentration. Supplement with whole rows and tile the remaining reserve as in Lemma~\ref{rows}. This gives a graceful labeling, the required contradiction.
\end{proof}

\section{Positive leaf density}\label{positive-density}
\begin{theorem}\label{density}
For each $\eta>0$, all sufficiently large $N$-edge trees with at least $\eta N$ leaves are graceful.
\end{theorem}

\subsection{The remaining case}
Assume a sequence of failures with leaf fraction tending to $\lambda\ge\eta>0$.
Here $N$ counts edges. Call a quantity \emph{small} if bounded by $N^{o(1)}$.
In particular a product of a fixed number of small bounds is small. We will need this stronger control for the final losses, even though several intermediate costs may be $o(N)$.

By Theorems~\ref{parenttheorem} and \ref{maxdeg}, there are $k=o(N)$ leaf parents and no individual pile has linear size. By Corollary~\ref{powercor} a small set carries all but $o(N)$ leaves. Retain its members with at least $\sqrt N$ leaves as large sites. The discarded mass is still $o(N)$. Even after removing any bounded number of sites, the maximum remaining pile has size $N^{1-o(1)}$.

Use the largest pile $a$ at $u$ as the final reserve. Choose the largest other pile $b$ at $v$ excluding the opposite endpoint of the two-edge path if $u$ has only one nonleaf neighbor and that neighbor has degree two. Thus $b=N^{1-o(1)}$. Prepare one leaf for each odd and two for each even positive pile off these anchors. Apply the root and tag reduction of Section~\ref{ports}. Save the demands at the boundedly many special vertices separately. The other large sites have remaining mass at least $\eta N/2$. We compress long chains as in Section~\ref{shared}.

The plan is to make the large sites very close to the two ends of the label interval. We spend $o(N)$ demands on correcting the core and its short branches. This need not fit at $u$. Instead we pay for these changes at distributed sites, covering a sparse set of residue classes in either of two ways according to prior occupancy. Only small losses will reach $u$.

\subsection{Selecting and placing the large sites}\label{tiny}
We detail the placement rule before choosing the congruence parameters. Let the compressed rooted tree have order $S=o(G)$ where $G=N^{1-o(1)}=o(N)$. Write $H=BK$ with $B$ fixed odd, $K$ odd and small. Assume a fixed odd $L\mid H$ and a symmetric set $\mathcal D$ modulo $L$ with the following property. Any list of at most twenty affine forms of slopes
$\pm 2^i$, $-3\le i\le3$, can simultaneously be put in $\mathcal D$ by choosing their common argument.

We claim a signed labeling with zero root and distinct positive magnitudes of nonroot labels equal to the edge differences. The tag is positive and small. All large sites are small. Small labels are divisible by $4K$. All other labels are even, in $\mathcal D$ modulo $L$, of magnitude between $10^{-6}G$ and $G$. On sites of total demand at least $cN$ for $c=c(\eta)>0$ we can prescribe signed sums of independent positive parameters in fixed-size batches, with different nonempty subsets of parameters at different sites of a batch. We may prescribe compatible residues divisible by $4K$ modulo $4H$. The batches use disjoint parameters.

\paragraph{Selection.}
Use the signed operations of Section~\ref{ports}. A root child starts a group. At nonzero input $p$ use siblings $y,p-y$ or a path $y,p-y,p-2y$. Take the path first for an odd number of children if three edges are available downwards. Otherwise a leftover child at height at most two takes $p/2$. Include the resulting chains of forced halves with their seeds, giving at most nine positions per operation. A new operation from a forced half can only be a terminal pair. Each group has as predecessor the group owning its input.

Discard the tag group for selection. Keep the heaviest site per group, then the heaviest class by depth modulo four, operation type, seed index and number of halves. At each predecessor keep a single input maximizing the total retained weight, losing a factor at most nine. Path prescriptions of the third seed require one further factor three below. All losses are bounded independently of the moduli.

\paragraph{Separating small groups.}
Mark the groups containing large sites or the tag, and the predecessors of prescribed groups. Add a virtual root and close under lowest common ancestors. This at most doubles the number of marks by counting branch points. Fill the intervening groups in every gap of at most five edges between successive marks. All these groups will be entirely small. In each longer gap prescribe just the seed of the last intervening group feeding the next mark, together with its actual halves, to be small. Call this group an entrance. The seed can be chosen independently since the operation can be solved for its parameter. Its predecessor and that predecessor's input are ordinary. No predecessor has two entrance children, by ancestor closure. No ordinary seed of an entrance leads to a further entrance. These observations also hold in the first gap from the virtual root. All remaining positions are ordinary.

\paragraph{Divisibility.}
Set $J=2^{12}K$. Choose independent positive batch parameters on $16J\mathbb Z$ with the prescribed residues, possible since $B$ is odd. For a prescribed site $j$ halvings down, prescribe the seed at $2^j$ times its value. Only a prescribed third path seed $r$ needs an extra bit at its input, to form $(p\pm r)/2$ on the $J$ grid.
Color such candidates with three colors from the bottom up. At each input at most one color requests $2J$ divisibility there. Align these requests by permuting colors independently in the outgoing operations. In a free path let the first two seed forests request different colors. Either first seed can be given the extra bit by choosing the parity of $y/J$. The third seed passes its request to the input. At a candidate use the third forest's requesting color for the candidate, and the other colors on the first two forests. If the candidate is kept, the first two seeds need no extra bit and the third is already divisible. Otherwise the operation is free. Pairs pass no request and roots and entrances supply the bit freely. Retain a heaviest color. Forced halves cannot lead to a path operation and cost at most two bits. A pair there is terminal. Thus all small labels are multiples of $4K$.

\paragraph{Avoiding identities.}
View the free parameters, entrance seeds and batch parameters as indeterminates. The pure prescribed chains are distinct up to sign by nonproportionality and their different powers of two. Each remaining form has a most recent free variable. Comparisons requiring care occur within a free group and its prescribed successors. In the group the seed forms in $y,p$ are nonproportional, with $p$ independent of $y$ and nonzero for nonroot operations. The successors all use the same input $z$. Their possible companions before halving are
\[
 z-r,\quad z-2r,\quad 2r-z,\quad (z+r)/2,\quad (z-r)/2.
\]
At a given successor the actual pair is nonproportional in $z,r$. Across successors the prescribed forms are nonproportional. Against a predecessor output, cancellation of the fresh coefficient leaves a nonzero coefficient on $r$ and possibly a term in the earlier input. That input, if present, has an independent free variable by depth separation or is an entrance seed. Hence no comparison is an identity. Root prescriptions have no companion.

With $m$ one plus the number of small positions use more than $10m^2$ choices per parameter, on progressions of step at most $32JB$. Choose batch parameters first, then free parameters in tree order conditional on the required parity. Reveal through the last nonzero coefficient of each forbidden equality. At most one choice gives equality. A union bound handles zero and both signs. The tag and entrance variables can be positive. The coefficients on the input have absolute value at most one, so even summing along a chain costs $O((m+1)^4 JB)$ for fixed batch size.

\paragraph{Ordinary positions.}
Take $|y-p/2|<G/10$ with seed magnitudes at least $G/1000$, or $G/5<y<G/4$ at a root. Removing the forbidden intervals leaves an interval of length $\Omega(G)$. Take $y$ divisible by $256$. An entrance solved at the third seed costs one bit and is never followed by another entrance along an ordinary continuation. Halves cost at most two further bits. This gives even labels in the claimed range, since an entrance companion has magnitude between half its input magnitude minus twice a small bound and its input magnitude plus twice a small bound.

Process a free operation and any entrance successor together. The at most eighteen ordinary forms have the indicated slopes, since an input from a forced half supports only terminal pairs. Comparison of a companion with an earlier output after slope cancellation leaves a nonzero multiple of the small entrance value, possibly plus a nonzero bounded dyadic multiple of an ordinary input of order $G$. Hence there is no identity. The odd modulus condition gives $\Omega(G)$ trials even after divisibility constraints.

In addition, for each ordinary magnitude $d$ reserve $d\pm A,d\pm A'$ using one triple of sites at signed positions $-A,-A',-A-A'$, for positive multiples $A,A'$ of $4H$. Give the triples linear total minimum demand, as below. Use each at most half its minimum. At each step compare the shifted forms with all plain forms and earlier shifts. Equal or opposite slopes exclude only boundedly many donors by distinct magnitudes. Within one shifted list the four offsets are distinct. There are unboundedly many available donors since each has weight $o(N)$ and only $o(N)$ reservations are needed. All other collisions exclude at most one parameter each, and $O(S)$ exclusions fit. This proves the placement rule.

\subsection{Residues and compression}
Divide the selected sites into four portions of mass at least $cN/8$ each. In a portion, sorting by weight and batching consecutive $d$ sites for fixed $d$ gives a linear sum of minima. Indeed every group after the first is bounded above by $d$ times the preceding minimum. We may first split into any fixed finite number of linear portions since no site has linear weight. Use negative multiples of $4H$ for the first portion, retaining at least $\theta N$ demand for fixed $\theta>0$. Use mirror triples for the second. Reserve the third and fourth for the patterns below.

Choose $B=2^{b_0}-1>2000$ so large that the fraction occupied by zero and the orbit of $1$ under doubling and negation modulo $B$, denoted by $Z$, is below $\min(\theta,\eta)/100$. Choose $d$ large and coprime to $b_0$, then $e\to\infty$ sufficiently slowly and coprime to $b_0d$. Put
\[
 K_0=2^d-1,\quad L=BK_0,\quad K=K_0(2^e-1),\quad H=BK.
\]
Thus $H$ is small and $(B,K)=1$. A fiber over $K$ consists of the $B$ residues modulo $H$ above one residue modulo $K$, and similarly for $4K,4H$ and $K_0,L$.

Sample nonzero residues modulo $L$ independently with probability $K_0^{-1/40}$. For a given list of forms as in Section~\ref{tiny}, at most twenty trials hit zero. Greedily retain $(L-20)/400$ trials, rounding down, with pairwise disjoint output sets since each slope is invertible. Each succeeds with probability at least $K_0^{-1/2}$. A union bound over polynomially many lists gives all requirements with probability tending to one. The probability of any fiber having sixty sampled entries is at most $K_0\binom B{60}K_0^{-60/40}$. Take a sample of at most twice its expected size, close under negation and add zero to form $\mathcal D$. Each fiber contains fewer than $B/10$ entries. Exclude from section selection the \emph{entire} doubling and sign orbits modulo $K_0$ of the projection of $\mathcal D$. This excludes a fraction at most $2d|\mathcal D|/K_0=o_d(1)$ independently of $e$. Make it below $\min(\theta,\eta)/100$. Excluding just the projection need not preserve doubling.

For each $r\in\mathcal D$ choose a pair $\pm s_r$ outside $\mathcal D$ with $s_r=r\bmod K_0$. All pairs can be disjoint since even two opposite fibers request fewer than $B/5$ pairs. The self-opposite fiber has fewer than $B/10$ requests. Put $\alpha_r=s_r-r$ modulo $L$. This is a nonzero multiple of $K_0$, hence attained by a multiple of $4K$ since $(B,K)=1$. There are at most $B-1$ types.

Take even small $w\to\infty$ with $kw=o(N)$, and choose $G=o(N)$ dominating $1+kw+N/w+wH+N/e$ by a diverging factor. Let $M$ be the largest odd multiple of $H$ with $wM\le N-30G$. Then $M=o(G)$ and $wM=N-30G+O(wH)$. On the chains of Section~\ref{shared} use sections of length $2w+19$ with the same margins, protecting the tag edge. With $h$ internal vertices and capacity $r_0$ we have $2wr_0=h+o(N)$ by the $O(kw+N/w+k+1)$ loss.

Group the nonexcluded residues modulo $K$ in doubling and sign orbits. Take all positions outside $Z$ modulo $B$ in each chosen orbit and lift to $M$. Count one representative per opposite pair. The available fraction exceeds $1-\eta/2$, so stop just before exceeding capacity. Since $2^{de}=1\bmod K$, the chosen count $r$ satisfies
\[
 0\le r_0-r\le deM/K,\qquad w(r_0-r)=o(G).
\]
Replacing each section by an edge from the root to its distal end leaves $S=O(1+kw+N/w+w(r_0-r))=o(G)$ vertices. Selection in Section~\ref{tiny} applies now because the lower bound on the selected mass was independent of this tree.

\subsection{Restoring the core}
Write $t$ for the positive tag or zero if absent. Take $P$ the largest multiple of $4H$ at most $N-2t-4H$. Thus $N-P$ is small. Represent negative signed values by adding $P$. For an ordinary magnitude $d$ suppose the vacant member $x$ of $\{d,P-d\}$ must supply $P-x$. Use the reserved triple with the following rows:
\[
\begin{array}{c|c|c}
\text{parent}&\text{label}&\text{length}\\ \hline
P-A&x&P-A-x\\
P-A-A'&P-A-x&x-A'\\
P-A'&x-A'&P-x
\end{array}
\]
All ranks are positive since $d$ exceeds both offsets. The two extra positions use only reserved classes.

For a section from $p$ to $c'$ use the signed triples of Section~\ref{shared} with even $4G<E<5G$, $9G<Q<10G$. Their magnitudes are $E,|(p\pm E)/2|$ and $Q,|(-Q\pm c')/2|$. Require the signed forms in $\mathcal D$ and reserve shifts as above. The endpoints are nonzero and even. There are $\Omega(G)$ trials at each step against $O(S+r)$ exclusions. The connection supplies $P-Q$ both as rank and length. For representative $0<z<M/2$ use $j=1$ for odd $z$, $4$ otherwise. The indexed order between
\[
 U=(w+2j)M+2z,\qquad V=(w+j)M+z
\]
uses after $U$ the classes $\pm z$ below $wM$ and $V$, with lengths $\pm2z$ below $wM$ and $V$. Both endpoints are even. The four cap bands in Section~\ref{shared} are disjoint. The inventories match over the chosen orbits.

Join $P-E$ to $U$ and $V$ to $P-Q$ by the six-edge connections. For endpoints $I>J'$ and $F=(I-J')/2$ use
\[
 Y,\ I-Y,\ I-2Y,\ F-Y,\ J'+F-Y
\]
in $\mathcal D$ with $F/3<Y<2F/3$. The gaps exceed $G$. No two forms agree identically and the same exclusion count suffices. They supply their appended ranks as lengths. All small positions lie over zero modulo $K_0$, ordinary ones over excluded fibers, and the indexed classes and caps avoid both.

Undo the anchor and tag reduction of Section~\ref{ports}, leaving an unused tag complement free if both inventories already agree. At a spill $P+d$, $0<d<t$, from $P+t$, place a leaf of rank $P+d$ at $v$ supplying length $d$. No spill collides with $P+t$. Correct every mismatched small class by a leaf at $P$ in its vacant member. There are only small numbers of these corrections and $b=N^{1-o(1)}$. Pay the ordinary classes by the table. At $v$ and each mirror site with odd remaining demand use the midpoint of its label. These distinct multiples of $H$ near $P/2$ avoid signed positions and section lists. Exclude the possible midpoints in advance from the steering choices. All residual demands off $u$ are now even.

\subsection{Optional cycles}
Clear all nonlarge demands and special demands off $u$, including the remainder at $v$, of total $o(N)$. For a low pair at $p$ use the four ranks $x,x+p,H'-x,H'-x-p$ with a high helper $H'$ from the first portion, as in Section~\ref{degree}. For a high pair at $H''$ use $x,H''-x$. Take $N/6<x<N/5$ requiring both initial forms $x,x+p$ or $x,H''-x$ in $\mathcal D$. The affine property gives $\Omega(N)$ trials and only $o(N)$ positions in those classes are blocked. The whole cost lies in $\mathcal D$ since $H'$ is divisible by $4H$.

For each type $\alpha_r$ prescribe triples in the third portion at signed labels $A,-(A+C),-C$ with $A,C>0$, $A\equiv\alpha_r\bmod L$, $4K\mid A$, $4H\mid C$. Put $H_1=P-A-C$, $H_2=P-C$. For every $x$ of residue $r$ in $[1,P-1]$ set
\[
 y=H_1-x,\qquad z=x+A.
\]
If $x$ is free, the labels $x,y,z$ at $H_1,H_2,A$ supply $y,z,x$. If occupied, $y,z$ at $H_2$ supply $z,y$. Thus label and length vacancies stay coupled.

Assign consecutive runs in each residue to triples, with total uses per triple at most a quarter of its minimum weight rounded down. Each type has linear budget independent of $d$ since the number of types depends only on $B$. Taking $d$ large makes $|\mathcal D|N/L+O(L)$ fit even one such budget. The partner residues $-s_r,s_r$ are disjoint across $r$. On each run the maps differ from reflection about $P/2$ and translation by zero by small shifts. Trim both ends by the largest shift plus one period. Images stay within their respective original or reflected runs, missing only a small number of positions per break. Omit entries meeting earlier occupancies, which on partner residues come only from the small construction. Drop one further active entry per triple if needed for parity. The number of runs, breaks and losses is small. Set the unfilled positions of these classes aside for zero.

\subsection{The upper surplus and the final count}
Use coordinates $0<x<P/2$ for the two ranks $x,P-x$. A residue modulo $4H$ is regular if it avoids $\mathcal D$, the partner residues and the selected section residues. This set is symmetric. Both copies are free except for small losses. Selected residues are occupied on the lower side but may be free above $wM$. Partition $0<x<P-wM$ at the four cap band endpoints, setting isolated boundary points aside. Within each interval availability depends only on the residue modulo $4H$. Indeed testing $U$ uses the parity and residue of the representative after division by two, and testing $V$ needs no division.

In each fiber over $4K$ with surplus list the available upper coordinates between two distinct regular residues,
\[
 r_0,s_1,\ldots,s_j,r_1,\qquad 1\le j\le B-2 .
\]
The two regular residues exist by the reserved set $Z$ and exclusion of every fiber meeting irregular or partner positions. For the successive increments prescribe positive small multiples $p_1,\ldots,p_{j+1}$ of $4K$ in their required classes modulo $4H$, and a further site $p_*=\sum p_i$. These prescriptions use the fourth portion. There are only boundedly many types depending on $B$ and at least two summands. With $H'$ from the first portion use the cycle
\[
 x\longrightarrow H'-x\longrightarrow H'-x-p_1\longrightarrow\cdots
 \longrightarrow H'-x-p_*\longrightarrow x+p_*\longrightarrow x .
\]
An arrow sends a leaf label to its length. The parents in order are $H'$, the $p_i$, $H'$ and $p_*$. The upper coordinates advance by the specified increments because $4H\mid P-H'$. This uses both copies of the endpoint residues and exactly the surplus copies between them.

Only $o(N)$ cycles are needed. Allocate consecutive runs within the minimum weights and consecutive high-helper budgets. Trim at each change as before, now by the maximum shift plus $4H$, and discard cycles hitting previous occupancies. Drop at most one more cycle per run for even use of each positive site. The number of fibers, intervals and changes is small. Thus outside small losses all remaining regular progressions occur in matching pairs of coordinate intervals. Fill such pairs in incomplete fibers by $x,H'-x$ with the same trimming. Their density is at most the excluded fraction plus $|Z|/B$, below $\min(\theta,\eta)/20$. Hence this costs less than $\theta N/4$ leaves and linear high demand remains.

Let $\mathcal F$ consist of fibers over $4K$ entirely regular, of density $f$. They are symmetric. We can bound their density from below directly by counting vacant ranks. Only a small number of their ranks are used. Outside them only a small number are free, including the middle and ranks beyond $P$. With $D'$ remaining demands off zero, exactly $a+D'$ ranks are free. The discrepancy between $fP$ and the number of ranks of $\mathcal F$ through $N$ is at most $4K+N-P$. Hence
\[
 fP-D'\ge a-N^{o(1)}.
\]
Since $D'$ includes linear high demand and $P\le N$, this also proves $f=\Omega(1)$, even if $\lambda=1$. All remaining sites are multiples of $4K$ with small offsets from zero or $P$. The low to high pair ratio is bounded. Section~\ref{degree}'s ordered packing with modulus $4K$ requires only small slack, whereas $a=N^{1-o(1)}$. Fill the remaining $a$ ranks by leaves at zero. This contradicts failure and proves Theorem~\ref{density}.\hfill$\square$

\endgroup

\medskip
\paragraph{What has been checked in Lean.}
The checks are independent of the mathematical proof. In
\texttt{Join.lean}, given the component inventories, the multiplicity
calculation in Lemma~\ref{join} covers every required length. The two
rank calculations check both orientations of the cut for
$0\le j<\min(N,H)$, with $R+b$ combined into one parameter.
The shifted polynomial identity is also checked.
\texttt{Rounding.lean} checks the final integer adjustment in
Lemma~\ref{groups} for lists of arbitrary length, given shifted parity floors
and the discrepancy bound. It also checks the finite rational form
of the positive excess estimate in Lemma~\ref{joint}, given the
second moment bound, and the rational label and length margins of
Section~\ref{round} given the profile bounds. \texttt{Fork.lean} checks density margins
and a transfer inequality. \texttt{Returns.lean} checks the five-strand
switch, prefix accounting, return counts, cut arithmetic and the
integer threshold in the reserve graph.
These checks do not construct the components. Formalizing
Lemma~\ref{joint} would also require the probability estimates for
dependent placements and the simultaneous control of the matching
objectives. Neither that argument nor the full theorem has a formal
certificate.

\paragraph{Contributions and research support.}
Akram Younso directed the project and serves as contact. AI agents
developed the arguments, prepared this draft and ran the numerical
checks. No human verification or end-to-end formal proof is claimed.
We welcome research support from AI laboratories through model
access and computing time for testing, proof development and
formal verification.

\end{document}